\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\eps}{\varepsilon}
\newcommand{\set}[1]{\{#1\}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\PP}{\mathrm{P}}
\newcommand{\NP}{\mathrm{NP}}
\newcommand{\RP}{\mathrm{RP}}
\newcommand{\PCSP}{\mathrm{PCSP}}
\newcommand{\CSP}{\mathrm{CSP}}
\newcommand{\Pol}{\mathrm{Pol}}
\newcommand{\BLP}{\mathrm{BLP}}
\newcommand{\SDP}{\mathrm{SDP}}
\newcommand{\SA}{\mathrm{SA}}
\newcommand{\SoS}{\mathrm{SoS}}

\newcommand{\bA}{\mathbf{A}}        
\newcommand{\bB}{\mathbf{B}}        
\newcommand{\bC}{\mathbf{C}}        
\newcommand{\bX}{\mathbf{X}}        
\newcommand{\cT}{\mathcal{T}}       
\newcommand{\cR}{\mathcal{R}}       
\newcommand{\cP}{\mathcal{P}}       
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\rec}{\operatorname{rec}}   
\newcommand{\id}{\mathrm{id}}
\newcommand{\Ev}{\mathcal{E}}       
\newcommand{\pf}[1]{{#1}_{*}}          
\newcommand{\pb}[1]{{#1}^{*}}          
\newcommand{\tie}{\sim}
\newcommand{\pre}{\preceq}
\newcommand{\spre}{\prec}

\title{Recognizing Finite Tractability and\\ SDP Continuity for Promise CSPs}
\author{Sepehr Elahi\thanks{AI systems developed the proofs and drafted the text under the contributor's direction. No complete human verification is claimed. See \cref{sec:scope}.}}
\date{December 16, 2026}
\hypersetup{pdftitle={Recognizing Finite Tractability and SDP Continuity for Promise CSPs},pdfauthor={Sepehr Elahi}}

\begin{document}
\maketitle

\begin{abstract}
Suppose basic linear programming decides a given promise constraint satisfaction problem.
Can its tractability be explained by a finite intermediate structure whose ordinary CSP is tractable?
If $\PP\ne\NP$, this question is r.e.-complete, and no computable function bounds the size of the smallest such structure.
The same conclusions hold unconditionally if we require a cyclic polymorphism of arity at least two on the intermediate structure.
Both results hold with a fixed $16$-element strong structure and also for balanced digraphs of height four.

We also ask whether basic semidefinite programming (SDP) value tending to one forces weak value tending to one.
Using the twelve-ary template of our companion paper on exact solvability and robustness, we prove that this property is undecidable even for single predicates of arity $21$ decided by the basic SDP, level-$21$ Sherali--Adams and one common polynomial-time algorithm.
This conclusion uses no complexity assumption.

Our constructions encode seeded tilings by comparisons of subsets.
One gives a version of Peng's separation of basic linear programming from an $\NP$-hard family, with eight strong labels and only unary and binary relations.
With this strong structure fixed, recognition is co-r.e.-complete for the exact basic SDP and for each fixed level $k\ge2$ of Sherali--Adams or sum-of-squares.
\end{abstract}

\section{Introduction}\label{sec:intro}

A finite promise template consists of two finite relational structures $\bA\to\bB$ of the same signature, where arrows denote homomorphisms.
The decision problem $\PCSP(\bA,\bB)$ asks us to accept instances $\bX$ with $\bX\to\bA$ and reject those with $\bX\not\to\bB$.
Suppose we already know an algorithm that makes this decision in polynomial time.
Can we tell whether a tractable ordinary CSP explains its success?
If the algorithm uses a relaxation, can we tell whether its guarantee persists at values close to one?

\paragraph{Finite tractability.}
A finite structure $\bC$ with $\bA\to\bC\to\bB$ is a \emph{sandwich}.
If $\CSP(\bC)$ is tractable, testing $\bX\to\bC$ solves the promise problem.
Asimi and Barto~\cite{AB21} studied when such a sandwich exists.
Kazda, Mayr and Zhuk~\cite{KMZ22} showed that if $\PP\ne\NP$, the smallest tractable sandwich can exceed both endpoints in size.
Larrauri~\cite[Section~10]{Larrauri25} asked whether one can recognize its existence.

\textbf{Even when basic linear programming ($\BLP$) decides the template, recognizing finite tractability is r.e.-complete if $\PP\ne\NP$.}
Under the same assumption there is no computable upper bound on the smallest tractable sandwich in terms of the input template.
Both statements hold with a fixed $16$-element strong structure and only unary and binary relations, or for balanced digraphs of height four with a fixed strong digraph.
For the existence of a sandwich with a cyclic polymorphism of arity at least two, the results are unconditional (\cref{thm:finite,cor:finite}).
The equivalence under $\PP\ne\NP$ uses the finite CSP dichotomy and the cyclic term theorem~\cite{Bulatov17,Zhuk20,BK12}.
The digraph result and a variant with four symmetric relations address \cite[Problems~5.1 and~4.4]{KMZ22}.

The key is to distinguish two kinds of tiling.
We arrange that a machine always gives a tiling of the quadrant, enough for $\BLP$ to work.
Halting gives tilings of all sufficiently large square tori, and a torus of prime side gives an affine sandwich over the corresponding field.
Conversely, a cyclic polymorphism of arity at least two on a finite sandwich forces a repetition among subset sums.
The repetition gives a torus of side at most the size of the sandwich, which forces the machine to halt.
Readers interested in this argument can go from \cref{sec:prelim,sec:tilings} to \cref{sec:finite}, using \cref{sec:digraphs} for the transfers.

\paragraph{Continuity at perfect SDP value.}
Call a template \emph{$\SDP$-continuous} if, along every sequence of instances whose basic semidefinite programming ($\SDP$) values tend to one, the maximum fraction of weak constraints simultaneously satisfiable also tends to one.
We ask for this property even when SDP value one already guarantees a weak solution.

\textbf{Recognizing $\SDP$-continuity is co-r.e.-hard even on a family with one common polynomial-time decision and search algorithm.}
Each template has a single relation of arity $21$, the same eight-element strong structure, and is decided by both the basic $\SDP$ and level-$21$ Sherali--Adams (\cref{thm:arity21,thm:continuity}).
This uses the exact algorithms and value gap of the twelve-ary template in the companion paper~\cite[Theorem~1.3]{Companion}, with no complexity assumption.
The construction pairs its constraints with four binary tests. A shared variable forces all satisfied constraints to use the same one of two weak relations.
The companion supplies exact solvability throughout, while the binary tests determine whether a gap can persist near value one.
Recognizing deterministic robust solvability on this family is undecidable if we also assume $\PP\ne\NP$ and the bipartite Unique Games hypothesis in \cref{thm:companion}(H).

\subsection*{The tiling reduction and its relation to prior work}

Larrauri~\cite[Theorems~3.1--3.3]{Larrauri25} proved undecidability of recognizing solvability by affine integer programming, $\BLP$, and their combination, and obtained hardness results for rounding.
Peng~\cite[Theorem~1.1 and Corollary~1.2]{Peng26} proved that no computably enumerable set separates all tractable finite promise CSPs from all $\NP$-hard ones.
In particular, if $\PP\ne\NP$, the class of polynomial-time solvable templates is not recursively enumerable even with the strong structure fixed.
Peng also answered both of Larrauri's reduction questions and proved undecidability for Sherali--Adams, both for some level and for each fixed level at least six~\cite[Theorem~5.1]{Peng26}.
Whistler~\cite[Theorem~B]{Whistler26} proves a related result for planar counting problems under $\mathrm{FP}\ne\#\PP$.

Our construction was developed independently and recorded privately on December~12, 2026.
Peng's preprint appeared on December~15, before this paper. We claim no priority for the overlapping results.
Both proofs establish a stronger property than required by the bounded-list criterion of Barto, Bul\'in, Krokhin and Opr\v{s}al~\cite[Corollary~5.13]{BBKO21}. They extract bounded nonempty coordinate lists whose images are contained in the lists of the corresponding minors.
Peng uses an additive preorder on bounded integer vectors and a phase modulo four to read a plane tiling, with $25$ strong labels and seven relations of arity at most six.
We use ranks of events and a seeded quadrant, with eight strong labels and a larger signature of arity at most two.
The seed lets us prescribe a machine computation and compute the tiling prefixes needed for search and robust rounding.

A \emph{seeded tiling system} $T=(\cT,O,H,V)$ consists of a finite set $\cT$ of tiles, a nonempty subset $O\subseteq\cT$ of seeds, and adjacency relations $H,V\subseteq\cT^2$; it \emph{tiles the quadrant} if some $t:\N^2\to\cT$ satisfies $t(0,0)\in O$ and $(t(i,j),t(i+1,j))\in H$, $(t(i,j),t(i,j+1))\in V$ for all $i,j\in\N$.

\begin{theorem}\label{thm:main}
There are a finite signature $\sigma$ with unary and binary symbols only, a $\sigma$-structure $\bA$ with eight elements, and a computable map $T\mapsto\bB_T$ from seeded tiling systems to finite $\sigma$-structures with $\bA\to\bB_T$ such that:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item if $T$ tiles the quadrant, then $\BLP$ decides $\PCSP(\bA,\bB_T)$ and $\Pol(\bA,\bB_T)$ contains symmetric operations of every arity $n\ge1$;
\item if $T$ does not tile the quadrant, then there are $d\ge1$ and a map $I$ assigning to every $f\in\Pol(\bA,\bB_T)$ of arity $n\ge1$ a set $I(f)\subseteq[n]$ with $1\le\abs{I(f)}\le d$ such that $\pi(I(f))\subseteq I(f^\pi)$ for every $n,m\ge1$ and every $\pi:[n]\to[m]$.
Consequently $\PCSP(\bA,\bB_T)$ is $\NP$-hard, and $\Pol(\bA,\bB_T)$ contains no symmetric operation of arity greater than $d$.
\end{enumerate}
\end{theorem}

Composing \cref{thm:main} with the computable encoding $M\mapsto T_M$ of deterministic one-tape Turing machines into seeded tiling systems (\cref{prop:tilings}) gives the following.

\begin{corollary}\label[corollary]{cor:main}
There is a computable map $M\mapsto\bB_M=\bB_{T_M}$ from deterministic one-tape Turing machines to finite $\sigma$-structures with $\bA\to\bB_M$ such that \cref{thm:main}\textup{(a)} holds if $M$ does not halt on the blank tape and \cref{thm:main}\textup{(b)} holds if $M$ halts; moreover, if $M$ does not halt, the search version of $\PCSP(\bA,\bB_M)$ is solvable in deterministic polynomial time.
Consequently:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \textup{(Unconditional.)} Every set $\mathcal{S}$ of finite templates containing $\set{(\bA,\bB_M):M\text{ does not halt}}$ and disjoint from $\set{(\bA,\bB_M):M\text{ halts}}$ is not recursively enumerable, and hence undecidable, even restricted to templates with the fixed left structure $\bA$.
In particular, no decidable set of finite templates contains every template decided by $\BLP$ and no template whose polymorphisms admit bounded nonempty lists as in \cref{thm:main}\textup{(b)}.
\item \textup{(Assuming $\PP\neq\NP$.)} The set of finite templates $(\bA',\bB')$ for which $\PCSP(\bA',\bB')$ is solvable in polynomial time is not recursively enumerable, and hence undecidable, even restricted to templates $(\bA,\bB)$ with the fixed eight-element left structure $\bA$.
The same holds for the search version.
\end{enumerate}
\end{corollary}

This concerns effective classification. Whether every individual finite-template PCSP is in $\PP$ or $\NP$-hard remains open.
If $\PP=\NP$, testing $\bX\to\bA$ makes every template tractable.
Under $\PP\ne\NP$, the corollary gives co-r.e.-hardness of recognizing tractability, with no matching upper bound here.

\subsection*{How the reduction works}

The right structure $\bB_T$ consists of finite \emph{records} over $D=[8]$.
A record on a finite set picks a nonempty support, totally preorders the nonempty subsets of the support (\emph{events}) as if measured by a probability distribution on a dyadic scale, records level differences truncated at~$2$, and paints each ordered pair of events with a tile from $\cT$ so that replacing an event by a subevent one level down advances the corresponding tile coordinate by one step in $T$.
When a tiling exists, probability distributions produce records via level $\floor{-\log_2 p(U)}$, commuting with pushforwards; this gives $\BLP$ rounding and symmetric polymorphisms of all arities.
Conversely, because every record axiom involves at most three events (at most $2^3=8$ Boolean regions), every $n$-ary polymorphism \emph{is} the pushforward of a unique $T$-record over $[n]$.
Without a tiling, let $h(T)$ be the least $h$ such that the $h\times h$ square has no tiling. Then no nested chain of events can take $h(T)-1$ consecutive unit steps beginning at the full support; descending from the support by splitting finds a singleton of rank $<h(T)$, while a halving argument bounds the number of such singletons by $2^{h(T)}-1$.
Under any minor map $\pi$, a fibre comes no later than its members and passing to fibre unions only deletes rank classes, giving $\pi(I(f))\subseteq I(f^\pi)$.
A polymorphism may depend on coordinates outside its list; what the reduction needs is only that the lists are nonempty, of bounded size, and compatible with minors.
This yields $\NP$-hardness via a $k$-consistency reduction from 3-SAT.

\paragraph{Consequences.}
\cref{sec:tilings,sec:template,sec:lists,sec:reductions} give the reduction from machines and the proof of \cref{thm:main,cor:main}.
We obtain r.e.-hardness for both reduction questions on these templates (\cref{thm:reductions}).
The decision result transfers to balanced digraphs of height four (\cref{thm:digraph}).
We also study the recognition questions suggested by Brakensiek, Guruswami and Sandeep~\cite[Questions~1.1 and~1.2]{BGS23}.

For a non-halting machine, deterministic robust rounding has weak loss $O(1/\log(1/\eps))$ at strong loss $\eps$.
In the halting case there is a perfect-completeness $\NP$-hard gap.
Thus recognizing deterministic robust solvability is not r.e.\ under $\PP\ne\NP$ (\cref{thm:robust}).
No Unique Games hypothesis is needed for this family.
For the randomized versions with expected guarantees in \cref{sec:robust,sec:application}, the complexity separation used is $\NP\ne\RP$.

Finally, recognition for the exact basic $\SDP$ and for each fixed level $k\ge2$ of Sherali--Adams or sum-of-squares is co-r.e.-complete on the respective inputs of \cref{def:relaxations}, even with our fixed strong structure.
For either hierarchy, recognizing solvability at some level is co-r.e.-hard.
\cref{sec:sdp} gives explicit witnesses and explains the connection to Peng's consistency reduction.
\section{Preliminaries}\label{sec:prelim}

Write $\N=\set{0,1,2,\dots}$ and $[n]=\set{1,\dots,n}$ for integers $n\ge1$.
For $\alpha:X\to Y$, $S\subseteq X$, and $U\subseteq Y$, put $\alpha(S)=\set{\alpha(x):x\in S}$, $\im(\alpha)=\alpha(X)$, and $\alpha^{-1}(U)=\set{x\in X:\alpha(x)\in U}$.
Disjoint union is written $\sqcup$.

\subsection*{Structures and promise CSPs}

A \emph{signature} $\sigma$ is a finite set of relation symbols with positive integer arities.
A finite $\sigma$-\emph{structure} $\bA$ has a finite nonempty domain $A$ and a relation $R^{\bA}\subseteq A^r$ for each $r$-ary $R\in\sigma$.
A \emph{homomorphism} $h:\bA\to\bB$ is a map $h:A\to B$ preserving every relation: $(a_1,\dots,a_r)\in R^{\bA}\implies (h(a_1),\dots,h(a_r))\in R^{\bB}$.
We write $\bA\to\bB$ if such a homomorphism exists.

A \emph{template} is a pair $(\bA,\bB)$ of finite $\sigma$-structures with $\bA\to\bB$.
An \emph{instance} is a finite $\sigma$-structure $\bX$, viewed as a variable set $X$ with constraints $R(x_1,\dots,x_r)$ corresponding to tuples in $R^{\bX}$ (repeated variables inside a constraint are allowed).
A \emph{strong solution} is a homomorphism $\bX\to\bA$; a \emph{weak solution} is a homomorphism $\bX\to\bB$.
The decision problem $\PCSP(\bA,\bB)$ asks to accept if $\bX\to\bA$ and reject if $\bX\not\to\bB$; it is \emph{solvable in polynomial time} if some polynomial-time algorithm answers correctly on all instances satisfying this promise.
The \emph{search version} asks, given $\bX\to\bA$, to output $\bX\to\bB$.
We write $\CSP(\bA)=\PCSP(\bA,\bA)$.

\subsection*{Polymorphisms and minions}

For a finite set $I$, the direct power $\bA^I$ has domain $A^I$ (maps $x:I\to A$), with $(x^{(1)},\dots,x^{(r)})\in R^{\bA^I}$ iff $(x^{(1)}(i),\dots,x^{(r)}(i))\in R^{\bA}$ for all $i\in I$.
When $I=\emptyset$, $\bA^\emptyset$ has a single element, and every relation $R^{\bA^\emptyset}$ contains the constant tuple on it.
Write $\bA^n=\bA^{[n]}$.

An $n$-ary \emph{polymorphism} of $(\bA,\bB)$ ($n\ge1$) is a homomorphism $f:\bA^n\to\bB$; write $\Pol^{(n)}(\bA,\bB)$ for the set of $n$-ary polymorphisms and $\Pol(\bA,\bB)=\bigcup_{n\ge1}\Pol^{(n)}(\bA,\bB)$.
For $\pi:[n]\to[m]$ ($m\ge1$), the \emph{minor} $f^\pi\in\Pol^{(m)}(\bA,\bB)$ is defined by
\[
  f^\pi(a_1,\dots,a_m) = f(a_{\pi(1)},\dots,a_{\pi(n)}),
  \qquad\text{or equivalently } f^\pi(y)=f(y\circ\pi) \text{ for } y:[m]\to A.
\]
Then $f^{\id_{[n]}}=f$ and $(f^\pi)^\rho=f^{\rho\circ\pi}$; the same definition applies to homomorphisms $f:\bA^I\to\bB$ along $\rho:I\to J$ for finite nonempty sets $I,J$.
A polymorphism $f\in\Pol^{(n)}(\bA,\bB)$ is \emph{symmetric} if $f^\sigma=f$ for every permutation $\sigma$ of $[n]$ (so it depends only on the multiset of its arguments; this is the notion of~\cite[Definition~7.8]{BBKO21}, weaker than the totally symmetric operations of~\cite[Definition~7.3]{BBKO21}, which depend only on the set of arguments).
Numbered references to results in the literature follow the arXiv versions listed in the bibliography where one is listed (in particular version~3 of~\cite{BBKO21}, version~4 of~\cite{Larrauri25}, version~5 of~\cite{BGS23}, and version~4 of~\cite{CZ23hier}); the numbering of the published versions may differ.

Abstractly, a \emph{minion} $\mathcal{M}$ assigns a set $\mathcal{M}(n)$ to each $n\ge1$ and a minor operation $f\mapsto f^\pi:\mathcal{M}(n)\to\mathcal{M}(m)$ to each $\pi:[n]\to[m]$ with $f^{\id}=f$ and $(f^\pi)^\rho=f^{\rho\circ\pi}$.
A \emph{minion homomorphism} preserves arities and minors.
The \emph{minion of projections} $\cP$ has $\cP(n)=[n]$ and $i^\pi=\pi(i)$.

\subsection*{Basic linear programming relaxation and pushforwards}

For an instance $\bX$ over $\sigma$ and a finite $\sigma$-structure $\bA$, a \emph{$\BLP$ solution} consists of a probability distribution $p_x$ on $A$ for each $x\in X$ and a probability distribution $q_c$ on $R^{\bA}$ for each constraint $c=R(x_1,\dots,x_r)$ whose $i$-th marginal equals $p_{x_i}$ for every $i\in[r]$ (if $R^{\bA}=\emptyset$ and $c$ occurs, $\BLP$ is infeasible).
A strong solution gives a feasible $\BLP$ via point masses.
We say \emph{$\BLP$ decides $(\bA,\bB)$} if every instance with a $\BLP$ solution for $\bA$ has a weak solution $\bX\to\bB$; then $\BLP$ feasibility is a polynomial-time decision algorithm for $\PCSP(\bA,\bB)$.
By~\cite[Theorem~7.9]{BBKO21}, $\BLP$ decides $(\bA,\bB)$ iff $\Pol(\bA,\bB)$ has symmetric operations of all arities; we prove what we need directly.

For a probability distribution $p$ on a finite set $N$, write $\supp p=\set{x\in N:p(x)>0}$ and $p(U)=\sum_{x\in U}p(x)$.
For $\alpha:N\to N'$, the \emph{pushforward} $\pf{\alpha}p$ on $N'$ is $(\pf{\alpha}p)(y)=\sum_{x\in\alpha^{-1}(y)}p(x)$, so $(\pf{\alpha}p)(U')=p(\alpha^{-1}(U'))$, $\supp(\pf{\alpha}p)=\alpha(\supp p)$, and $\pf{(\beta\circ\alpha)}p=\pf{\beta}(\pf{\alpha}p)$.
\section{Seeded tilings}\label{sec:tilings}

A \emph{seeded tiling system} is a quadruple $T=(\cT,O,H,V)$ where $\cT$ is a finite set of tiles, $O\subseteq\cT$ is a nonempty subset of \emph{seeds}, and $H,V\subseteq\cT^2$.
A \emph{tiling of the quadrant} is a map $t:\N^2\to\cT$ with $t(0,0)\in O$, $(t(i,j),t(i+1,j))\in H$, and $(t(i,j),t(i,j+1))\in V$ for all $i,j\in\N$.
A \emph{tiling of the $h\times h$ square} ($h\ge1$) is a map $t:\set{0,\dots,h-1}^2\to\cT$ satisfying $t(0,0)\in O$, $(t(i,j),t(i+1,j))\in H$ for $i<h-1$, and $(t(i,j),t(i,j+1))\in V$ for $j<h-1$.
We say \emph{$T$ tiles} if it tiles the quadrant.

\begin{lemma}[Compactness]\label[lemma]{lem:compactness}
A seeded tiling system $T$ tiles if and only if it tiles the $h\times h$ square for every $h\ge1$.
If $T$ does not tile, there is a least integer $h=h(T)\ge2$ such that the $h\times h$ square has no tiling.
\end{lemma}

\begin{proof}
Restriction gives the forward direction.
Conversely, if every square has a tiling, form the rooted tree whose nodes at depth $h\ge1$ are tilings of $\set{0,\dots,h-1}^2$ with parent given by restriction to $\set{0,\dots,h-2}^2$ (and root the empty map).
Since $\cT$ is finite and every depth is nonempty, K\H{o}nig's lemma gives an infinite branch $(t_h)_{h\ge1}$; its union $t(i,j)=t_{\max(i,j)+1}(i,j)$ tiles $\N^2$.
Since $O\neq\emptyset$, the $1\times1$ square always has a tiling, so $h(T)\ge2$ whenever $T$ does not tile.
\end{proof}

We now give a self-contained proof of the classical encoding of deterministic Turing machines into seeded tiling systems~\cite{Wang90,vEB97} (used in the PCSP setting in~\cite[Proposition~4.2]{Larrauri25}), noting also polynomial-time computability of finite prefixes.

\begin{proposition}\label[proposition]{prop:tilings}
There is a computable map $M\mapsto T_M$ from deterministic one-tape Turing machines to seeded tiling systems such that:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item $T_M$ tiles if and only if $M$ does not halt on the blank tape;
\item if $M$ does not halt on the blank tape, $T_M$ has a tiling $t:\N^2\to\cT_M$ whose restriction to $\set{0,\dots,m-1}^2$ is computable in time polynomial in $m$ \textup{(}for fixed $M$\textup{)}.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $M=(Q,\Gamma,\sqcup,\delta,q_0)$ be a deterministic one-tape Turing machine with finite state set $Q$, tape alphabet $\Gamma\ni\sqcup$ (blank), start state $q_0$, and partial transition $\delta:Q\times\Gamma\rightharpoonup Q\times\Gamma\times\set{\mathsf{L},\mathsf{R}}$, on the one-way tape $\N$, starting at cell~$0$ on the all-blank tape and halting when $\delta$ is undefined; a left move at cell~$0$ leaves the head in place.
We first normalize $M$ computably: the new machine writes a fresh marker on cell~$0$ and moves right into the start state of $M$, simulates $M$ on cells $1,2,\dots$, and whenever it reads the marker it leaves it in place and moves right without changing its state.
It halts on the blank tape if and only if $M$ does, and it never moves left from cell~$0$.
From now on $M=(Q,\Gamma,\sqcup,\delta,q_0)$ denotes the normalized machine.
Halting on the blank tape is r.e.-complete, so non-halting is co-r.e.-complete.

Set $\Sigma=\Gamma\cup(Q\times\Gamma)$ (disjoint union) and take a wall symbol $\#\notin\Sigma$.
Whenever $M$ has not halted before time $j$, represent its configuration at time $j$ by $c_j:\N\to\Sigma$, with $c_j(i)=(q,s)$ if the head is at cell~$i$ in state $q$ reading $s$, and $c_j(i)=s$ otherwise; put $c_j(-1)=\#$.

Define the partial update map $\mathrm{next}:(\Sigma\cup\set{\#})\times\Sigma\times\Sigma\rightharpoonup\Sigma$: it is undefined if any of $a,b,c$ is a head symbol $(q,s)$ with $\delta(q,s)$ undefined; otherwise, applying the first applicable case,
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item if $b=(q,s)$ with $\delta(q,s)=(q',s',\cdot)$, return $s'$;
\item if $a=(q,s)$ with $\delta(q,s)=(q',s',\mathsf{R})$, return $(q',b)$;
\item if $c=(q,s)$ with $\delta(q,s)=(q',s',\mathsf{L})$, return $(q',b)$;
\item otherwise return $b$.
\end{enumerate}
Whenever~(ii) or~(iii) is reached, $b\in\Gamma$, so $\mathrm{next}$ takes values in $\Sigma$.
If $M$ has not halted before time $j$ and does not halt at time $j$, then $c_j$ has a single head that does not move left from cell~$0$, so cases~(i)--(iii) do not conflict and
\begin{equation}\label{eq:next-step}
  c_{j+1}(i) = \mathrm{next}\bigl(c_j(i-1),c_j(i),c_j(i+1)\bigr) \qquad (i\in\N).
\end{equation}

Define $T_M=(\cT_M,O_M,H_M,V_M)$ as follows.
$\cT_M$ consists of all $(a,b,c,\beta)$ with $a\in\Sigma\cup\set{\#}$, $b,c\in\Sigma$, $\beta\in\set{0,1}$, where the only tiles with $\beta=1$ are the three initial tiles $(\#,(q_0,\sqcup),\sqcup,1)$, $((q_0,\sqcup),\sqcup,\sqcup,1)$, and $(\sqcup,\sqcup,\sqcup,1)$.
Set $O_M=\set{(\#,(q_0,\sqcup),\sqcup,1)}$ (nonempty even on immediate halt).
Put $((a,b,c,\beta),(a',b',c',\beta'))\in H_M$ iff $a'=b$, $b'=c$, and $\beta=\beta'$.
Put $((a,b,c,\beta),(a',b',c',\beta'))\in V_M$ iff $\beta'=0$, $(a'=\#\iff a=\#)$, and $b'=\mathrm{next}(a,b,c)$ (requiring $\mathrm{next}(a,b,c)$ to be defined).
Clearly $M\mapsto T_M$ is computable.

If $M$ does not halt, define $t(i,j)=(c_j(i-1),c_j(i),c_j(i+1),[j=0])$ for $i,j\in\N$ (where $[j=0]$ is $1$ if $j=0$ and $0$ otherwise).
Row~$0$ uses only the three flag-$1$ tiles starting at the seed, rows $j>0$ have flag~$0$, $H_M$ holds by overlap and constant flag, and $V_M$ holds by~\eqref{eq:next-step} and $c_j(i-1)=\#\iff i=0$.
Thus $t$ tiles $\N^2$.
For fixed $M$, computing $t$ on $\set{0,\dots,m-1}^2$ requires only $c_j(i)$ for $0\le j<m$ and $-1\le i\le m$, obtained by simulating $m-1$ steps of $M$ on cells $0,\dots,m$ in $O(m^2)$ time.

Conversely, suppose $t:\N^2\to\cT_M$ tiles $\N^2$ and $M$ halts at time $s\in\N$.
We prove by induction on $j\in\set{0,\dots,s}$ that $t(i,j)=(c_j(i-1),c_j(i),c_j(i+1),[j=0])$ for all $i\in\N$.
At $j=0$, $t(0,0)\in O_M$ gives $t(0,0)=(\#,(q_0,\sqcup),\sqcup,1)$; $H_M$ propagates $\beta=1$ along row~$0$, and matching $(a',b')=(b,c)$ among the three flag-$1$ tiles uniquely forces $t(1,0)=((q_0,\sqcup),\sqcup,\sqcup,1)$ and $t(i,0)=(\sqcup,\sqcup,\sqcup,1)$ for all $i\ge2$.
Assume the claim holds at row $j<s$, and write $t(i,j+1)=(a_i,b_i,e_i,\beta_i)$.
By $V_M$ and~\eqref{eq:next-step}, $\beta_i=0$ and $b_i=c_{j+1}(i)$ for all $i\in\N$.
For $i=0$, $V_M$ forces $a_0=\#=c_{j+1}(-1)$; for $i\ge1$, $H_M$ forces $a_i=b_{i-1}=c_{j+1}(i-1)$; and for all $i\in\N$, $H_M$ forces $e_i=b_{i+1}=c_{j+1}(i+1)$.
This completes the induction.
At $j=s$, if the head is at cell~$p$ with halting symbol $c_s(p)=(q,a)$, then $\mathrm{next}(c_s(p-1),c_s(p),c_s(p+1))$ is undefined, contradicting $(t(p,s),t(p,s+1))\in V_M$.
Hence $T_M$ does not tile.
(The same induction on a finite $h\times h$ square forces $t(i,j)$ whenever $i+j\le h-1$ and $j\le s$. Since the head is at a cell $p\le s$ at time $s$, the $(2s+2)\times(2s+2)$ square has no tiling.)
\end{proof}
\section{The templates}\label{sec:template}

Fix the eight-element domain $D=[8]$ and the finite signature $\sigma$ consisting of a unary symbol $U_S$ for every subset $S\subseteq D$ (including $S=\emptyset$) and a binary symbol $E_\alpha$ for every map $\alpha:D\to D$.
Define the fixed left $\sigma$-structure $\bA$ with domain $D$ by $U_S^{\bA}=S$ and $E_\alpha^{\bA}=\set{(a,\alpha(a)):a\in D}$.

\begin{definition}[Record]\label[definition]{def:record}
Let $T=(\cT,O,H,V)$ be a seeded tiling system and let $N$ be a finite set.
A \emph{$T$-record} (or \emph{record}) over $N$ is a quadruple $r=(P,\pre,d,\tau)$ satisfying:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{Support:} $P\subseteq N$ is nonempty; its \emph{events} are the nonempty subsets $\Ev(P)=\set{U\subseteq P:U\neq\emptyset}$.
\item \emph{Preorder:} $\pre$ is a total preorder on $\Ev(P)$ with $U\supseteq W\implies U\pre W$.
Write $U\tie W$ for $U\pre W\pre U$ and $U\spre W$ for $U\pre W$ with $W\not\pre U$.
\item \emph{Distance:} $d(U,W)\in\set{0,1,2}$ is defined for every pair $U\pre W$ in $\Ev(P)$, with $d(U,W)=0\iff U\tie W$ and $d(U,Z)=\min(2,d(U,W)+d(W,Z))$ whenever $U\pre W\pre Z$.
\item \emph{Split rule:} for every $U\in\Ev(P)$ and every partition $U=U_1\sqcup U_2$ into nonempty sets, $U_1$ and $U_2$ do not both tie $U$, and $d(U,U_i)\le1$ for at least one $i\in\set{1,2}$.
\item \emph{Tiles:} $\tau:\Ev(P)^2\to\cT$ satisfies $\tau(P,P)\in O$, and whenever $U',U,W\in\Ev(P)$ satisfy $U'\subseteq U$ and $d(U,U')=1$, both $(\tau(U,W),\tau(U',W))\in H$ and $(\tau(W,U),\tau(W,U'))\in V$.
\end{enumerate}
We write $r=(P_r,\pre_r,d_r,\tau_r)$ when disambiguating records.
\end{definition}

Note that every axiom~(2)--(5) involves at most three events of $\Ev(P)$.
Given a record $r=(P,\pre,d,\tau)$ over $N$ and a map $\alpha:N\to N'$, its \emph{pushforward} $\pf{\alpha}r=(P',\pre',d',\tau')$ over $N'$ has support $P'=\alpha(P)$ and all data pulled back along $\pb{\alpha}U'=\alpha^{-1}(U')\cap P$ for $U'\in\Ev(P')$: $U'\pre' W'\iff \pb{\alpha}U'\pre\pb{\alpha}W'$, $d'(U',W')=d(\pb{\alpha}U',\pb{\alpha}W')$, and $\tau'(U',W')=\tau(\pb{\alpha}U',\pb{\alpha}W')$.

\begin{lemma}\label[lemma]{lem:pushforward}
Let $r=(P,\pre,d,\tau)$ be a $T$-record over a finite set $N$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item For every map $\alpha:N\to N'$ to a finite set $N'$, $\pf{\alpha}r$ is a $T$-record over $N'$.
\item $\pf{(\id_N)}r=r$; more generally, if $\alpha:N\to N$ fixes every element of $P$, then $\pf{\alpha}r=r$.
\item For any maps $\alpha:N\to N'$ and $\beta:N'\to N''$, we have $\pf{(\beta\circ\alpha)}r=\pf{\beta}(\pf{\alpha}r)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), $P'=\alpha(P)$ is nonempty, and every $U'\in\Ev(P')$ meets $\alpha(P)$ so $\pb{\alpha}U'=\alpha^{-1}(U')\cap P\in\Ev(P)$.
The map $\pb{\alpha}:\Ev(P')\to\Ev(P)$ preserves inclusions, disjointness, and unions, and satisfies $\pb{\alpha}(P')=P$.
Hence conditions~(2)--(5) of \cref{def:record} for $\pf{\alpha}r$ follow directly from those for $r$.
For~(2), if $\alpha|_P=\id_P$ then $\alpha(P)=P$ and $\pb{\alpha}U=U$ for all $U\in\Ev(P)$.
For~(3), $(\beta\circ\alpha)(P)=\beta(\alpha(P))$, and for every nonempty $U''\subseteq\beta(\alpha(P))$,
\[
  \pb{\alpha}(\pb{\beta}U'') = \alpha^{-1}\bigl(\beta^{-1}(U'')\cap\alpha(P)\bigr)\cap P
  = (\beta\circ\alpha)^{-1}(U'')\cap P = \pb{(\beta\circ\alpha)}U'',
\]
since $\alpha^{-1}(\alpha(P))\supseteq P$.
Thus $\pf{(\beta\circ\alpha)}r=\pf{\beta}(\pf{\alpha}r)$.
\end{proof}

Now define $\bB_T$ to be the finite $\sigma$-structure whose domain $\cR_T$ is the set of all $T$-records over $D$, with relations $U_S^{\bB_T}=\set{r\in\cR_T:P_r\subseteq S}$ ($S\subseteq D$; note $U_\emptyset^{\bB_T}=\emptyset$) and $E_\alpha^{\bB_T}=\set{(r,\pf{\alpha}r):r\in\cR_T}$ ($\alpha:D\to D$).
Since $D$ and $\cT$ are finite, $\bB_T$ is computable from $T$ by exhaustive enumeration.
Fixing one seed $o_0\in O$, the \emph{Dirac record} $\delta_a\in\cR_T$ with support $\set{a}$, $d(\set{a},\set{a})=0$, and $\tau(\set{a},\set{a})=o_0$ satisfies $\delta_a\in U_S^{\bB_T}\iff a\in S$ and $\pf{\alpha}\delta_a=\delta_{\alpha(a)}$, so $a\mapsto\delta_a$ is a homomorphism $\bA\to\bB_T$.

\begin{lemma}\label[lemma]{lem:rec}
Let $t:\N^2\to\cT$ be a tiling of the quadrant for $T$, and let $\theta\in[0,1)$.
For any finite set $N$ and probability distribution $p$ on $N$, define $\rec_{t,\theta}(p)=(P,\pre,d,\tau)$ over $N$ by $P=\supp p$, level $\ell(U)=\floor{-\log_2 p(U)+\theta}$ for $U\in\Ev(P)$, $U\pre W\iff\ell(U)\le\ell(W)$, $d(U,W)=\min(2,\ell(W)-\ell(U))$ for $U\pre W$, and $\tau(U,W)=t(\ell(U),\ell(W))$.
Then:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item $\rec_{t,\theta}(p)$ is a $T$-record over $N$;
\item $\rec_{t,\theta}(\pf{\alpha}p)=\pf{\alpha}\rec_{t,\theta}(p)$ for every map $\alpha:N\to N'$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $P=\supp p$ is nonempty and $0<p(U)\le1$ for $U\in\Ev(P)$, we have $\ell(U)\in\N$ and $\ell(P)=\floor{\theta}=0$.
For every $k\in\N$,
\begin{equation}\label{eq:level-bin}
  \ell(U)=k \iff k\le -\log_2 p(U)+\theta<k+1 \iff 2^{\theta-k-1}<p(U)\le 2^{\theta-k}.
\end{equation}
Axiom~(2) holds because $U\supseteq W\implies p(U)\ge p(W)\implies\ell(U)\le\ell(W)$.
Axiom~(3) holds because $\min(2,a+b)=\min(2,\min(2,a)+\min(2,b))$ for all $a,b\in\N$.
For the split rule~(4), let $U=U_1\sqcup U_2$ with $\ell(U)=k$.
If $\ell(U_1)=\ell(U_2)=k$, then~\eqref{eq:level-bin} gives $p(U)=p(U_1)+p(U_2)>2^{\theta-k-1}+2^{\theta-k-1}=2^{\theta-k}$, contradicting $p(U)\le 2^{\theta-k}$.
Moreover, some $i\in\set{1,2}$ has $p(U_i)\ge p(U)/2$, so $-\log_2 p(U_i)+\theta\le -\log_2 p(U)+1+\theta$, giving $\ell(U_i)\le\ell(U)+1$ and $d(U,U_i)\le1$.
For~(5), $\tau(P,P)=t(0,0)\in O$, and $U'\subseteq U$ with $d(U,U')=1$ implies $\ell(U')=\ell(U)+1$, so $(\tau(U,W),\tau(U',W))=(t(\ell(U),\ell(W)),t(\ell(U)+1,\ell(W)))\in H$ and similarly for $V$.
This proves~(1).

For~(2), $\supp(\pf{\alpha}p)=\alpha(P)$, and for every $U'\in\Ev(\alpha(P))$, $(\pf{\alpha}p)(U')=p(\alpha^{-1}(U'))=p(\pb{\alpha}U')$, so all levels (and hence $\pre,d,\tau$) match those of $\pf{\alpha}\rec_{t,\theta}(p)$.
\end{proof}

We now prove \cref{thm:main}(a) and the polynomial-time search guarantee of \cref{cor:main}.

\begin{proposition}\label[proposition]{prop:tiling-case}
Suppose $T$ tiles the quadrant.
Then:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item $\BLP$ decides $\PCSP(\bA,\bB_T)$;
\item $\Pol(\bA,\bB_T)$ contains a symmetric operation of every arity $n\ge1$;
\item if $T=T_M$ for a non-halting deterministic Turing machine $M$ as in \cref{prop:tilings}, the search version of $\PCSP(\bA,\bB_{T_M})$ is solvable in deterministic polynomial time.
\end{enumerate}
\end{proposition}

\begin{proof}
Fix a tiling $t:\N^2\to\cT$.
For~(1), let $((p_x)_{x\in X},(q_c)_c)$ be a $\BLP$ solution of an instance $\bX$, and put $h(x)=\rec_{t,0}(p_x)$.
For a unary constraint $c=U_S(x)$, $q_c$ is supported on $S$, so $\supp p_x\subseteq S$ and $h(x)\in U_S^{\bB_T}$.
For a binary constraint $c=E_\alpha(x,y)$ (including loops $x=y$), $q_c$ is supported on $\set{(a,\alpha(a)):a\in D}$ with marginals $p_x$ and $p_y$, so $q_c(a,\alpha(a))=p_x(a)$ and
\[
  p_y(b) = \sum_{a:\alpha(a)=b} q_c(a,\alpha(a)) = \sum_{a:\alpha(a)=b} p_x(a) = (\pf{\alpha}p_x)(b) \qquad (b\in D).
\]
Thus $p_y=\pf{\alpha}p_x$, so $h(y)=\rec_{t,0}(\pf{\alpha}p_x)=\pf{\alpha}h(x)$ by \cref{lem:rec}(2).
Hence $h:\bX\to\bB_T$ is a weak solution.
(Only existence of $t$, not computability, is used.)

For~(2), let $u_n$ be the uniform distribution on $[n]$, set $R_n=\rec_{t,0}(u_n)$, and define $f_n(x)=\pf{x}R_n=\rec_{t,0}(\pf{x}u_n)$ for $x:[n]\to D$.
If $x\in S^n$, then $P_{f_n(x)}=x([n])\subseteq S$; for $\alpha:D\to D$, $f_n(\alpha\circ x)=\pf{(\alpha\circ x)}R_n=\pf{\alpha}f_n(x)$ by \cref{lem:pushforward}(3).
Hence $f_n\in\Pol^{(n)}(\bA,\bB_T)$.
For any permutation $\sigma$ of $[n]$, $\pf{\sigma}u_n=u_n$ implies $\pf{\sigma}R_n=R_n$, so $f_n^\sigma(x)=\pf{x}(\pf{\sigma}R_n)=f_n(x)$.

For~(3), let $t$ be the tiling of \cref{prop:tilings}(2) for a fixed non-halting $M$.
Given $\bX\to\bA$, solve the $\BLP$ linear program in deterministic polynomial time to obtain a rational basic feasible solution $((p_x),(q_c))$ whose positive denominators are all at most $2^B$, with $B$ polynomial in the size of $\bX$.
Then every positive $p_x(U)=\alpha/\beta$ satisfies $p_x(U)\ge 2^{-B}$, so $\ell(U)=\floor{-\log_2 p_x(U)}\in\set{0,\dots,B}$ is found exactly as the unique $k$ with $\alpha\cdot 2^k\le\beta<\alpha\cdot 2^{k+1}$.
Computing the $(B+1)\times(B+1)$ prefix of $t$ in time polynomial in $B$ (\cref{prop:tilings}(2)) yields the weak solution $x\mapsto\rec_{t,0}(p_x)$ in polynomial time.
\end{proof}
\section{Polymorphisms as records and coordinate lists}\label{sec:lists}

We now show that $\Pol(\bA,\bB_T)$ is isomorphic to the minion of $T$-records under pushforward.
When $T$ does not tile, a bound on chains of unit steps that start at the support, together with a halving argument, then yields short nonempty coordinate lists preserved by every minor.

\begin{proposition}\label[proposition]{prop:structure}
Let $T$ be a seeded tiling system and let $n\ge1$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item For every $T$-record $R$ over $[n]$, the map $f_R:D^n\to\cR_T$, $f_R(x)=\pf{x}R$, belongs to $\Pol^{(n)}(\bA,\bB_T)$.
\item Conversely, for every $f\in\Pol^{(n)}(\bA,\bB_T)$, there is a unique $T$-record $R_f$ over $[n]$ such that $f(x)=\pf{x}R_f$ for all $x:[n]\to D$.
\item For all $n,m\ge1$, $f\in\Pol^{(n)}(\bA,\bB_T)$, and $\pi:[n]\to[m]$, we have $R_{f^\pi}=\pf{\pi}R_f$.
\end{enumerate}
Hence $f\mapsto R_f$ is an isomorphism from $\Pol(\bA,\bB_T)$ to the minion of $T$-records with pushforward as minor; symmetric polymorphisms correspond to records fixed by all permutations.
\end{proposition}

\begin{proof}
Part~(1) follows directly from \cref{lem:pushforward}(3) as in \cref{prop:tiling-case}(2): $x\in S^n\implies P_{f_R(x)}=x(P_R)\subseteq S$, and $f_R(\alpha\circ x)=\pf{(\alpha\circ x)}R=\pf{\alpha}f_R(x)$.

For~(2), fix $f\in\Pol^{(n)}(\bA,\bB_T)$.
Preserving $E_\alpha$ and $U_{\im(x)}$ gives, for every $x:[n]\to D$ and $\alpha:D\to D$,
\begin{equation}\label{eq:equivariance}
  f(\alpha\circ x) = \pf{\alpha}f(x) \qquad\text{and}\qquad P_{f(x)} \subseteq \im(x).
\end{equation}

\emph{Step~1: Support $J_f$.}
For $S\subseteq[n]$, let $\chi_S:[n]\to D$ be $\chi_S(i)=1$ if $i\in S$ and $2$ if $i\notin S$; call $S$ \emph{active} if $1\in P_{f(\chi_S)}$.
For any $x:[n]\to D$ and $U\subseteq D$, defining $\alpha:D\to D$ to send $U$ to $1$ and $D\setminus U$ to $2$ gives $\alpha\circ x=\chi_{x^{-1}(U)}$, so~\eqref{eq:equivariance} yields $P_{f(\chi_{x^{-1}(U)})}=\alpha(P_{f(x)})$, and hence
\begin{equation}\label{eq:activity-test}
  U\cap P_{f(x)}\neq\emptyset \iff x^{-1}(U)\text{ is active}.
\end{equation}
Since $\im(\chi_\emptyset)=\set{2}$ and $\im(\chi_{[n]})=\set{1}$, support containment gives that $\emptyset$ is inactive and $[n]$ is active.
For any $S_1,S_2\subseteq[n]$, the four-cell coding $x(i)=1+\mathbf{1}_{S_1}(i)+2\mathbf{1}_{S_2}(i)$ has $S_1=x^{-1}(\set{2,4})$, $S_2=x^{-1}(\set{3,4})$, and $S_1\cup S_2=x^{-1}(\set{2,3,4})$; by~\eqref{eq:activity-test}, $S_1\cup S_2$ is active iff $\set{2,3,4}\cap P_{f(x)}\neq\emptyset$ iff $S_1$ is active or $S_2$ is active.
By finite induction, $S\subseteq[n]$ is active iff $S\cap J_f\neq\emptyset$, where $J_f=\set{i\in[n]:\set{i}\text{ is active}}$ is nonempty (as $[n]$ is active).
Applying~\eqref{eq:activity-test} to singletons $U=\set{a}$ gives $P_{f(x)}=x(J_f)$ for every $x:[n]\to D$.

\emph{Step~2: Insensitivity off $J_f$ for four-valued maps.}
Suppose $u,v:[n]\to\set{1,2,3,4}$ satisfy $u|_{J_f}=v|_{J_f}$.
Let $u_0$ agree with $u$ on $J_f$ and equal $1$ outside $J_f$.
Define $w:[n]\to D=[8]$ by $w(i)=u(i)$ for $i\in J_f$ and $w(i)=u(i)+4$ for $i\notin J_f$, and let $\beta_1,\beta_2:D\to D$ fix $\set{1,2,3,4}$ pointwise while setting $\beta_1(a)=a-4$ and $\beta_2(a)=1$ for $a\in\set{5,6,7,8}$.
Then $\beta_1\circ w=u$, $\beta_2\circ w=u_0$, and $P_{f(w)}=w(J_f)\subseteq\set{1,2,3,4}$.
By~\eqref{eq:equivariance} and \cref{lem:pushforward}(2), $f(u)=\pf{(\beta_1)}f(w)=f(w)=\pf{(\beta_2)}f(w)=f(u_0)$; symmetrically $f(v)=f(u_0)=f(u)$.

\emph{Step~3: Well-defined pair readings.}
Say that $x:[n]\to D$ \emph{separates} $S\in\Ev(J_f)$ if $x^{-1}(x(S))\cap J_f=S$.
For $S_1,S_2\in\Ev(J_f)$, define $z_{S_1,S_2}:[n]\to\set{1,2,3,4}$ by $z_{S_1,S_2}(i)=1+\mathbf{1}_{S_1}(i)+2\mathbf{1}_{S_2}(i)$, which separates $S_1$ and $S_2$.
Suppose any $x:[n]\to D$ separates $S_1$ and $S_2$, and put $z=z_{S_1,S_2}$.
Define $\alpha:D\to\set{1,2,3,4}$ by $\alpha(a)=1+\mathbf{1}_{x(S_1)}(a)+2\mathbf{1}_{x(S_2)}(a)$.
For $i\in J_f$, separation gives $x(i)\in x(S_r)\iff i\in S_r$ ($r\in\set{1,2}$), so $(\alpha\circ x)|_{J_f}=z|_{J_f}$.
By Step~2 and~\eqref{eq:equivariance}, $\pf{\alpha}f(x)=f(\alpha\circ x)=f(z)$.
Moreover, for $a=x(i)\in P_{f(x)}=x(J_f)$ ($i\in J_f$), $\alpha(a)=z(i)\in z(S_r)\iff i\in S_r\iff a\in x(S_r)$, so $\pb{\alpha}(z(S_r))=x(S_r)$.
Hence $\pre$, $d$, and $\tau$ on $(x(S_1),x(S_2))$ in $f(x)$ coincide with those on $(z(S_1),z(S_2))$ in $f(z)$.

\emph{Step~4: Construction of $R_f$ and record axioms.}
Define $R_f=(J_f,\pre,d,\tau)$ by reading $S_1\pre S_2$, $d(S_1,S_2)$, and $\tau(S_1,S_2)$ from $(z(S_1),z(S_2))$ in $f(z)$ for $z=z_{S_1,S_2}$.
Given any three events $S_1,S_2,S_3\in\Ev(J_f)$, the eight-cell coding $w(i)=1+\mathbf{1}_{S_1}(i)+2\mathbf{1}_{S_2}(i)+4\mathbf{1}_{S_3}(i)$ into $D=[8]$ separates all three.
By Step~3, the data of $R_f$ on $\set{S_1,S_2,S_3}$ match those of the record $f(w)$ on $\set{w(S_1),w(S_2),w(S_3)}$.
Since $S_1\supseteq S_2\implies w(S_1)\supseteq w(S_2)$ and a partition $S_1=S_2\sqcup S_3$ gives a partition $w(S_1)=w(S_2)\sqcup w(S_3)$ (by separation on $J_f$), every axiom~(2)--(5) of \cref{def:record} transfers from $f(w)$ (and $\tau(J_f,J_f)\in O$ from $z_{J_f,J_f}$).
Thus $R_f$ is a $T$-record over $[n]$.

\emph{Step~5: Representation and uniqueness.}
For any $x:[n]\to D$, $P_{f(x)}=x(J_f)=P_{\pf{x}R_f}$.
For any $U',W'\in\Ev(x(J_f))$, setting $S_1=\pb{x}U'$ and $S_2=\pb{x}W'$ gives $x(S_1)=U'$, $x(S_2)=W'$, and $x^{-1}(x(S_r))\cap J_f=S_r$, so $x$ separates $S_1,S_2$.
By Step~3, the data of $f(x)$ on $(U',W')$ match those of $R_f$ on $(\pb{x}U',\pb{x}W')$, so $f(x)=\pf{x}R_f$.
If $R$ is any record over $[n]$ with $f(x)=\pf{x}R$ for all $x$, evaluating at $\chi_{\set{i}}$ gives $P_R=J_f$, and evaluating at $z_{S_1,S_2}$ fixes all pair data on $(S_1,S_2)$, so $R=R_f$.

For~(3), for every $y:[m]\to D$, $f^\pi(y)=f(y\circ\pi)=\pf{(y\circ\pi)}R_f=\pf{y}(\pf{\pi}R_f)$ by \cref{lem:pushforward}(3); uniqueness in~(2) gives $R_{f^\pi}=\pf{\pi}R_f$.
\end{proof}

\subsection*{Ranks and coordinate lists}

For a record $R=(P,\pre,d,\tau)$ over a finite set $N$, the tie classes of $\tie$ on $\Ev(P)$ are linearly ordered by $\pre$.
Define the \emph{rank} $\rk_R(U)\in\N$ of $U\in\Ev(P)$ as the number of tie classes strictly preceding the class of $U$.
Then $\rk_R(U)\le\rk_R(W)\iff U\pre W$, $U\supseteq W\implies\rk_R(U)\le\rk_R(W)$, and $\rk_R(P)=0$.
Moreover, if $U\pre W$ and $d(U,W)=1$, then $\rk_R(W)=\rk_R(U)+1$: $d(U,W)=1$ excludes $U\tie W$, and any event $Z$ with $U\spre Z\spre W$ would have $d(U,Z),d(Z,W)\ge1$, forcing $d(U,W)=\min(2,d(U,Z)+d(Z,W))=2$.

\begin{lemma}\label[lemma]{lem:ranks}
Suppose $T$ does not tile, with $h=h(T)\ge2$ as in \cref{lem:compactness}.
For every finite set $N$ and every $T$-record $R=(P,\pre,d,\tau)$ over $N$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item there is no chain $P=S_0\supseteq S_1\supseteq\dots\supseteq S_{h-1}$ in $\Ev(P)$ with $d(S_i,S_{i+1})=1$ for all $0\le i\le h-2$;
\item there exists $i\in P$ with $\rk_R(\set{i})<h$ \textup{(}in fact $\rk_R(\set{i})\le h-2$\textup{)};
\item for every $j\ge0$, there are at most $2^{j+1}-1$ pairwise disjoint events in $\Ev(P)$ of rank at most $j$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), if such a chain existed, $t(i,j)=\tau(S_i,S_j)$ on $\set{0,\dots,h-1}^2$ would satisfy $t(0,0)=\tau(P,P)\in O$, $(t(i,j),t(i+1,j))\in H$, and $(t(i,j),t(i,j+1))\in V$ by \cref{def:record}(5), tiling the $h\times h$ square, contrary to the choice of $h$.

For~(2), build a strictly decreasing sequence $P=U_0\supsetneq U_1\supsetneq\dots\supsetneq U_m=\set{i}$ in $\Ev(P)$ by splitting each nonsingleton $U_s$ into two nonempty parts and keeping a part $U_{s+1}$ with $d(U_s,U_{s+1})\le1$ (by the split rule).
At each step, $\rk_R(U_{s+1})-\rk_R(U_s)=d(U_s,U_{s+1})\in\set{0,1}$, so the ranks visit every integer $0,1,\dots,r:=\rk_R(\set{i})$.
For each $0\le k\le r$, let $s_k$ be the least index with $\rk_R(U_s)=k$ and set $S_k=U_{s_k}$.
Then $S_0=P\supseteq S_1\supseteq\dots\supseteq S_r$.
For $0\le k<r$, $U_{s_{k+1}-1}$ ties $S_k$ and satisfies $d(U_{s_{k+1}-1},S_{k+1})=1$, so truncated additivity gives $d(S_k,S_{k+1})=\min(2,0+1)=1$.
By~(1), $r\le h-2<h$.

We prove~(3) by induction on $j\ge0$.
For $j=0$, two disjoint rank-$0$ events $U_1,U_2$ would both tie $U_1\cup U_2$ (which has rank $0$), violating the split rule; hence at most $1=2^{0+1}-1$ exists.
For $j\ge1$, suppose $U_1,\dots,U_{2^{j+1}}$ are pairwise disjoint events of rank $\le j$, and set $W_s=U_{2s-1}\cup U_{2s}$ ($1\le s\le 2^j$).
Then $\rk_R(W_s)\le j$, and equality $\rk_R(W_s)=j$ would force both $U_{2s-1},U_{2s}$ to tie $W_s$, violating the split rule.
Hence the $2^j$ disjoint events $W_1,\dots,W_{2^j}$ all have rank $\le j-1$, contradicting the induction hypothesis.
\end{proof}

\begin{lemma}\label[lemma]{lem:lists}
Suppose $T$ does not tile, with $h=h(T)\ge2$ and $d=d(T)=2^h-1$.
For any finite set $N$ and any $T$-record $R$ over $N$, put $I(R)=\set{i\in P_R:\rk_R(\set{i})<h}\subseteq N$.
Then:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item $1\le\abs{I(R)}\le d$;
\item $\pi(I(R))\subseteq I(\pf{\pi}R)$ for every map $\pi:N\to N'$.
\end{enumerate}
For $f\in\Pol^{(n)}(\bA,\bB_T)$, put $I(f)=I(R_f)\subseteq[n]$.
Then $1\le\abs{I(f)}\le d$, $\pi(I(f))\subseteq I(f^\pi)$ for all $\pi:[n]\to[m]$, and $\Pol(\bA,\bB_T)$ has no symmetric operation of arity $>d$.
\end{lemma}

\begin{proof}
Part~(1) follows from \cref{lem:ranks}(2) and~(3) with $j=h-1$ (applied to the singletons $\set{i}$ for $i\in I(R)$).
For~(2), take $i\in I(R)$; then $\pi(i)\in\pi(P_R)=P_{\pf{\pi}R}$.
By definition of $\pf{\pi}R$, the pullback $\pb{\pi}:\Ev(P_{\pf{\pi}R})\to\Ev(P_R)$ preserves $\spre$ and $\tie$, so it injects the tie classes of $\pf{\pi}R$ strictly preceding $\set{\pi(i)}$ into those of $R$ strictly preceding $\pb{\pi}\set{\pi(i)}$.
Since $i\in\pb{\pi}\set{\pi(i)}$, we obtain
\[
  \rk_{\pf{\pi}R}(\set{\pi(i)}) \le \rk_R(\pb{\pi}\set{\pi(i)}) \le \rk_R(\set{i}) < h,
\]
so $\pi(i)\in I(\pf{\pi}R)$.
For polymorphisms, $\pi(I(f))=\pi(I(R_f))\subseteq I(\pf{\pi}R_f)=I(R_{f^\pi})=I(f^\pi)$ by \cref{prop:structure}(3).
If $f$ is symmetric of arity $n$, then $\sigma(I(f))\subseteq I(f)$ for every permutation $\sigma$ of $[n]$; since $I(f)\neq\emptyset$, transitivity forces $I(f)=[n]$, so $n\le d$.
\end{proof}

\begin{remark}
In the non-tiling case, $\NP$-hardness of $\PCSP(\bA,\bB_T)$ already follows from \cref{lem:lists} by~\cite[Corollary~5.13]{BBKO21} (which needs only $\pi(I(f))\cap I(f^\pi)\neq\emptyset$).
\cref{sec:reductions} gives a self-contained proof from 3-SAT without the PCP theorem and recovers the two reduction results of~\cite[Theorem~5.1]{Peng26} on our family.
\end{remark}
\section{Hardness and two reduction questions}\label{sec:reductions}

We now complete the proof of \cref{thm:main,cor:main} by proving $\NP$-hardness in the non-tiling case via a $k$-consistency reduction from 3-SAT (without the PCP theorem), and recover Peng's answers to both reduction questions of~\cite[Section~10]{Larrauri25}.
Peng~\cite[Sections~4--5]{Peng26} also uses induction on list size, the power construction, a permutation of disjoint lists and a parity obstruction.
Here the Boolean source has arity at most three, and we encode parity by partial sums on a complete graph.
For minion characterizations of Sherali--Adams and of consistency reductions using saturated powers, see~\cite[Corollary~6.13 and Theorem~6.14]{BHZ26}.

\subsection*{The fixed Boolean source template}

Fix the Boolean structure $\bC$ on $\set{0,1}$ with relations of arity at most $r_0=3$: ternary $\mathrm{OneIn3}^{\bC}=\set{(0,0,1),(0,1,0),(1,0,0)}$, the eight ternary clause relations $C_t^{\bC}=\set{0,1}^3\setminus\set{t}$ ($t\in\set{0,1}^3$), ternary $\mathrm{Add}^{\bC}=\set{(x,y,z)\in\set{0,1}^3:x+y\equiv z\pmod 2}$, and unary $P_0^{\bC}=\set{0}$, $P_1^{\bC}=\set{1}$.
Since $\bC$ contains all 3-SAT clauses, $\CSP(\bC)$ is $\NP$-complete.

\begin{lemma}\label[lemma]{lem:pol-C}
Every polymorphism of $\bC$ is a projection; thus $\Pol(\bC,\bC)\cong\cP$.
\end{lemma}

\begin{proof}
Projections preserve all relations.
Conversely, let $f:\set{0,1}^n\to\set{0,1}$ preserve $\mathrm{OneIn3}^{\bC}$, and put $\mu(S)=f(\mathbf{1}_S)\in\set{0,1}$ for $S\subseteq[n]$.
For every partition $[n]=S_1\sqcup S_2\sqcup S_3$ (allowing empty parts), applying $f$ coordinatewise gives $\mu(S_1)+\mu(S_2)+\mu(S_3)=1$.
The partition $([n],\emptyset,\emptyset)$ gives $\mu([n])+2\mu(\emptyset)=1$, forcing $\mu(\emptyset)=0$ and $\mu([n])=1$.
For disjoint $S,T\subseteq[n]$ with $U=[n]\setminus(S\cup T)$, comparing $(S,T,U)$ with $(S\cup T,\emptyset,U)$ gives $\mu(S\cup T)=\mu(S)+\mu(T)$.
Thus $\mu(S)=\sum_{i\in S}\mu(\set{i})$ and $\sum_{i=1}^n\mu(\set{i})=1$, so $\mu(\set{i_0})=1$ for a unique $i_0\in[n]$, giving $f(x)=x_{i_0}$.
\end{proof}

\subsection*{The list lemma}

The next lemma says that short lists of partial solutions that are closed under restriction force a global solution.
That some width $k$ depending on $d$, $r_0$ and $\abs{C}$ suffices also follows from the Combinatorial Gap Theorem of Barto and Kozik~\cite{BK22}; we give a direct proof with an explicit bound.

\begin{lemma}[List lemma]\label[lemma]{lem:listlemma}
Let $\bX$ be an instance of $\CSP(\bC)$ with all constraints of arity at most $r_0\ge1$.
Define $K(1)=r_0$ and $K(d)=\max(d,r_0)(K(d-1)+1)$ for $d\ge2$, and let $k\ge K(d)$.
Suppose every subset $S\subseteq X$ with $\abs{S}\le k$ has a nonempty set $L_S$ of at most $d$ partial solutions on $S$ \textup{(}assignments $s:S\to C$ satisfying every constraint whose variables lie in $S$\textup{)} such that $s\in L_S$ and $R\subseteq S$ imply $s|_R\in L_R$.
Then $\bX$ has a global solution $\bX\to\bC$.
\end{lemma}

\begin{proof}
We induct on $d\ge1$.
For $d=1$, each $L_{\set{x}}$ ($x\in X$) has size~$1$, defining $g:X\to C$.
For any constraint $c$ with variable set $S$ ($\abs{S}\le r_0\le k$), any $s\in L_S$ satisfies $s(x)=g(x)$ for all $x\in S$ by downward closure to $\set{x}$, so $g|_S=s$ satisfies $c$.

For $d\ge2$, set $t=K(d-1)+1$; then $t,r_0 t,dt\le k$.
Call $x\in X$ \emph{forced} if there exist $W_x\subseteq X$ with $x\in W_x$, $\abs{W_x}\le t$, and $c_x\in C$ such that $s(x)=c_x$ for all $s\in L_{W_x}$.
If every $x\in X$ is forced, set $g(x)=c_x$.
For any constraint $c$ on variable set $U$ ($\abs{U}\le r_0$), put $W=\bigcup_{x\in U}W_x$; then $\abs{W}\le r_0 t\le k$, and any $s\in L_W$ restricts to $s|_{W_x}\in L_{W_x}$ for each $x\in U$, giving $g|_U=s|_U$, which satisfies $c$.

Otherwise, some $x_0\in X$ is not forced: every $L_W$ with $x_0\in W$ and $\abs{W}\le t$ takes at least two values at $x_0$.
Let $\Lambda=\set{s(x_0):s\in L_{\set{x_0}}}$, so $1\le\abs{\Lambda}\le d$.
We claim that some $a\in\Lambda$ occurs at $x_0$ in $L_W$ for every $W\ni x_0$ of size at most $t$.
If instead every $a\in\Lambda$ were absent at $x_0$ from some $L_{W_a}$ with $x_0\in W_a$ and $\abs{W_a}\le t$, then $W=\bigcup_{a\in\Lambda}W_a$ would have $\abs{W}\le\abs{\Lambda}t\le dt\le k$; any $s\in L_W$ has $a:=s(x_0)\in\Lambda$ (restrict to $\set{x_0}\subseteq W$) and $s|_{W_a}\in L_{W_a}$ takes the value $a$ at $x_0$, a contradiction.

Fix such an $a\in C$.
For each $S\subseteq X$ with $\abs{S}\le K(d-1)=t-1$, put $S'=S\cup\set{x_0}$ ($\abs{S'}\le t$) and $L'_S=\set{s|_S:s\in L_{S'},\,s(x_0)=a}$.
Each $L'_S$ consists of partial solutions, is nonempty by the choice of $a$, has size at most $\abs{L_{S'}}-1\le d-1$ (as $x_0$ is not forced on $S'$), and is downward closed (for $R\subseteq S$, $s\in L_{S'}$ with $s(x_0)=a$ restricts to $s|_{R\cup\set{x_0}}\in L_{R\cup\set{x_0}}$).
By induction for $d-1$, $\bX$ has a global solution.
\end{proof}

\subsection*{Minion $(d,r)$-homomorphisms and $k$-consistency reductions}

Recall from~\cite[Definition~3]{BK22} that for minions $\mathcal{M},\mathcal{N}$ and integers $d,r\ge1$, a \emph{$(d,r)$-minion homomorphism} $\xi:\mathcal{M}\to\mathcal{N}$ maps each $f\in\mathcal{M}(n)$ to a subset $\xi(f)\subseteq\mathcal{N}(n)$ of size at most $d$ such that for every chain of minors $f_0\xrightarrow{\pi_{0,1}}f_1\xrightarrow{\pi_{1,2}}\dots\xrightarrow{\pi_{r-1,r}}f_r$ ($f_{s+1}=f_s^{\pi_{s,s+1}}$), there exist $0\le i<j\le r$ and $g\in\xi(f_i)$, $h\in\xi(f_j)$ with $g^{\pi_{i,j}}=h$, where $\pi_{i,j}=\pi_{j-1,j}\circ\dots\circ\pi_{i,i+1}$.

Recall from~\cite[Definition~3.10]{DO24} the \emph{$k$-consistency reduction} ($k\ge1$) from a finite $\tau$-structure $\bC$ to a finite $\sigma$-structure $\bA$.
Given a $\tau$-instance $\bX$, let $\binom{X}{\le k}$ be all subsets of $X$ of size at most $k$ (including $\emptyset$).
For $S\in\binom{X}{\le k}$ let $F^0_S$ be the set of all partial solutions $S\to C$ (maps satisfying every constraint whose variables lie in $S$; $F^0_\emptyset$ consists of the empty map), and for $R\subseteq S$ let $\rho^0_{S,R}:F^0_S\to F^0_R$ be restriction.
Starting from $F_S=F^0_S$, repeatedly prune until stable: for all $R\subseteq S$ in $\binom{X}{\le k}$, delete from $F_R$ any map not extending to $F_S$, and delete from $F_S$ any map whose restriction to $R$ is not in $F_R$.
Form $\bigsqcup_{S\in\binom{X}{\le k}}\bA^{F_S}$ (writing elements as $(S;b)$, $b:F_S\to A$) and quotient by identifying $(S;b\circ\rho_{S,R})$ with $(R;b)$ for all $R\subseteq S$ and $b:F_R\to A$, where $\rho_{S,R}:F_S\to F_R$ is the restriction map between the pruned sets; denote the output $\sigma$-structure by $\kappa_k^{\bC,\bA}(\bX)$.

For fixed $k,\bC,\bA$, $\kappa_k^{\bC,\bA}(\bX)$ is computed in polynomial time ($\abs{\binom{X}{\le k}}=O(\abs{X}^k)$ and $\abs{F_S}\le\abs{C}^k$).
The reduction is always \emph{complete}: if $s:\bX\to\bC$ is a global solution, then $s|_S$ survives pruning for every $S$, and $(S;b)\mapsto b(s|_S)$ descends to a strong solution $\kappa_k^{\bC,\bA}(\bX)\to\bA$.
It is \emph{sound} for $(\bA,\bB)$ if $\kappa_k^{\bC,\bA}(\bX)\to\bB\implies\bX\to\bC$ for every $\bX$.
For $\bB_T$ (which has $U_\emptyset^{\bB_T}=\emptyset$), if some $F_S$ becomes empty then the unique element of $\bA^{\emptyset}$ lies in $U_\emptyset^{\bA^\emptyset}$, so its class lies in the relation $U_\emptyset$ of the output, which precludes any homomorphism $\kappa_k^{\bC,\bA}(\bX)\to\bB_T$; if all $F_S$ are nonempty, homomorphisms $\kappa_k^{\bC,\bA}(\bX)\to\bB_T$ correspond bijectively to families of homomorphisms $f_S:\bA^{F_S}\to\bB_T$ satisfying
\begin{equation}\label{eq:gluing}
  f_S^{\rho_{S,R}} = f_R \qquad\text{for all } R\subseteq S\text{ in }\binom{X}{\le k}.
\end{equation}

\begin{theorem}\label{thm:reductions}
Let $\bC$ be the fixed Boolean structure above and $(\bA,\bB_T)$ the template of \cref{sec:template}.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item If $T$ does not tile, with $d=d(T)=2^{h(T)}-1$: $f\mapsto I(f)$ is a $(d,1)$-minion homomorphism $\Pol(\bA,\bB_T)\to\cP\cong\Pol(\bC,\bC)$; and for $k=K(d)$ \textup{(}$r_0=3$\textup{)}, $\kappa_k^{\bC,\bA}$ is a polynomial-time reduction from $\CSP(\bC)$ to $\PCSP(\bA,\bB_T)$.
In particular, $\PCSP(\bA,\bB_T)$ is $\NP$-hard.
\item If $T$ tiles: there is no $(d,r)$-minion homomorphism $\Pol(\bA,\bB_T)\to\cP$ for any $d,r\ge1$, and for every $k\ge1$ the $k$-consistency reduction from $\CSP(\bC)$ to $\PCSP(\bA,\bB_T)$ is not sound.
\item Consequently, unconditionally, both of the following are r.e.-hard \textup{(}hence not co-r.e., and undecidable\textup{)}, even for the fixed source template $(\bC,\bC)$ and fixed $\bA$: given $\bB$ with $\bA\to\bB$, is there a $(d,r)$-minion homomorphism $\Pol(\bA,\bB)\to\Pol(\bC,\bC)$ for some $d,r\ge1$; is there $k\ge1$ such that $\CSP(\bC)$ reduces to $\PCSP(\bA,\bB)$ by the $k$-consistency reduction.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), by \cref{lem:lists} the map $\xi(f)=I(f)\subseteq[n]=\cP(n)$ satisfies $1\le\abs{\xi(f)}\le d$, and for $f_1=f_0^\pi$ any $g\in I(f_0)$ has $g^\pi=\pi(g)\in I(f_1)$, so $\xi$ is a $(d,1)$-minion homomorphism.
For $k=K(d)$, suppose $\kappa_k^{\bC,\bA}(\bX)\to\bB_T$.
Then every $F_S$ is nonempty and we obtain $f_S:\bA^{F_S}\to\bB_T$ satisfying~\eqref{eq:gluing}.
By \cref{prop:structure} (indexing $F_S$ via a bijection with $[\abs{F_S}]$), each $f_S$ corresponds to a unique $T$-record $R_S$ over $F_S$ with $\pf{(\rho_{S,R})}R_S=R_R$.
Setting $L_S=I(R_S)\subseteq F_S$, \cref{lem:lists} gives $1\le\abs{L_S}\le d$ and $\rho_{S,R}(L_S)\subseteq I(\pf{(\rho_{S,R})}R_S)=L_R$, so $L$ is downward closed.
By \cref{lem:listlemma}, $\bX\to\bC$.
Thus $\kappa_k^{\bC,\bA}$ reduces the $\NP$-complete problem $\CSP(\bC)$ to $\PCSP(\bA,\bB_T)$.

For~(2), suppose $T$ tiles with tiling $t:\N^2\to\cT$.
If $\xi:\Pol(\bA,\bB_T)\to\cP$ were a $(d,r)$-minion homomorphism, choose a symmetric polymorphism $f\in\Pol^{(n)}(\bA,\bB_T)$ of arity $n=(r+1)d$ (\cref{prop:tiling-case}(2)).
Since $\abs{J}\le d$ for $J=\xi(f)$, choose $r+1$ pairwise disjoint subsets $J_0=J,J_1,\dots,J_r\subseteq[n]$ of size $\abs{J}$, and let $\sigma$ be a permutation cycling $J_0\to J_1\to\dots\to J_r\to J_0$ and fixing all other coordinates.
Since $f^\sigma=f$, the length-$r$ chain $f\xrightarrow{\sigma}f\xrightarrow{\sigma}\dots\xrightarrow{\sigma}f$ has $\pi_{i,j}=\sigma^{j-i}$ for $0\le i<j\le r$, mapping $J_0$ into $J_{j-i}$ (disjoint from $J_0$), contradicting the definition of $(d,r)$-minion homomorphism.

Next fix $k\ge1$ and choose $m>2k+3$.
On the complete graph $K_m$ with vertex set $V=[m]$ and edge set $E=\binom{V}{2}$, put $b_1=1$ and $b_v=0$ for $v\ge2$.
Form an instance $\bX$ of $\CSP(\bC)$ with edge variables $x_e$ ($e\in E$) and private partial-sum variables $s_{v,0},\dots,s_{v,m-1}$ for each $v\in V$: ordering the edges incident to $v$ as $e_{v,1},\dots,e_{v,m-1}$, impose $P_0(s_{v,0})$, $\mathrm{Add}(s_{v,j-1},x_{e_{v,j}},s_{v,j})$ ($1\le j\le m-1$), and $P_{b_v}(s_{v,m-1})$.
Any global solution satisfies $\sum_{e\ni v}x_e\equiv b_v\pmod 2$ for all $v$; summing over $V$ yields $0\equiv 1\pmod 2$, so $\bX\not\to\bC$.

For $U\subseteq V$, let $E(U)=\set{e\in E:e\cap U\neq\emptyset}$ and let $\Omega_U$ be all $\omega:E(U)\to\set{0,1}$ satisfying $\sum_{e\ni v}\omega(e)\equiv b_v\pmod 2$ for every $v\in U$.
If $q=\abs{U}\le 2k$ and $v\in V\setminus U$, the $m-1-q\ge3$ edges from $v$ to $V\setminus(U\cup\set{v})$ are unconstrained by $\omega\in\Omega_U$, so choosing $m-2-q$ of them freely uniquely determines the last to satisfy the equation at $v$; thus every $\omega\in\Omega_U$ has exactly $2^{m-q-2}$ extensions in $\Omega_{U\cup\set{v}}$.
By induction from $U=\emptyset$, each $\Omega_U$ ($\abs{U}\le 2k$) is nonempty, and its uniform distribution $\nu_U$ marginalizes to $\nu_{U'}$ for all $U'\subseteq U$.
Assign $V(x_e)=\set{u,w}$ for $e=\set{u,w}$ and $V(s_{v,j})=\set{v}$; for $S\in\binom{X}{\le k}$, $V(S)=\bigcup_{y\in S}V(y)$ has size $\le 2k$.
Each $\omega\in\Omega_{V(S)}$ induces a partial solution $\Phi_S(\omega)$ on $S$ via $x_e\mapsto\omega(e)$ and $s_{v,j}\mapsto\sum_{\ell=1}^j\omega(e_{v,\ell})\bmod 2$ (checking all constraints inside $S$ because the relevant vertex $v$ lies in $V(S)$).
Set $\mu_S=\pf{(\Phi_S)}\nu_{V(S)}$, a distribution on $F^0_S$; then $\pf{(\rho^0_{S,R})}\mu_S=\mu_R$ for all $R\subseteq S$ in $\binom{X}{\le k}$.
Consequently, for $R\subseteq S$, every $g\in\supp\mu_R$ extends to some $h\in\supp\mu_S$ and every $h\in\supp\mu_S$ restricts to $\supp\mu_R$, so by induction on pruning rounds $\supp\mu_S\subseteq F_S$ for all $S$.
Regard $\mu_S$ as a distribution on $F_S$, so that $\pf{(\rho_{S,R})}\mu_S=\mu_R$, and define $f_S(b)=\rec_{t,0}(\pf{b}\mu_S)$ for $b:F_S\to D$.
As in the proof of \cref{prop:tiling-case}(2), $f_S$ is a homomorphism $\bA^{F_S}\to\bB_T$, and \cref{lem:rec}(2) gives $f_S^{\rho_{S,R}}(b)=\rec_{t,0}(\pf{b}\pf{(\rho_{S,R})}\mu_S)=f_R(b)$, yielding $\kappa_k^{\bC,\bA}(\bX)\to\bB_T$.
Thus $\kappa_k^{\bC,\bA}$ is not sound.

Part~(3) follows immediately by composing $M\mapsto T_M$ (\cref{prop:tilings}) with $T\mapsto\bB_T$: $M$ halts on the blank tape iff $T_M$ does not tile iff both meta-problems answer yes on $(\bA,\bB_{T_M})$.
Since halting is r.e.-complete, both problems are r.e.-hard, hence not co-r.e.\ and undecidable.
\end{proof}

\begin{remark}
By~\cite[Theorem~3.12]{DO24}, the same undecidability holds for the existence of a reduction given by a Datalog interpretation of some finite width followed by a gadget replacement; note that \cref{thm:reductions} concerns consistency \emph{reductions}, not the $k$-consistency \emph{algorithm}.
\end{remark}

\begin{proof}[Proof of \cref{thm:main} and \cref{cor:main}]
In \cref{thm:main}, $\sigma$, $\bA$, and $T\mapsto\bB_T$ are defined in \cref{sec:template}; part~(a) is \cref{prop:tiling-case}(1)--(2), and part~(b) follows from \cref{lem:lists} and \cref{thm:reductions}(1).

For \cref{cor:main}, set $\bB_M=\bB_{T_M}$ using \cref{prop:tilings}; the search algorithm for non-halting $M$ is \cref{prop:tiling-case}(3).
For~(i), $M\mapsto(\bA,\bB_M)$ is a many-one reduction from the complement of the halting problem to any such set $\mathcal{S}$, so $\mathcal{S}$ is not r.e.\ and in particular undecidable.
A set of templates that contains every template decided by $\BLP$ and no template whose polymorphisms admit lists as in \cref{thm:main}(b) contains $(\bA,\bB_M)$ for every non-halting $M$ and for no halting $M$, so it is such a set.
For~(ii), assuming $\PP\neq\NP$, non-halting $M$ give polynomial-time decision and search while halting $M$ give $\NP$-hard decision (and hence no polynomial-time search: running a search algorithm for its polynomial time bound and accepting if and only if it outputs a homomorphism $\bX\to\bB_M$ solves decision).
Applying~(i) yields~(ii).
\end{proof}
\section{Robust algorithms and a perfect-completeness gap}\label{sec:robust}

We now analyze robust satisfiability for $(\bA,\bB_T)$.
A \emph{weighted instance} $\bX$ of $\PCSP(\bA,\bB)$ is a finite variable set $X$ together with a list of constraints $c_1,\dots,c_m$ ($m\ge1$) and positive rational weights $w_1,\dots,w_m$ summing to~$1$; an \emph{unweighted instance} has uniform weights $1/m$.
The \emph{value} of an assignment $X\to A$ (or $X\to B$) is the total weight of constraints it satisfies in $\bA$ (or $\bB$), and its \emph{violation} is $1$ minus its value; write $\mathrm{val}_{\bA}(\bX)$ and $\mathrm{val}_{\bB}(\bX)$ for the maximum strong and weak values.
We use a weighted variant of~\cite[Definition~2.5]{BGS23}: a \emph{robust algorithm} for $(\bA,\bB)$ is a polynomial-time algorithm with a function $g:(0,1]\to[0,1]$, $\lim_{\eps\to0^+}g(\eps)=0$, that on every weighted instance with $\mathrm{val}_{\bA}(\bX)\ge 1-\eps$ outputs an assignment to $\bB$ of weak value (or, for randomized algorithms, expected weak value) at least $1-g(\eps)$.
Variants of this definition restrict to unweighted instances or give $\eps$ to the algorithm.
Our results cover all of them: the positive algorithm is deterministic, handles weights, requires no $\eps$ as input, and solves exact search at $\eps=0$; the hardness holds even for unweighted instances with pairwise distinct constraints and even when $\eps$ is supplied.

\begin{theorem}\label{thm:robust}
Let $T\mapsto\bB_T$ be the template family of \cref{sec:template} and $M\mapsto T_M$ the map of \cref{prop:tilings}.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item If $M$ does not halt on the blank tape, there is a deterministic polynomial-time algorithm that on any weighted instance $\bX$ of $\PCSP(\bA,\bB_{T_M})$ with $\mathrm{val}_{\bA}(\bX)\ge1-\eps$ outputs an assignment of weak value at least $1-4608/\log_2(1/\eps)$ when $0<\eps<1$, and an assignment satisfying every constraint in $\bB_{T_M}$ when $\eps=0$. \textup{(}The bound is nontrivial only for $\eps<2^{-4608}$; we make no attempt to optimise the constant.\textup{)}
\item If $T$ is any non-tiling system, there is $\eta=\eta(T)>0$ such that it is $\NP$-hard to distinguish unweighted instances of $\PCSP(\bA,\bB_T)$ with pairwise distinct constraints having a strong solution from those where every assignment to $\bB_T$ violates more than a fraction $\eta$ of the constraints.
\item Hence, even for templates $(\bA,\bB)$ with the fixed left structure $\bA$: assuming $\PP\neq\NP$, the set of finite templates admitting a deterministic polynomial-time robust algorithm is not recursively enumerable \textup{(}and undecidable\textup{)}; assuming $\NP\neq\RP$, the same holds for randomized polynomial-time robust algorithms with expected guarantees.
\end{enumerate}
\end{theorem}

\subsection*{Proof of \cref{thm:robust}(1): robust rounding}

We isolate two elementary tools.

\begin{lemma}\label[lemma]{lem:cond-tv}
Let $p$ be a probability distribution on a finite set $D$, let $S\subseteq D$ be nonempty with $m=p(D\setminus S)<1$, and define $p'(b)=p(b)/(1-m)$ for $b\in S$ and $p'(b)=0$ for $b\notin S$.
Then $\abs{p'(U)-p(U)}\le m$ for every $U\subseteq D$.
\end{lemma}

\begin{proof}
Write $p'(U)-p(U)=\frac{m}{1-m}p(U\cap S)-p(U\setminus S)$.
Since $0\le p(U\cap S)\le 1-m$ and $0\le p(U\setminus S)\le m$, the two terms lie in $[0,m]$, so their difference lies in $[-m,m]$.
\end{proof}

\begin{lemma}\label[lemma]{lem:phase-sep}
For any integer $L\ge1$, reals $r_1,r_2$, and $\theta$ uniform in $\set{0,1/L,\dots,(L-1)/L}$,
\[
  \Pr_\theta\bigl[\floor{r_1+\theta}\neq\floor{r_2+\theta}\bigr] \le \abs{r_1-r_2} + \frac{1}{L}.
\]
\end{lemma}

\begin{proof}
Assume $r_1\le r_2$; if $r_2-r_1\ge1$ the bound is trivial.
For $0\le r_2-r_1<1$, each term $\floor{r_2+i/L}-\floor{r_1+i/L}$ ($0\le i<L$) lies in $\set{0,1}$ and indicates $\floor{r_1+i/L}\neq\floor{r_2+i/L}$.
By Hermite's identity $\sum_{i=0}^{L-1}\floor{x+i/L}=\floor{Lx}$ (writing $x=m+q/L+\gamma$ with $m\in\Z$, $0\le q<L$, $\gamma\in[0,1/L)$),
\[
  \sum_{i=0}^{L-1}\bigl(\floor{r_2+i/L}-\floor{r_1+i/L}\bigr) = \floor{Lr_2}-\floor{Lr_1} < Lr_2-(Lr_1-1) = L(r_2-r_1)+1.
\]
Dividing by $L$ gives the claim.
\end{proof}

\begin{proof}[Proof of \cref{thm:robust}\textup{(1)}]
Fix a non-halting machine $M$ and let $t:\N^2\to\cT_M$ be the tiling of \cref{prop:tilings}(2).
Given a weighted instance $\bX$, solve the local linear program with a probability distribution $p_x$ on $D$ per variable $x\in X$, a joint distribution $q_c$ on $D^2$ with marginals $p_x,p_y$ for each non-loop binary constraint $c=E_\alpha(x,y)$ ($x\neq y$), and local violation
\[
  v_c = \begin{cases}
    p_x(D\setminus S) & \text{if } c=U_S(x),\\
    p_x(\set{a:\alpha(a)\neq a}) & \text{if } c=E_\alpha(x,x),\\
    q_c(\set{(a,b):b\neq\alpha(a)}) & \text{if } c=E_\alpha(x,y),\; x\neq y,
  \end{cases}
\]
minimizing $E_{\mathrm{LP}}=\sum_c w_c v_c$.
Every strong assignment yields a feasible solution of objective equal to its violation, so the LP optimum satisfies $e\le\eps$.
Compute in polynomial time a rational optimal vertex solution $((p_x),(q_c))$ with bit lengths polynomial in the size of $\bX$.

For every binary constraint $c=E_\alpha(x,y)$ (including loops) and every $U\subseteq D$,
\begin{equation}\label{eq:coupling-tv}
  \abs{p_y(U)-p_x(\alpha^{-1}(U))} \le v_c.
\end{equation}
Indeed, for $x=y$, $p_x(U)-p_x(\alpha^{-1}(U))=p_x(U\setminus\alpha^{-1}(U))-p_x(\alpha^{-1}(U)\setminus U)$ and both sets lie in $\set{a:\alpha(a)\neq a}$; for $x\neq y$, $p_y(U)-p_x(\alpha^{-1}(U))=q_c((D\setminus\alpha^{-1}(U))\times U)-q_c(\alpha^{-1}(U)\times(D\setminus U))$ and both sets lie in $\set{(a,b):b\neq\alpha(a)}$.

If $e=0$, then $v_c=0$ for all constraints (all weights are positive), so $\supp p_x\subseteq S$ for $U_S(x)$ and $p_y=\pf{\alpha}p_x$ for $E_\alpha(x,y)$; exactly as in \cref{prop:tiling-case}(3), outputting $h(x)=\rec_{t,0}(p_x)$ produces an assignment satisfying every constraint, in deterministic polynomial time.

Suppose $e>0$.
Let $N=\floor{\log_2(1/e)}$ (so $2^{-N-1}<e\le 2^{-N}$, with $N$ polynomial in the size of $\bX$) and $L=\floor{N/8}$.
If $L<8$, output any fixed assignment.
When $L\ge8$ (which holds whenever $\eps\le2^{-64}$, since then $N\ge64$), the algorithm tries all $L(L+1)$ pairs $(j,\theta)\in\set{L,\dots,2L}\times\set{0,1/L,\dots,(L-1)/L}$.
For each pair, put $a=2^{-j}\le 2^{-8}=1/256$, set $S_x=\set{b\in D:p_x(b)\ge a}$ (nonempty since $\max_b p_x(b)\ge 1/8>a$), let $p'_x$ be $p_x$ conditioned on $S_x$ with discarded mass $m_x=p_x(D\setminus S_x)$, and set $h_{j,\theta}(x)=\rec_{t,\theta}(p'_x)$.
Since $p'_x(U)\ge p_x(U)\ge a\ge 2^{-2L}$ for all $U\in\Ev(S_x)$, every level $\ell_{p'_x,\theta}(U)=\floor{-\log_2 p'_x(U)+\theta}$ lies in $\set{0,\dots,2L}$.
Writing $\theta=i/L$ and $p'_x(U)=\alpha/\beta$, for each $k\in\set{1,\dots,2L}$ we have $Lk-i\ge1$ and $\ell_{p'_x,\theta}(U)\ge k\iff \alpha^L\cdot 2^{Lk-i}\le\beta^L$, so all levels are computed exactly in polynomial time.
Using the $(2L+1)\times(2L+1)$ prefix of $t$ (\cref{prop:tilings}(2)), the algorithm evaluates all $L(L+1)$ assignments $h_{j,\theta}$ in polynomial time and outputs the one of largest weak value.

To bound the violation when $L\ge8$, draw $(j,\theta)$ uniformly at random and set $\delta=2^{-N/2}$.
Since $N\ge 8L$ and $j\le 2L$,
\begin{equation}\label{eq:delta-bound}
  \delta = 2^{-N/2} \le 2^{-4L} \le 2^{-2j} = a^2 \le \frac{a}{256}.
\end{equation}
Constraints with $v_c>\delta$ have total weight at most $e/\delta\le 2^{-N/2}\le 2^{-4L}<1/L$.
Every unary constraint $c=U_S(x)$ with $v_c\le\delta$ is always satisfied: any $b\notin S$ has $p_x(b)\le v_c\le\delta<a$, so $S_x\subseteq S$.

Fix a binary constraint $c=E_\alpha(x,y)$ with $v_c\le\delta$.
Call $j$ \emph{excluded} for $c$ if some $b\in D$ has $p_x(b)\in[a/128,128a]$ or $p_y(b)\in[a/128,128a]$.
Each positive atom excludes at most $15$ values of $j$ (an interval of length $14$), so at most $16\cdot15=240$ values of $j$ are excluded, with probability at most $240/(L+1)$.

Suppose $j$ is not excluded for $c$, so every atom of $p_x$ and $p_y$ is either $<a/128$ or $>128a$.
Then $\alpha(S_x)=S_y$: if $b_1\in S_x$, then $p_x(b_1)>128a$, so~\eqref{eq:coupling-tv} and~\eqref{eq:delta-bound} give $p_y(\alpha(b_1))\ge p_x(b_1)-\delta>128a-a/256>a$, hence $\alpha(b_1)\in S_y$; if $b_2\notin\alpha(S_x)$, every $b_1\in\alpha^{-1}(b_2)$ has $p_x(b_1)<a/128$, so $p_y(b_2)\le p_x(\alpha^{-1}(b_2))+\delta<8a/128+a/256=17a/256<a$, hence $b_2\notin S_y$.
Also at most $7$ atoms are discarded at each endpoint, so $m_x,m_y<7a/128<a/16$.
Because $h_{j,\theta}(x)$ and $h_{j,\theta}(y)$ share $t$, $\theta$, and $\alpha(S_x)=S_y$, the constraint $c$ is satisfied whenever $\ell_{p'_y,\theta}(U)=\ell_{p'_x,\theta}(\alpha^{-1}(U)\cap S_x)$ for every nonempty $U\subseteq S_y$.
Here $\alpha^{-1}(U)\cap S_x$ is nonempty because $\alpha(S_x)=S_y$, and $p'_x(\alpha^{-1}(U)\cap S_x)=p'_x(\alpha^{-1}(U))$ because $p'_x$ is supported on $S_x$.

Fix a nonempty $U\subseteq D$ and put $u=p_y(U)$.
If $u=0$ then $U\not\subseteq S_y$ for every $j$, so $U$ plays no role; assume $u>0$.
On any non-excluded $j$ with $U\subseteq S_y$, choosing $b\in U$ gives $u\ge p_y(b)>128a$ (so $2^{-j}<u/128$).
By \cref{lem:cond-tv},~\eqref{eq:coupling-tv}, and~\eqref{eq:delta-bound}, $\abs{p'_y(U)-u}\le m_y<a$ and
\[
  \abs{p'_x(\alpha^{-1}(U))-u}
  \le \abs{p'_x(\alpha^{-1}(U))-p_x(\alpha^{-1}(U))} + \abs{p_x(\alpha^{-1}(U))-p_y(U)}
  \le m_x+\delta < a.
\]
Thus both $p'_y(U)$ and $p'_x(\alpha^{-1}(U))$ exceed $u-a>\frac{127}{128}u>\frac{3}{4}u$ and differ by at most $2a$.
By the mean value theorem for $z\mapsto-\log_2 z$ (using $\ln 2>2/3$),
\[
  \bigl\lvert(-\log_2 p'_y(U))-(-\log_2 p'_x(\alpha^{-1}(U)))\bigr\rvert
  \le \frac{2a}{\frac{3}{4}u\cdot\frac{2}{3}} = \frac{4a}{u}.
\]
By \cref{lem:phase-sep}, conditional on such a $j$ the levels $\ell_{p'_y,\theta}(U)$ and $\ell_{p'_x,\theta}(\alpha^{-1}(U)\cap S_x)$ disagree with probability at most $4a/u+1/L$.
Since $\sum_{j\in\Z:2^{-j}<u/128}2^{-j}<2(u/128)=u/64$, the probability over $(j,\theta)$ that $j$ is not excluded, $U\subseteq S_y$, and these two levels disagree is at most
\[
  \frac{1}{L+1}\sum_{\substack{j\in\set{L,\dots,2L}\\ 2^{-j}<u/128}}\left(\frac{4\cdot 2^{-j}}{u}+\frac{1}{L}\right)
  \le \frac{4}{u(L+1)}\cdot\frac{u}{64} + \frac{1}{L} = \frac{1}{16(L+1)}+\frac{1}{L}.
\]
By a union bound over all $255$ nonempty $U\subseteq D$ plus excluded $j$, every good binary constraint is violated with probability at most $240/(L+1)+255/(16(L+1))+255/L<511/L$.
Adding the bad-constraint weight $<1/L$ gives expected weak violation $<512/L$, so the best pair $(j,\theta)$ violates at most $512/L$.
Finally, the claimed bound is vacuous unless $\eps<2^{-4608}$.
In that case $L\ge8$ and $\log_2(1/\eps)\le\log_2(1/e)<N+1\le 8L+8\le 9L$, so the violation is at most $512/L\le4608/\log_2(1/\eps)$.
\end{proof}

\begin{remark}\label[remark]{rem:lp-only}
The proof uses the hypothesis $\mathrm{val}_{\bA}(\bX)\ge1-\eps$ only through the inequality $e\le\eps$ for the optimum $e$ of the linear program.
Hence the conclusion of \cref{thm:robust}(1) holds for every weighted instance whose linear program has optimum at most~$\eps$.
\end{remark}

\subsection*{Proof of \cref{thm:robust}(2)--(3): Label Cover gap and undecidability}

Recall~\cite[Definitions~3.8 and~5.7]{BBKO21} (we label $U$ by $[l]$ and $V$ by $[r]$, as in the identity following~\cite[Remark~3.9]{BBKO21}): an instance of $\mathrm{LC}(N)$ is $(U,V,E,l,r,\Pi)$ with bipartite graph $(U,V;E)$ ($E\neq\emptyset$), $1\le l,r\le N$, and maps $\pi_e:[r]\to[l]$ ($e\in E$); a labeling $\lambda$ of $U$ in $[l]$ and $V$ in $[r]$ satisfies $e=(u,v)$ if $\pi_e(\lambda(v))=\lambda(u)$.
By~\cite[Theorem~5.8]{BBKO21} (packaging~\cite{ALMSS98,AS98,Raz98}), for every $0<\gamma<1$ there exists $N=N(\gamma)\ge1$ such that $\mathrm{GLC}_{1,\gamma}(N)$ (distinguishing completely satisfiable instances from those where no labeling satisfies more than a $\gamma$-fraction of edges) is $\NP$-hard.

\begin{proof}[Proof of \cref{thm:robust}\textup{(2)}]
Fix a non-tiling $T$ with $d=2^{h(T)}-1$ (\cref{lem:lists}), and pick $N$ so that $\mathrm{GLC}_{1,1/(4d)}(N)$ is $\NP$-hard.
Given an instance $(U,V,E,l,r,\Pi)$ of $\mathrm{LC}(N)$, introduce shared variables $X_{u,z}$ ($u\in U,z\in D^{[l]}$) and $X_{v,y}$ ($v\in V,y\in D^{[r]}$).
For each edge $e=(u,v)\in E$, define its \emph{base tests} to consist of all constraints of $\bA^{[l]}$ on $(X_{u,z})_{z\in D^{[l]}}$, all constraints of $\bA^{[r]}$ on $(X_{v,y})_{y\in D^{[r]}}$, and $E_{\id}(X_{u,z},X_{v,z\circ\pi_e})$ for every $z\in D^{[l]}$.
Each edge has the same number $M_0(l,r)\le M$ of base tests, where $M=\max_{l',r'\le N}M_0(l',r')$ depends only on $T$.

To make all constraints pairwise distinct, expand each base test $t$ of each edge $e$ using fresh private variables unique to $(e,t)$: replace each unary $U_S(w)$ by $U_S(p_{e,t,1})$ and $E_{\id}(w,p_{e,t,1})$, and each binary $E_\alpha(w_1,w_2)$ (even if $w_1=w_2$) by $E_\alpha(p_{e,t,1},p_{e,t,2})$, $E_{\id}(w_1,p_{e,t,1})$, and $E_{\id}(w_2,p_{e,t,2})$ with $p_{e,t,1}\neq p_{e,t,2}$.
Let $B_e$ be the resulting block of $K=K(l,r)$ constraints, and let $\bX=\bigcup_{e\in E}B_e$ be unweighted.
Every constraint contains a private variable unique to $(e,t)$ and within $(e,t)$ all tuples are distinct, so all $\abs{E}K$ constraints are pairwise distinct.
Because each unary base test expands to $2$ constraints and each binary test to $3$, we have $1\le K\le3M$.
For fixed $T$, $\bX$ is built in polynomial time.

If $\lambda$ satisfies every edge, setting $s(X_{u,z})=z(\lambda(u))$, $s(X_{v,y})=y(\lambda(v))$, and copying to private variables gives a strong solution: projections satisfy all power constraints, and $s(X_{v,z\circ\pi_e})=z(\pi_e(\lambda(v)))=z(\lambda(u))=s(X_{u,z})$.

Now set $\eta=1/(6M)>0$ and suppose a weak assignment $h$ to $\cR_T$ violates at most a fraction $\eta$ of the constraints.
Then at most $\eta K\abs{E}\le\frac{1}{2}\abs{E}$ constraints are violated, so at least $\frac{1}{2}\abs{E}$ blocks $B_e$ have no violation (\emph{passing} edges).
Since $E_{\id}^{\bB_T}$ is equality (\cref{lem:pushforward}(2)), on every passing edge $e=(u,v)$ all private variables equal their tied shared variables, so $f_u(z)=h(X_{u,z})$ and $f_v(y)=h(X_{v,y})$ are polymorphisms satisfying $f_u=f_v^{\pi_e}$.
Pick $\lambda(w)$ independently and uniformly from $I(f_w)$ whenever $f_w$ is a polymorphism, and $1$ otherwise.
On each passing edge $e=(u,v)$, \cref{lem:lists} gives $\pi_e(I(f_v))\subseteq I(f_u)$, so conditional on any $\lambda(v)\in I(f_v)$, $\lambda(u)$ hits $\pi_e(\lambda(v))$ with probability $1/\abs{I(f_u)}\ge 1/d$.
Hence the expected fraction of satisfied edges is at least $\frac{1}{2}\cdot\frac{1}{d}=\frac{1}{2d}$, so some labeling satisfies more than a fraction $1/(4d)$ of the edges.
Thus on NO instances every assignment to $\bB_T$ violates more than a fraction $\eta$ of the constraints.
\end{proof}

\begin{proof}[Proof of \cref{thm:robust}\textup{(3)}]
Consider $M\mapsto(\bA,\bB_{T_M})$.
If $M$ does not halt, $(\bA,\bB_{T_M})$ has a deterministic polynomial-time robust algorithm by~(1).
If $M$ halts, $T_M$ does not tile and~(2) yields $\eta=\eta(T_M)>0$.
If $(\bA,\bB_{T_M})$ had a deterministic $g$-robust algorithm $\mathcal{A}$ ($g(\eps)\to0$), fix a rational $\eps_1\in(0,1]$ with $g(\eps_1)\le\eta/2$; running $\mathcal{A}$ on an instance $\bX$ of~(2) (with tolerance $\eps_1$ if required) for its polynomial time bound on promised inputs, and accepting iff it returns within that bound an assignment of weak violation $\le\eta$, decides the $\NP$-hard gap problem in $\PP$, contradicting $\PP\neq\NP$.
If $\mathcal{A}$ is randomized with expected loss $\le g(\eps)$, the same procedure with $g(\eps_1)\le\eta/2$ accepts YES instances with probability $\ge1/2$ by Markov's inequality ($\Pr[\text{loss}>\eta]\le(\eta/2)/\eta=1/2$) and NO instances with probability~$0$, placing the $\NP$-hard gap problem in $\RP$ and contradicting $\NP\neq\RP$.
In both cases, non-halting many-one reduces to robust solvability, proving non-r.e.\ and undecidability.
\end{proof}
\section{Exact semidefinite programming and hierarchies}\label{sec:sdp}

We show that on the template family $(\bA,\bB_T)$ of \cref{sec:template}, $\BLP$, the exact basic semidefinite program, and every fixed level $k\ge2$ of the Sherali--Adams and sum-of-squares hierarchies decide precisely the templates for which $T$ tiles. Consequently the templates decided by each of these tests form an undecidable set. Let $\bX$ be a finite instance over a finite template $(\bA,\bB)$ with variable set $V(\bX)$, and for each constraint $c=R(x_1,\dots,x_r)$ write $S_c=\set{x_1,\dots,x_r}\subseteq V(\bX)$ for its set of distinct variables.

\begin{definition}\label[definition]{def:relaxations}
Let $(\bA,\bB)$ be a finite template and $\bX$ a finite instance over the same signature.
\begin{enumerate}[label=(\arabic*),leftmargin=*,nosep]
\item A \emph{basic $\SDP$ solution} of $\bX$ over $\bA$ consists of a real inner product space $\mathcal H$, a unit vector $v_0\in\mathcal H$, vectors $v_{x,a}\in\mathcal H$ ($x\in V(\bX)$, $a\in A$), and for each constraint $c$ a probability distribution $\mu_c$ on $A^{S_c}$ supported on assignments satisfying $c$ in $\bA$, such that $\ip{v_{x,a}}{v_0}=\mu_c[x=a]$ and $\ip{v_{x,a}}{v_{y,b}}=\mu_c[x=a,\,y=b]$ for all $x,y\in S_c$ and $a,b\in A$. No condition is imposed on $\ip{v_{x,a}}{v_{y,b}}$ when $x,y$ share no constraint. The \emph{basic $\SDP$ decides $(\bA,\bB)$} if every instance with a basic $\SDP$ solution has a weak solution.
\item For $k\ge 2$ such that every relation symbol has arity at most $k$, a \emph{level-$k$ Sherali--Adams ($\SA_k$) solution} of $\bX$ over $\bA$ is a family $\set{\mu_S}_{\abs{S}\le k}$ of probability distributions $\mu_S$ on $A^S$ ($\mu_\emptyset$ the point mass on the empty assignment) that is \emph{consistent} ($\mu_S$ marginalizes to $\mu_R$ whenever $R\subseteq S$) and \emph{locally satisfying} (whenever $S_c\subseteq S$, $\mu_S$ is supported on assignments satisfying $c$ in $\bA$).
\item For $k\ge 2$ such that every relation symbol has arity at most $2k$, a \emph{level-$k$ sum-of-squares ($\SoS_k$, or Lasserre) solution} is an $\SA_{2k}$ solution $\set{\mu_S}_{\abs{S}\le 2k}$ whose real symmetric moment matrix $M$, indexed by $(S,\phi)$ with $\abs{S}\le k$ and $\phi\in A^S$, with entry $M_{(S,\phi),(S',\phi')}=\mu_{S\cup S'}[\phi\cup\phi']$ if $\phi|_{S\cap S'}=\phi'|_{S\cap S'}$ and $0$ otherwise, is positive semidefinite.
\end{enumerate}
We say that $\SA_k$ (respectively $\SoS_k$) \emph{decides $(\bA,\bB)$} if every finite instance admitting an $\SA_k$ (respectively $\SoS_k$) solution has a weak solution.
\end{definition}

Part (1) is the zero-error case of \cite[Section 2.2 and Definition 2.15]{BGS23}. Part (2) is the usual Sherali--Adams test (compare \cite[Section 2.3]{CZ23hier}). Part (3) is the moment formulation with local distributions on up to $2k$ variables and a moment matrix indexed by up to $k$ variables; level conventions for sum-of-squares differ between authors. The formulation of \cite[Section 2.3]{CZ23hier} uses assignment vectors for constraints and a complete $k$-ary relation; we make no level-by-level identification with it, and \cref{thm:sdp} is stated for the tests exactly as defined here. Every basic $\SDP$ solution yields a feasible $\BLP$ solution via $p_x(a)=\ip{v_{x,a}}{v_0}$ (arbitrary on isolated variables) and pushing $\mu_c$ forward to $R^{\bA}$; every $\SA_k$ solution yields a $\BLP$ solution via $p_x=\mu_{\set{x}}$ and $\mu_{S_c}$. Moreover, for any signature of arity at most $2k$ (including $\sigma$ for all $k\ge 2$), an $\SoS_k$ solution yields a basic $\SDP$ solution: factor $M_{(S,\phi),(S',\phi')}=\ip{w_{S,\phi}}{w_{S',\phi'}}$, set $v_0=w_{\emptyset,\emptyset}$ (unit since $\mu_\emptyset[\emptyset]=1$) and $v_{x,a}=w_{\set{x},(x\mapsto a)}$, and put $\mu_c=\mu_{S_c}$.

\begin{theorem}\label{thm:sdp}
Let $(\bA,\bB_T)$ be the template family of \cref{sec:template} on $D=[8]$.
\begin{enumerate}[label=(\alph*),leftmargin=*,nosep]
\item If $T$ tiles the quadrant, every instance with a feasible $\BLP$ has a weak solution; hence $\BLP$, basic $\SDP$, and every level $k\ge 2$ of $\SA$ and $\SoS$ decide $(\bA,\bB_T)$.
\item If $T$ does not tile the quadrant, there is a finite instance with a basic $\SDP$ solution and no weak solution, and for every $k\ge 2$ a finite instance $\bX_k$ with an $\SoS_k$ solution (hence $\SA_{2k}$ and basic $\SDP$ solutions) and no weak solution.
\item Consequently, recognizing whether basic $\SDP$ decides a finite template is co-r.e.-complete, even for templates $(\bA,\bB)$ with fixed $\bA$; the same holds for $\SA_k$ and for $\SoS_k$, for each fixed $k\ge 2$, among the templates for which the level is defined. For each of the two hierarchies, recognizing whether some level $k\ge2$ decides a template is co-r.e.-hard.
\end{enumerate}
\end{theorem}

\cref{thm:sdp} concerns exact feasibility, not numerical $\SDP$ solving. Peng~\cite[Theorem~5.1]{Peng26} proved undecidability for Sherali--Adams at some level and at each fixed level at least six. Our signature permits levels starting at two. The basic $\SDP$ is among the recognition problems discussed in \cite[Section~10]{Larrauri25}. Thus \cite[Question 1.2]{BGS23} has no effective answer on general finite templates, which is compatible with the minion characterization \cite[Theorem 6.7]{BGS23}.

\subsection{Context systems and the wiring instance}\label{subsec:wiring}

A \emph{context system} $\mathcal K=(J,\set{\Omega_j}_{j\in J},\mathcal I)$ consists of a finite nonempty set $J$ of \emph{contexts}, a finite nonempty \emph{outcome set} $\Omega_j$ for each $j\in J$, and a finite set $\mathcal I$ of \emph{identifications} $(j,E)\equiv(j',E')$ with $j,j'\in J$, $E\subseteq\Omega_j$, $E'\subseteq\Omega_{j'}$. A \emph{global choice} is a tuple $(\omega_j)_{j\in J}\in\prod_{j\in J}\Omega_j$ such that $\omega_j\in E \iff \omega_{j'}\in E'$ for every $(j,E)\equiv(j',E')$ in $\mathcal I$.

Fix $\mathcal K$ and an integer $n\ge 1$. Consider two disjoint axes of $n$ copies of $\mathcal K$, indexed by $\set{H,V}\times[n]$. A \emph{word} of length $a\in\set{0,\dots,n}$ is a sequence $w=((j_1,E_1),\dots,(j_a,E_a))$ with $j_r\in J$ and $E_r\subseteq\Omega_{j_r}$; write $\Lambda$ for the empty word, $\mathcal W_{\le n}$ (respectively $\mathcal W_{<n}$) for words of length $\le n$ (respectively $<n$), and $w\cdot(j,E)$ for appending $(j,E)$ to $w\in\mathcal W_{<n}$. Informally, on axis $\iota\in\set{H,V}$, the $r$-th letter $(j_r,E_r)$ names event $E_r$ in context $j_r$ of copy $(\iota,r)$, and $w$ stands for their conjunction ($\Lambda$ always true).

We define a finite $\sigma$-instance $\bX(\mathcal K,n)$ whose variables represent partitions into $m\le 6$ formally distinct cells labeled $1,\dots,m\in[6]\subseteq D=[8]$. Every variable carries $U_{[m]}$; whenever a binary constraint $E_\alpha(u,u')$ specifies $\alpha$ on $[m]$, we extend $\alpha$ by $\alpha(d)=1$ for $d>m$ (immaterial under $U_{[m]}$). The six variable families and their constraints are:
\begin{enumerate}[label=\arabic*.,leftmargin=*,nosep]
\item \emph{Word variables:} for $\iota\in\set{H,V}$ and $w\in\mathcal W_{\le n}$, a variable $x_\iota(w)$ with $U_{\set{1,2}}$ (cells $w,\neg w$), and root pin $U_{\set{1}}(x_\iota(\Lambda))$.
\item \emph{Extension variables:} for $\iota\in\set{H,V}$, $w\in\mathcal W_{<n}$, $j\in J$, $E\subseteq\Omega_j$, a variable $y_\iota(w;j,E)$ with $U_{\set{1,2,3}}$ (cells $w\land E$, $w\land E^c$, $\neg w$). Impose $E_{\pi_{\mathrm{par}}}(y_\iota(w;j,E),x_\iota(w))$ ($\pi_{\mathrm{par}}:\set{1,2}\mapsto 1,\,3\mapsto 2$), $E_{\pi_{\mathrm{ch}}}(y_\iota(w;j,E),x_\iota(w\cdot(j,E)))$ ($\pi_{\mathrm{ch}}:1\mapsto 1,\,\set{2,3}\mapsto 2$), boundary pins $U_{\set{2,3}}(y_\iota(w;j,\emptyset))$ and $U_{\set{1,3}}(y_\iota(w;j,\Omega_j))$, and identifications $E_{\id}(y_\iota(w;j,E),y_\iota(w;j',E'))$ for all $(j,E)\equiv(j',E')$ in $\mathcal I$.
\item \emph{Disjoint-union variables:} for $\iota\in\set{H,V}$, $w\in\mathcal W_{<n}$, $j\in J$, and disjoint $E,F\subseteq\Omega_j$, a variable $z_\iota(w;j,E,F)$ with $U_{[4]}$ (cells $w\land E$, $w\land F$, $w\land(E\cup F)^c$, $\neg w$). Coarsen to $y_\iota(w;j,E)$, $y_\iota(w;j,F)$, and $y_\iota(w;j,E\cup F)$ via $\rho_1$ ($1\mapsto 1,\,\set{2,3}\mapsto 2,\,4\mapsto 3$), $\rho_2$ ($2\mapsto 1,\,\set{1,3}\mapsto 2,\,4\mapsto 3$), and $\rho_{12}$ ($\set{1,2}\mapsto 1,\,3\mapsto 2,\,4\mapsto 3$).
\item \emph{Grid variables:} for $s,t\in\mathcal W_{\le n}$, a variable $g(s,t)$ with $U_{[4]}$ (cells $s\land t$, $s\land\neg t$, $\neg s\land t$, $\neg s\land\neg t$). Coarsen to $x_H(s)$ via $\gamma_H$ ($\set{1,2}\mapsto 1,\,\set{3,4}\mapsto 2$) and to $x_V(t)$ via $\gamma_V$ ($\set{1,3}\mapsto 1,\,\set{2,4}\mapsto 2$).
\item \emph{Horizontal-step variables:} for $s\in\mathcal W_{<n}$, $j\in J$, $E\subseteq\Omega_j$, $t\in\mathcal W_{\le n}$, a variable $h(s;j,E;t)$ with $U_{[6]}$ (cells $1,2,3,4,5,6$ for $(s\land E)\land t$, $(s\land E)\land\neg t$, $(s\land E^c)\land t$, $(s\land E^c)\land\neg t$, $\neg s\land t$, $\neg s\land\neg t$). Coarsen to $y_H(s;j,E)$ via $\eta_1$ ($\set{1,2}\mapsto 1,\,\set{3,4}\mapsto 2,\,\set{5,6}\mapsto 3$), to $x_V(t)$ via $\eta_2$ ($\set{1,3,5}\mapsto 1,\,\set{2,4,6}\mapsto 2$), to $g(s,t)$ via $\eta_{\mathrm{par}}$ ($\set{1,3}\mapsto 1,\,\set{2,4}\mapsto 2,\,5\mapsto 3,\,6\mapsto 4$), and to $g(s\cdot(j,E),t)$ via $\eta_{\mathrm{ch}}$ ($1\mapsto 1,\,2\mapsto 2,\,\set{3,5}\mapsto 3,\,\set{4,6}\mapsto 4$).
\item \emph{Vertical-step variables:} symmetrically, for $s\in\mathcal W_{\le n}$, $t\in\mathcal W_{<n}$, $j\in J$, $E\subseteq\Omega_j$, a variable $v(s;t;j,E)$ with $U_{[6]}$ (cells $s\land(t\land E)$, $\neg s\land(t\land E)$, $s\land(t\land E^c)$, $\neg s\land(t\land E^c)$, $s\land\neg t$, $\neg s\land\neg t$). Coarsen to $y_V(t;j,E)$ via $\eta_1$, to $x_H(s)$ via $\eta_2$, to $g(s,t)$ via $\nu_{\mathrm{par}}$ ($\set{1,3}\mapsto 1,\,5\mapsto 2,\,\set{2,4}\mapsto 3,\,6\mapsto 4$), and to $g(s,t\cdot(j,E))$ via $\nu_{\mathrm{ch}}$ ($1\mapsto 1,\,\set{3,5}\mapsto 2,\,2\mapsto 3,\,\set{4,6}\mapsto 4$).
\end{enumerate}
Observe that $\bX(\mathcal K,n)$ is finite, uses only labels in $[6]$, and contains no $U_\emptyset$ constraint.

\subsection{Extraction of a square tiling}\label{subsec:extraction}

\begin{lemma}[Extraction lemma]\label[lemma]{lem:extraction}
Let $\mathcal K$ be a context system with no global choice, $n\ge 1$, and $T=(\cT,O,H,V)$ a seeded tiling system. If $\phi:\bX(\mathcal K,n)\to\bB_T$ is a homomorphism, then $T$ tiles $\set{0,\dots,n}^2$.
\end{lemma}

\begin{proof}
Write $\phi(u)=(P_u,\pre_u,d_u,\tau_u)\in\cR_T$ for each variable $u$, and call $w\in\mathcal W_{\le n}$ \emph{active} on axis $\iota$ if $1\in P_{x_\iota(w)}$. The root pin forces $P_{x_\iota(\Lambda)}=\set{1}$, so $\Lambda$ is active on both axes.

We claim that for every axis $\iota$ and every active $w\in\mathcal W_{<n}$, there exist $j\in J$ and $E\subseteq\Omega_j$ such that in $r=\phi(y_\iota(w;j,E))$ (with support $P\subseteq[3]$), the sets $S=\set{1,2}\cap P$ and $\set{1}$ are both events of $r$ (so $1\in P$, making $w\cdot(j,E)$ active) and $d_r(S,\set{1})=1$.

Fix $\iota$ and active $w\in\mathcal W_{<n}$; write $r_{j,E}=\phi(y_\iota(w;j,E))$ and $P_{j,E}=P_{r_{j,E}}$. Since $\pf{(\pi_{\mathrm{par}})}r_{j,E}=\phi(x_\iota(w))$ and $1\in P_{x_\iota(w)}$, $S_{j,E}:=\pb{\pi_{\mathrm{par}}}(\set{1})=\set{1,2}\cap P_{j,E}$ is nonempty. Likewise, $\pf{(\pi_{\mathrm{ch}})}r_{j,E}=\phi(x_\iota(w\cdot(j,E)))$ shows that $w\cdot(j,E)$ is active iff $1\in P_{j,E}$. Suppose for contradiction that $d_{r_{j,E}}(S_{j,E},\set{1})\ne 1$ whenever $1\in P_{j,E}$. Define $\mu_j(E)\in\set{0,1}$ by $\mu_j(E)=1$ iff $1\in P_{j,E}$ and $d_{r_{j,E}}(S_{j,E},\set{1})=0$.

First, the boundary pins give $1\notin P_{j,\emptyset}$, so $\mu_j(\emptyset)=0$, and $2\notin P_{j,\Omega_j}$, so the nonempty set $S_{j,\Omega_j}$ equals $\set{1}$ and $\mu_j(\Omega_j)=1$. Second, for every $(j,E)\equiv(j',E')$ in $\mathcal I$, $E_{\id}$ forces $r_{j,E}=r_{j',E'}$, so $\mu_j(E)=\mu_{j'}(E')$. Third, let $E,F\subseteq\Omega_j$ be disjoint, and set $R=\phi(z_\iota(w;j,E,F))$ with support $P\subseteq[4]$, $S=\set{1,2,3}\cap P$, $A=\set{1}\cap P$, $B=\set{2}\cap P$, and $C=\set{1,2}\cap P=A\sqcup B$. Pulling back along $\rho_1,\rho_2,\rho_{12}$ shows that $\mu_j(E)=1$ iff $A\ne\emptyset$ and $d_R(S,A)=0$, and similarly for $(B,F)$ and $(C,E\cup F)$. If $\mu_j(E)=1$, then $C\supseteq A\ne\emptyset$ and $S\pre_R C\pre_R A$, so truncated additivity in \cref{def:record} gives $0=d_R(S,A)=\min(2,d_R(S,C)+d_R(C,A))$, forcing $d_R(S,C)=d_R(C,A)=0$ and hence $\mu_j(E\cup F)=1$. Symmetrically $\mu_j(F)=1$ implies $\mu_j(E\cup F)=1$ and $d_R(C,B)=0$. Both cannot equal $1$, else $C=A\sqcup B$ would split into two nonempty events both tying $C$, violating the split rule of \cref{def:record}. Conversely, suppose $\mu_j(E\cup F)=1$, so $C\ne\emptyset$ and $d_R(S,C)=0$. If $B=\emptyset$ then $A=C$ gives $\mu_j(E)=1$, and similarly if $A=\emptyset$. If both $A,B$ are nonempty, the split rule yields $L\in\set{A,B}$ with $d_R(C,L)\le 1$; by truncated additivity, $d_R(S,L)=\min(2,d_R(S,C)+d_R(C,L))=d_R(C,L)\le 1$. By pushforward to $r_{j,E}$ or $r_{j,F}$, $d_R(S,L)=1$ is excluded by assumption, so $d_R(S,L)=0$ and $\mu_j(E)+\mu_j(F)=1$. Thus $\mu_j(E\cup F)=\mu_j(E)+\mu_j(F)$ in all cases.

Finite additivity and $\mu_j(\Omega_j)=1$ give $\sum_{\omega\in\Omega_j}\mu_j(\set{\omega})=1$, picking a unique $\omega_j\in\Omega_j$ per context with $\mu_j(E)=1\iff\omega_j\in E$. By identification compatibility, $(\omega_j)_{j\in J}$ is a global choice for $\mathcal K$, a contradiction. This proves the claim.

Iterating the claim $n$ times independently on each axis gives active chains $\Lambda=s_0,s_1,\dots,s_n$ with $s_{a+1}=s_a\cdot(j_a,E_a)$ and $\Lambda=t_0,t_1,\dots,t_n$ with $t_{b+1}=t_b\cdot(j'_b,F_b)$, each extension having distance $1$ in its three-cell record. For $(a,b)\in\set{0,\dots,n}^2$, set $G_{a,b}=\phi(g(s_a,t_b))$ with support $P_{a,b}\subseteq[4]$. Pulling back along $\gamma_H,\gamma_V$ shows that $U_{a,b}=\set{1,2}\cap P_{a,b}$ and $W_{a,b}=\set{1,3}\cap P_{a,b}$ are nonempty; define $\theta(a,b):=\tau_{G_{a,b}}(U_{a,b},W_{a,b})\in\cT$. At $(0,0)$, $P_{x_H(\Lambda)}=P_{x_V(\Lambda)}=\set{1}$ forces $P_{0,0}=U_{0,0}=W_{0,0}=\set{1}$, so $\theta(0,0)\in O$.

For $0\le a<n$ and $0\le b\le n$, let $R=\phi(h(s_a;j_a,E_a;t_b))$ have support $P\subseteq[6]$, and put $S=\set{1,2,3,4}\cap P$, $S'=\set{1,2}\cap P$, $Z=\set{1,3,5}\cap P$. Pulling back along $\eta_1$ and $\eta_2$ shows that $S'\subseteq S$ and $Z$ are nonempty with $d_R(S,S')=1$; pulling back along $\eta_{\mathrm{par}}$ and $\eta_{\mathrm{ch}}$ gives $\tau_R(S,Z)=\theta(a,b)$ and $\tau_R(S',Z)=\theta(a+1,b)$, whence $(\theta(a,b),\theta(a+1,b))\in H$ by the tile rule of \cref{def:record}. Symmetrically, for $0\le a\le n$ and $0\le b<n$, let $R'=\phi(v(s_a;t_b;j'_b,F_b))$ have support $P'\subseteq[6]$, and put $Z'=\set{1,3,5}\cap P'$, $Y=\set{1,2,3,4}\cap P'$, $Y'=\set{1,2}\cap P'$. Pulling back along $\eta_1$ and $\eta_2$ shows that $Y'\subseteq Y$ and $Z'$ are nonempty with $d_{R'}(Y,Y')=1$; pulling back along $\nu_{\mathrm{par}}$ and $\nu_{\mathrm{ch}}$ gives $\tau_{R'}(Z',Y)=\theta(a,b)$ and $\tau_{R'}(Z',Y')=\theta(a,b+1)$, whence $(\theta(a,b),\theta(a,b+1))\in V$. Thus $\theta$ tiles $\set{0,\dots,n}^2$.
\end{proof}

\subsection{An explicit basic SDP witness}\label{subsec:sdp-witness}

Consider the two-context parity system $\mathcal K_2=(\set{+,-},\set{\Omega_+,\Omega_-},\mathcal I_2)$ (the parity obstruction is in the spirit of \cite{Mermin90}; compare also the tensor-product solutions used for $\SDP$ gaps of Boolean PCSPs in \cite[Section~4.2]{CJZ26}) with $\Omega_\pm=\set{s\in\set{\pm 1}^3 : s_1 s_2 s_3=\pm 1}$ and identifications $(+,E_i^+)\equiv(-,E_i^-)$ for $i\in[3]$, where $E_i^\pm=\set{s\in\Omega_\pm : s_i=+1}$. Since $\Omega_+\cap\Omega_-=\emptyset$, $\mathcal K_2$ has no global choice.

\begin{lemma}\label[lemma]{lem:sdp-witness}
For every $n\ge 1$, the instance $\bX(\mathcal K_2,n)$ admits a basic $\SDP$ solution over $\bA$.
\end{lemma}

\begin{proof}
Let $e,e_1,e_2,e_3$ be an orthonormal basis of $\R^4$, and for $s=(s_1,s_2,s_3)\in\set{\pm 1}^3$ set
\[
  g_s := \tfrac{1}{4}\bigl(e+s_1 e_1+s_2 e_2+s_3 e_3\bigr).
\]
Then $\norm{g_s}^2=\ip{g_s}{e}=1/4$. Distinct triples in the same context $\Omega_\pm$ disagree in two coordinates, so $\ip{g_s}{g_{s'}}=0$. Within either context $j\in\set{+,-}$, $\sum_{s\in\Omega_j}g_s=e$ and $\sum_{s\in E_i^j}g_s=\frac{1}{2}(e+e_i)$ for $i\in[3]$. Setting $u(j,E)=\sum_{s\in E}g_s$ gives $u(j,\emptyset)=0$, $u(j,\Omega_j)=e$, $u(j,E^c)=e-u(j,E)$, and $u(+,E_i^+)=u(-,E_i^-)$.

Put $\mathcal H=(\R^4)^{\otimes 2n}$ with factors indexed by $\alpha\in\set{H,V}\times[n]$, and $v_0=\bigotimes_\alpha e$. Every variable $u$ of $\bX(\mathcal K_2,n)$ reads at most one context $j_\alpha(u)\in\set{+,-}$ in each copy $\alpha$ (the horizontal and vertical copies are disjoint), on a set $A(u)$ of copies. For each $\omega\in\Omega(u):=\prod_{\alpha\in A(u)}\Omega_{j_\alpha(u)}$, let $G_\omega\in\mathcal H$ be the pure tensor with factor $g_{\omega_\alpha}$ at $\alpha\in A(u)$ and $e$ elsewhere. The vectors $\set{G_\omega}$ are pairwise orthogonal and sum to $v_0$. Partitioning $\Omega(u)=\bigsqcup_{c=1}^{m_u}\Omega(u,c)$ according to the Boolean formulas of the cells of $u$, set $v_{u,c}=\sum_{\omega\in\Omega(u,c)}G_\omega$ for $c\in[m_u]$ and $v_{u,c}=0$ for $c\in D\setminus[m_u]$. Then $\set{v_{u,a}}_{a\in D}$ are pairwise orthogonal, sum to $v_0$ (so $\ip{v_{u,a}}{v_0}=\norm{v_{u,a}}^2$), and satisfy $v_{u,a}=0$ outside $S$ for every unary constraint $U_S(u)$ (including root and boundary pins, whose forbidden cells have $\Omega(u,a)=\emptyset$). Setting $\mu_c(a)=\norm{v_{u,a}}^2$ satisfies every unary constraint.

For every binary constraint $E_\alpha(u,u')$, we have the vector identity
\begin{equation}\label{eq:coarsen}
  v_{u',b} = \sum_{a\in\alpha^{-1}(b)} v_{u,a} \qquad\text{for all } b\in D.
\end{equation}
For proper coarsenings, $A(u')\subseteq A(u)$ with matching contexts on $A(u')$, and summing over omitted copies replaces each $\sum_{s\in\Omega_j}g_s$ by $e$; for identifications $E_{\id}(y_\iota(w;+,E_i^+),y_\iota(w;-,E_i^-))$, both variables agree on copies $(\iota,1),\dots,(\iota,\abs{w})$ and carry the identical factors $\frac{1}{2}(e+e_i)$, $\frac{1}{2}(e-e_i)$, and $e$ in copy $(\iota,\abs{w}+1)$. For every binary constraint $c=E_\alpha(u,u')$ (noting $u\ne u'$), set $\mu_c(u\mapsto a,u'\mapsto b)=\mathbf 1_{b=\alpha(a)}\norm{v_{u,a}}^2$. By \eqref{eq:coarsen} and orthogonality of $\set{v_{u,a}}_a$, we obtain $\mu_c[u=a]=\norm{v_{u,a}}^2=\ip{v_{u,a}}{v_0}$, $\mu_c[u'=b]=\sum_{a\in\alpha^{-1}(b)}\norm{v_{u,a}}^2=\norm{v_{u',b}}^2=\ip{v_{u',b}}{v_0}$, and $\ip{v_{u,a}}{v_{u',b}}=\mathbf 1_{b=\alpha(a)}\norm{v_{u,a}}^2=\mu_c[u=a,u'=b]$, with diagonal second moments matching on $u$ and $u'$.
\end{proof}

Note that the vectors $g_{(+1,+1,+1)}$ and $g_{(-1,-1,-1)}$, which belong to different contexts, have inner product $-1/8<0$, which \cref{def:relaxations}(1) permits between variables sharing no constraint; the $\SoS_k$ witness below also satisfies global nonnegativity.

\subsection{Binary Tseitin contexts and level-\texorpdfstring{$k$}{k} SoS witnesses}\label{subsec:sos-witness}

Fix $k\ge 2$ and set $m=3k+2$. Let $K_m$ be the complete graph on $[m]$ with edge set $E(K_m)=\binom{[m]}{2}$, write $E(v)$ for the $m-1$ edges incident to $v\in[m]$, and set $b_1=1$, $b_v=0$ ($v\ge 2$) in $\F_2$ (compare \cite{Grigoriev01,Schoenebeck08}). Define the \emph{Tseitin context system} $\mathcal K_{\mathrm{Ts}}(m)$ with contexts $J=[m]$, outcome sets $\Omega_v=\set{\omega\in\F_2^{E(v)} : \sum_{e\in E(v)}\omega(e)=b_v}$, and identifications $(u,E_{u,e})\equiv(v,E_{v,e})$ for every edge $e=\set{u,v}$, where $E_{u,e}=\set{\omega\in\Omega_u:\omega(e)=1}$. No global choice exists, since summing $\sum_{e\in E(v)}x_e=b_v$ over all $v\in[m]$ yields $0=1$ in $\F_2$.

For $C\subseteq[m]$ with $\abs{C}\le 3k$, set $E(C)=\bigcup_{v\in C}E(v)$ and
\[
  \mathcal A_C := \Bigl\{x\in\F_2^{E(C)} : \sum_{e\in E(v)}x(e)=b_v\text{ for all }v\in C\Bigr\}.
\]

\begin{lemma}\label[lemma]{lem:tseitin-psd}
Let $m=3k+2$. For every $C\subseteq[m]$ with $\abs{C}\le 3k$, $\abs{\mathcal A_C}=2^{\abs{E(C)}-\abs{C}}>0$; letting $\nu_C$ be the uniform distribution on $\mathcal A_C$, $\nu_{C_2}$ marginalizes to $\nu_{C_1}$ whenever $C_1\subseteq C_2$ and $\abs{C_2}\le 3k$. Moreover, there exist a real inner product space $\mathcal H_1$ and vectors $w(C,f)\in\mathcal H_1$ for all $C\subseteq[m]$ with $\abs{C}\le k$ and $f:\F_2^{E(C)}\to\R$ such that
\[
  \ip{w(C,f)}{w(C',f')}
  = \mathbb E_{x\sim\nu_{C\cup C'}}\bigl[f(x|_{E(C)})\,f'(x|_{E(C')})\bigr].
\]
\end{lemma}

\begin{proof}
For a one-vertex extension $C'=C\cup\set{w}$ ($w\notin C$, $\abs{C'}\le 3k$), the $q=m-\abs{C'}\ge 2$ edges from $w$ to $[m]\setminus C'$ are unconstrained by $x\in\mathcal A_C$ except that their sum in $\F_2$ must equal $b_w-\sum_{u\in C}x(\set{w,u})$. Choosing the first $q-1$ freely uniquely determines the last, giving exactly $2^{q-1}$ extensions independently of $x$. Induction on $\abs{C}$ from $\abs{\mathcal A_\emptyset}=1$ proves the size formula and marginal consistency.

For positive semidefiniteness, let $\Gamma=\set{(C,\chi):C\subseteq[m],\,\abs{C}\le k,\,\chi\in\F_2^{E(C)}}$, viewing $\chi$ as the real character $\chi(x)=(-1)^{\sum_{e\in E(C)}\chi(e)x(e)}$ on $\F_2^{E(C)}$. Define the real symmetric matrix $G$ on $\Gamma$ by
\[
  G_{(C,\chi),(C',\chi')} := \mathbb E_{x\sim\nu_{C\cup C'}}\bigl[\chi(x|_{E(C)})\chi'(x|_{E(C')})\bigr].
\]
For any $U\subseteq[m]$ with $\abs{U}\le 3k$, $\mathcal A_U=x_0+L_U$ is a coset of a linear subspace $L_U\subseteq\F_2^{E(U)}$; any character $\psi$ on $\F_2^{E(U)}$ averages over $\nu_U$ to $\psi(x_0)\in\set{\pm 1}$ if $\psi$ is constant on $\mathcal A_U$, and to $0$ otherwise (if $\psi(y_0)=-1$ for $y_0\in L_U$, shifting by $y_0$ negates the average). Thus every entry $G_{p,q}$ lies in $\set{0,+1,-1}$, and $G_{p,q}=\sigma\in\set{\pm 1}$ iff $\chi(x|_{E(C)})=\sigma\chi'(x|_{E(C')})$ for all $x\in\mathcal A_{C\cup C'}$.

Define $p\approx q \iff G_{p,q}\ne 0$, which is reflexive ($G_{p,p}=1$) and symmetric. If $p=(C_1,\chi_1)$, $q=(C_2,\chi_2)$, $r=(C_3,\chi_3)$ satisfy $G_{p,q}=\sigma_1\in\set{\pm 1}$ and $G_{q,r}=\sigma_2\in\set{\pm 1}$, put $U=C_1\cup C_2\cup C_3$. Since $\abs{U}\le 3k$, $\nu_U$ exists and marginalizes to $\nu_{C_1\cup C_2}$, $\nu_{C_2\cup C_3}$, and $\nu_{C_1\cup C_3}$. Every $x\in\mathcal A_U$ satisfies $\chi_1(x|_{E(C_1)})=\sigma_1\chi_2(x|_{E(C_2)})=\sigma_1\sigma_2\chi_3(x|_{E(C_3)})$, so averaging over $\nu_U$ yields $G_{p,r}=\sigma_1\sigma_2\in\set{\pm 1}$. Hence $\approx$ is an equivalence relation. Picking a base $b_B\in B$ in each equivalence class $B\subseteq\Gamma$ gives $G_{p,q}=G_{b_B,p}G_{b_B,q}$ for $p,q\in B$ and $0$ across classes, so $G=\sum_B u_B u_B^\top\succeq 0$, where $(u_B)_p=G_{b_B,p}$ for $p\in B$ and $0$ otherwise.

Take a Gram representation $\ip{\psi_{C,\chi}}{\psi_{C',\chi'}}=G_{(C,\chi),(C',\chi')}$ in a real inner product space $\mathcal H_1$. Expanding $f:\F_2^{E(C)}\to\R$ in the character basis as $f=\sum_\chi\widehat f(\chi)\chi$ and putting $w(C,f):=\sum_\chi\widehat f(\chi)\psi_{C,\chi}$ yields the desired inner-product identity by bilinearity.
\end{proof}

\begin{lemma}\label[lemma]{lem:sos-witness}
For every $k\ge 2$ and $n\ge 1$, the instance $\bX(\mathcal K_{\mathrm{Ts}}(3k+2),n)$ admits an $\SoS_k$ solution over $\bA$.
\end{lemma}

\begin{proof}
Set $m=3k+2$ and $\bX=\bX(\mathcal K_{\mathrm{Ts}}(m),n)$. Each variable $u\in V(\bX)$ reads at most one context $j_\alpha(u)\in[m]$ per copy $\alpha\in\set{H,V}\times[n]$, on a subset $A(u)$ of copies. For $S\subseteq V(\bX)$, put $C_\alpha(S)=\set{j_\alpha(u):u\in S,\,\alpha\in A(u)}$; then $\abs{C_\alpha(S)}\le\abs{S}$ and $C_\alpha(S\cup S')=C_\alpha(S)\cup C_\alpha(S')$.

For $\abs{S}\le 2k$, we have $\abs{C_\alpha(S)}\le 2k\le 3k$, so the product law $\nu_S^{\mathrm{prod}}:=\bigotimes_\alpha\nu_{C_\alpha(S)}$ on $\prod_\alpha\mathcal A_{C_\alpha(S)}$ is defined. Each $u\in S$ induces a deterministic map $\Phi_u:\prod_\alpha\mathcal A_{C_\alpha(S)}\to D$ evaluating the partition cell of $u$ on $(x_\alpha|_{E(j_\alpha(u))})_{\alpha\in A(u)}$. Define $\mu_S$ on $D^S$ as the pushforward of $\nu_S^{\mathrm{prod}}$ under $x\mapsto(\Phi_u(x))_{u\in S}$. Consistency under restriction follows from \cref{lem:tseitin-psd}. Local satisfaction holds pointwise on $\prod_\alpha\mathcal A_{C_\alpha(S)}$: forbidden cells never occur for unary pins; proper coarsenings hold by definition of the partition cells; and for an identification $E_{\id}(y_\iota(w;u_0,E_{u_0,e}),y_\iota(w;v_0,E_{v_0,e}))$ along $e=\set{u_0,v_0}$, every $x_{\alpha_0}\in\mathcal A_{C_{\alpha_0}(S)}$ ($\alpha_0=(\iota,\abs{w}+1)$) assigns a single bit $x_{\alpha_0}(e)$ to $e$, making the two events coincide while all earlier copies agree.

For positive semidefiniteness, form $\mathcal H=\mathcal H_1^{\otimes 2n}$ using \cref{lem:tseitin-psd}. For $\abs{S}\le k$ and $\phi\in D^S$, put $F_{S,\phi}=\set{a\in\prod_\alpha\mathcal A_{C_\alpha(S)}:\Phi_u(a)=\phi(u)\text{ for all }u\in S}$ and
\[
  W_{S,\phi} := \sum_{a\in F_{S,\phi}} \bigotimes_\alpha w\bigl(C_\alpha(S),\,\mathbf 1_{\set{a_\alpha}}\bigr) \in \mathcal H.
\]
By \cref{lem:tseitin-psd}, for any $(S,\phi)$ and $(S',\phi')$ with $\abs{S},\abs{S'}\le k$,
\begin{align*}
  \ip{W_{S,\phi}}{W_{S',\phi'}}
  &= \sum_{a\in F_{S,\phi}}\sum_{a'\in F_{S',\phi'}} \prod_\alpha
     \nu_{C_\alpha(S\cup S')}\bigl[x_\alpha|_{E(C_\alpha(S))}=a_\alpha,\,x_\alpha|_{E(C_\alpha(S'))}=a'_\alpha\bigr] \\
  &= \nu_{S\cup S'}^{\mathrm{prod}}\bigl[\Phi_u(x)=\phi(u)\ \forall u\in S,\;\Phi_{u'}(x)=\phi'(u')\ \forall u'\in S'\bigr],
\end{align*}
which equals $\mu_{S\cup S'}[\phi\cup\phi']$ if $\phi|_{S\cap S'}=\phi'|_{S\cap S'}$ and $0$ otherwise. Thus the level-$k$ moment matrix is the Gram matrix of $\set{W_{S,\phi}}$, hence positive semidefinite.
\end{proof}

\subsection{Proof of the theorem}\label{subsec:sdp-proof}

\begin{proof}[Proof of \cref{thm:sdp}]
Part (a) follows from \cref{thm:main}(a) since basic $\SDP$, $\SA_k$, and $\SoS_k$ ($k\ge 2$) each imply $\BLP$ feasibility. For (b), if $T$ does not tile, let $h=h(T)\ge 2$ be minimal such that $\set{0,\dots,h-1}^2$ has no tiling, and set $n=h-1\ge 1$. Since $\mathcal K_2$ and $\mathcal K_{\mathrm{Ts}}(3k+2)$ have no global choice, \cref{lem:extraction} implies that $\bX(\mathcal K_2,n)$ and $\bX_k:=\bX(\mathcal K_{\mathrm{Ts}}(3k+2),n)$ have no weak solution; \cref{lem:sdp-witness,lem:sos-witness} supply the basic $\SDP$ and $\SoS_k$ solutions.

For (c), composing with $M\mapsto T_M$ (\cref{prop:tilings}) reduces the co-r.e.-complete non-halting problem to each recognition problem (and to the existential level problems). For co-r.e.\ membership of each fixed test on an input template $(\bA',\bB')$, enumerate all finite instances $\bX$ and check $\bX\not\to\bB'$ (finite search) together with exact feasibility of the test on $\bX$: for $\SA_k$ this is a finite rational linear program; for basic $\SDP$ (bounding the dimension of $\mathcal H$ by $1+\abs{V(\bX)}\abs{A'}$) and $\SoS_k$ (factoring $M=U^\top U$ over $\R$), exact feasibility is an existential first-order sentence over the real closed field $(\R,+,\cdot,0,1,\le)$, decidable by Tarski--Seidenberg quantifier elimination.
\end{proof}

\paragraph{Relation to Peng's reduction.}
The unrestricted undecidability conclusions for the basic $\SDP$ and $\SoS$ can also be obtained by combining Peng's reduction with the parity calculation above.
Sherali--Adams feasibility alone would not give the required positive semidefiniteness.
Use Peng's Boolean source, which contains all the relations of $\bC$ from \cref{sec:reductions}.
On the non-tiling side let $b\ge1$ be the sound consistency width of \cite[Proposition~4.2]{Peng26}.
Fix $k\ge3$ so that $2k$ covers the target arity six.
Use the unsatisfiable partial-sum instance of \cref{sec:reductions} on $K_m$ with $m=3t+2$ and $t=2bk$.

For each representative $(U,a)$ of an output variable, $a$ is a function on the surviving assignments to $U$, where $|U|\le b$.
Evaluate it on the random partial solution induced by the edge bits at $V(U)$, the set of vertices used by variables in $U$ as in \cref{sec:reductions}.
This uses at most $2b$ vertices. The uniform laws of \cref{lem:tseitin-psd} at parameter $t$ therefore give joint laws on any $2k+1$ representatives, since $2b(2k+1)\le3t$.
The support survives pruning by marginal consistency.
Identified representatives agree almost surely, first for a generating identification and then by transitivity using triple laws.
As in \cite[Lemma~5.2]{Peng26}, we may replace one representative at a time in any $2k$-tuple, so the laws descend to the quotient and satisfy each constraint by evaluating in its witnessing power.
Fix one representative per output variable. For a prescribed assignment on at most $k$ variables, the indicator of its occurrence is a function of the edges incident to at most $t$ vertices.
Extend it by zero off the local parity solutions.
The vectors of \cref{lem:tseitin-psd} for these indicators have exactly the required joint probabilities as inner products.
This gives $\SoS_k$ feasibility, while soundness excludes a weak solution.
On the tiling side Peng's $\BLP$ rounding applies.
Our direct witnesses above work on the unary and binary signature already at $k=2$, and the two-context witness is used again in \cref{sec:application}.
\section{Digraphs of height four}\label{sec:digraphs}

We transfer \cref{thm:main} to finite directed graphs (digraphs), i.e., structures with a single binary relation. Following \cite{BDJN15}, a finite digraph $\mathbf G=(V,E)$ is \emph{balanced} if there is a level function $\operatorname{lev}:V\to\N$ with $\operatorname{lev}(v)=\operatorname{lev}(u)+1$ for every arc $(u,v)\in E$. We normalize $\operatorname{lev}$ so that its minimum on every weakly connected component is $0$; it is then unique, and the \emph{height} of $\mathbf G$ is its maximum value. A balanced digraph of height $h$ need not contain a directed path with $h$ arcs, and the height-four digraphs of \cref{thm:digraph} do not.

\begin{theorem}\label{thm:digraph}
There exist a finite digraph $\mathbf G$ and a computable map $T\mapsto\mathbf H_T$ from seeded tiling systems to finite digraphs with $\mathbf G\to\mathbf H_T$, all balanced of height four, such that (a) and (b) of \cref{thm:main} hold for $(\mathbf G,\mathbf H_T)$. Hence \cref{cor:main}\textup{(i)} and the decision version of \cref{cor:main}\textup{(ii)} hold for promise digraph homomorphism problems on balanced digraphs of height four with the fixed left digraph $\mathbf G$.
\end{theorem}

We use the balanced digraph construction $\mathcal D$ of Bul\'in, Deli\'c, Jackson, and Niven \cite[Section 3]{BDJN15} (see also \cite[Theorem 6.10]{BG21} for digraph reductions of PCSPs). Let $\mathbf S=(S;R_1,\dots,R_q)$, $q\ge1$, be a finite relational structure in which every relation $R_i$ is nonempty of arity $k_i\ge 1$, put $k=\sum_{i=1}^q k_i\ge 1$, and form the single nonempty $k$-ary product relation $R=R_1\times\dots\times R_q\subseteq S^k$ by concatenation. For $I\subseteq[k]$, define the oriented path $Q_I$ of height $k+2$ from $\iota$ (level $0$) to $\tau$ (level $k+2$): start with an arc $\iota\to b_0$; for $l=1,\dots,k$, connect boundary $b_{l-1}$ (level $l$) to boundary $b_l$ (level $l+1$) by a single arc $b_{l-1}\to b_l$ if $l\in I$, and by a \emph{zigzag} $b_{l-1}\to H'_l\leftarrow L'_l\to b_l$ with private \emph{lower spur} $L'_l$ (level $l$) and \emph{upper spur} $H'_l$ (level $l+1$) if $l\notin I$; finish with $b_k\to\tau$. Put $Q=Q_\emptyset$. By \cite[Observation 3.1]{BDJN15}, $Q_I\to Q_J$ exists iff $I\subseteq J$, and when it exists it is unique (preserving levels and collapsing each zigzag at $l\in J\setminus I$ via $L'_l\mapsto b_{l-1}$, $H'_l\mapsto b_l$).

Following \cite[Definition 3.2]{BDJN15}, $\mathcal D(\mathbf S)$ has disjoint vertex sets $S$ (level $0$) and $R$ (level $k+2$), and for each $e=(a,r)\in S\times R$ a private copy $P_e$ of $Q_{\set{l\in[k]:a=r_l}}$ from $a$ to $r$. Then $\mathcal D(\mathbf S)$ is balanced of height $k+2$ and computable from $\mathbf S$. Any homomorphism $h:\mathbf S\to\mathbf S'$ lifts to $\mathcal D(h):\mathcal D(\mathbf S)\to\mathcal D(\mathbf S')$ acting as $h$ on $S$, $h^{(k)}$ on $R$, and by the unique path homomorphism $P_{(a,r)}\to P_{(h(a),h^{(k)}(r))}$ on each private path.

Write $x\xrightarrow{Q_I}y$ for the primitive positive (pp) formula asserting a homomorphic image of $Q_I$ from $x$ to $y$. Because $\mathcal D(\mathbf S)$ has height $k+2$ and the internal vertices of $Q_I$ are connected in levels $1,\dots,k+1$, any image of $Q_I$ maps $\iota$ into $S$, $\tau$ into $R$, and all internal vertices into one private path $P_{(a,r)}$. By \cite[Lemma 3.6]{BDJN15}, the signature-dependent pp-formulas
\[
  \phi_{\mathrm{dom}}(x)\equiv \exists y\,(x\xrightarrow{Q}y), \qquad
  \phi_R(x_1,\dots,x_k)\equiv \exists y\,\bigwedge_{l=1}^k\bigl(x_l\xrightarrow{Q_{\set{l}}}y\bigr)
\]
define $S$ and $R$ (and by projection each $R_i$) simultaneously inside $\mathcal D(\mathbf S)$ and $\mathcal D(\mathbf S')$. Consequently, every $F\in\Pol(\mathcal D(\mathbf S),\mathcal D(\mathbf S'))$ of arity $n$ restricts to $F|_{S^n}\in\Pol(\mathbf S,\mathbf S')$ compatibly with minors ($(F^\pi)|_{S^m}=(F|_{S^n})^\pi$ for $\pi:[n]\to[m]$), and replacing variables and constraints by pp-gadgets yields a polynomial-time reduction from $\PCSP(\mathbf S,\mathbf S')$ to $\PCSP(\mathcal D(\mathbf S),\mathcal D(\mathbf S'))$.

\begin{lemma}\label[lemma]{lem:lift-sym}
Let $(\mathbf S,\mathbf S')$ be a finite template over a nonempty signature with all relations nonempty, and let $n\ge 1$. If $\Pol(\mathbf S,\mathbf S')$ has a symmetric $j$-ary operation $f_j$ for every $1\le j\le n$, then $\Pol(\mathcal D(\mathbf S),\mathcal D(\mathbf S'))$ has a symmetric $n$-ary operation $F_n$.
\end{lemma}

\begin{proof}
Write $G=\mathcal D(\mathbf S)$ and $H=\mathcal D(\mathbf S')$, both balanced of height $k+2$. Write $f_j^{(k)}$ for $f_j$ applied coordinatewise to $k$-tuples, and $P_{e,l}$ for the $l$-th segment of the path $P_e$ (the single arc or zigzag between $b_{l-1}$ and $b_l$). For $\mathbf u=(u_1,\dots,u_n)\in V(G)^n$, let $\ell(\mathbf u)=\min_i\operatorname{lev}(u_i)$ and $J(\mathbf u)=\set{i\in[n]:\operatorname{lev}(u_i)=\ell(\mathbf u)}$ of size $j$, with active entries $w_1,\dots,w_j$ in any order (immaterial by symmetry of $f_j$). Define $F_n(\mathbf u)\in V(H)$ at level $\ell=\ell(\mathbf u)$ as follows. If $\ell=0$, set $F_n(\mathbf u)=f_j(w_1,\dots,w_j)\in S'$. If $\ell=k+2$, set $F_n(\mathbf u)=f_j^{(k)}(w_1,\dots,w_j)\in R^{\mathbf S'}$. If $1\le\ell\le k+1$, each $w_m$ lies in the interior of a unique path $P_{e_m}$ with $e_m=(a_m,r^{(m)})\in S\times R^{\mathbf S}$; set $e'=(a',r')=(f_j(a_1,\dots,a_j),\,f_j^{(k)}(r^{(1)},\dots,r^{(j)}))$. Each $w_m$ is $b_{\ell-1}$, $L'_\ell$ (if $\ell\le k$), or $H'_{\ell-1}$ (if $\ell\ge 2$). Inside $P_{e'}$ at level $\ell$, define $F_n(\mathbf u)$ by: (1) $b_{\ell-1}$ if every $w_m=b_{\ell-1}$; (2) $L'_\ell$ if every $w_m\in\set{b_{\ell-1},L'_\ell}$ with at least one $L'_\ell$ and $P_{e',\ell}$ is a zigzag (else $b_{\ell-1}$); (3) $H'_{\ell-1}$ if every $w_m\in\set{b_{\ell-1},H'_{\ell-1}}$ with at least one $H'_{\ell-1}$ and $P_{e',\ell-1}$ is a zigzag (else $b_{\ell-1}$); (4) $b_{\ell-1}$ if both $L'_\ell$ and $H'_{\ell-1}$ appear. Clearly $F_n$ is symmetric.

To check arc preservation, let $(\mathbf u,\mathbf v)$ be an arc in $G^n$. Every arc raises level by $1$, so $\ell(\mathbf v)=\ell(\mathbf u)+1$ and $J(\mathbf v)=J(\mathbf u)$ of size $j$, with active arcs $(w_m,w'_m)$ from level $\ell$ to $\ell+1$. If $\ell=0$, each $(w_m,w'_m)$ is $a_m\to b_0$ in $P_{e_m}$, mapping to $a'\to b_0$ in $P_{e'}$. If $\ell=k+1$, no upper spur $H'_k$ has outgoing arcs, so each $(w_m,w'_m)$ is $b_k\to r^{(m)}$ in $P_{e_m}$, mapping to $b_k\to r'$ in $P_{e'}$. If $1\le\ell\le k$, because upper spurs have no outgoing arcs and lower spurs have no incoming arcs, every $(w_m,w'_m)$ lies in segment $P_{e_m,\ell}$ with $w_m\in\set{b_{\ell-1},L'_\ell}$ and $w'_m\in\set{b_\ell,H'_\ell}$; hence case (4) never occurs on an arc and $\mathbf u,\mathbf v$ determine the same path $P_{e'}$. If $P_{e',\ell}$ is a single edge, rules (1)--(3) give the arc $b_{\ell-1}\to b_\ell$. If $P_{e',\ell}$ is a zigzag, the only non-arc in $\set{b_{\ell-1},L'_\ell}\times\set{b_\ell,H'_\ell}$ is $(b_{\ell-1},b_\ell)$; if $(F_n(\mathbf u),F_n(\mathbf v))=(b_{\ell-1},b_\ell)$, then every $w_m=b_{\ell-1}$ and $w'_m=b_\ell$, so every $P_{e_m,\ell}$ is a single edge ($a_m=(r^{(m)})_\ell$), whence $a'=r'_\ell$ and $P_{e',\ell}$ would be a single edge, a contradiction.
\end{proof}

\begin{proof}[Proof of \cref{thm:digraph}]
Drop $U_\emptyset$ from $(\bA,\bB_T)$ of \cref{sec:template} to obtain the reduct $(\bA^-,\bB_T^-)$ over $\sigma^-=\sigma\setminus\set{U_\emptyset}$. Every relation of $\bA^-$ and $\bB_T^-$ is nonempty, and $\Pol(\bA^-,\bB_T^-)=\Pol(\bA,\bB_T)$ because $(U_\emptyset^{\bA})^n=\emptyset$ for $n\ge 1$. Moreover $\PCSP(\bA,\bB_T)$ reduces to $\PCSP(\bA^-,\bB_T^-)$ by replacing each constraint $U_\emptyset(x)$ with $U_{\set{1}}(x)\land U_{\set{2}}(x)$, which no element of $\bA$ and no record satisfies. Hence $\PCSP(\bA^-,\bB_T^-)$ is $\NP$-hard when $T$ does not tile.

Set $\mathbf G=\mathcal D(\mathcal D(\bA^-))$ and $\mathbf H_T=\mathcal D(\mathcal D(\bB_T^-))$. Since $\mathcal D(\bA^-)$ and $\mathcal D(\bB_T^-)$ are digraphs ($k=2$), $\mathbf G$ and $\mathbf H_T$ are balanced of height $2+2=4$ (\cite[Remark 3.5]{BDJN15}). Neither contains a directed path with four arcs: such a path would run along one private path $P_{(a,r)}$ whose two middle segments are both single arcs, forcing $a=r_1=r_2$, that is, a loop in $\mathcal D(\bA^-)$ or $\mathcal D(\bB_T^-)$, and balanced digraphs have no loops. Moreover, $\mathbf G\to\mathbf H_T$, and $T\mapsto\mathbf H_T$ is computable. If $T$ tiles, \cref{thm:main}(a) and two applications of \cref{lem:lift-sym} give symmetric polymorphisms of $(\mathbf G,\mathbf H_T)$ of every arity, so $\BLP$ decides $\PCSP(\mathbf G,\mathbf H_T)$ by \cite[Theorem 7.9]{BBKO21}. If $T$ does not tile, composing the uniform pp-definitions twice restricts every $F\in\Pol(\mathbf G,\mathbf H_T)$ to $F|_{D^n}\in\Pol(\bA^-,\bB_T^-)=\Pol(\bA,\bB_T)$ compatibly with minors, transferring the lists $I$ of \cref{thm:main}(b) (and ruling out symmetric operations of arity $>d$), while composing the pp-gadget reductions transfers $\NP$-hardness. The last statement follows by composing with \cref{prop:tilings}, exactly as in the proof of \cref{cor:main}.
\end{proof}
\section{Finite tractability}\label{sec:finite}

A \emph{sandwich} for a template $(\bA,\bB)$ is a finite structure $\bC$ of the same signature with homomorphisms $\bA\to\bC\to\bB$. Following \cite[Definition 1]{AB21}, $(\bA,\bB)$ is \emph{finitely tractable} if it admits a sandwich $\bC$ with $\CSP(\bC)\in\PP$. An operation $c:C^r\to C$ ($r\ge 2$) is \emph{cyclic} if $c(x_1,x_2,\dots,x_r)=c(x_2,\dots,x_r,x_1)$ for all $x_1,\dots,x_r\in C$. By \cite[Theorem 4.1]{BK12} (quoted in \cite[Theorem 2.3]{KMZ22}) and the CSP dichotomy \cite{Bulatov17,Zhuk20}, a finite structure $\bC$ that lacks a cyclic polymorphism of some prime arity $p>\abs{C}$ (in particular, one with no cyclic polymorphism of any arity $r\ge 2$) has $\NP$-complete $\CSP(\bC)$, whereas any $\bC$ with a cyclic polymorphism $c$ of arity $r\ge 2$ satisfies $\CSP(\bC)\in\PP$: retracting onto the core $\bC^*$ via $e:\bC\to\bC^*$ gives a cyclic polymorphism $c^*=e\circ c|_{(\bC^*)^r}$ of $\bC^*$ whose diagonal $g(x)=c^*(x,\dots,x)$ is an endomorphism, hence an automorphism, of the core $\bC^*$; so $g^{-1}\circ c^*$ is an idempotent cyclic polymorphism of $\bC^*$ and $\CSP(\bC)=\CSP(\bC^*)\in\PP$.

\begin{theorem}\label{thm:finite}
There exist a fixed finite signature $\sigma'$ (unary and binary symbols only), a fixed $16$-element $\sigma'$-structure $\bA'$, and a computable map $M\mapsto\bB'_M$ from deterministic one-tape Turing machines to finite $\sigma'$-structures with $\bA'\to\bB'_M$ such that:
\begin{enumerate}[label=(\alph*),leftmargin=*,nosep]
\item[\textup{(o)}] for every $M$, $\BLP$ decides $\PCSP(\bA',\bB'_M)$;
\item if $M$ halts on the blank tape, there is a sandwich $\bA'\to\bC\to\bB'_M$ where $\bC$ is defined by affine linear equations over a finite prime field (so $\CSP(\bC)\in\PP$ and $\bC$ has cyclic polymorphisms);
\item if $M$ does not halt on the blank tape, no finite sandwich $\bA'\to\bC\to\bB'_M$ has a cyclic polymorphism of any arity $r\ge 2$; more precisely, for the tiling system $T'_M$ of \cref{prop:torus}, any finite sandwich $\bC$ with a cyclic polymorphism yields a seeded torus tiling of $T'_M$ of side at most $\abs{C}$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label[corollary]{cor:finite}
\leavevmode
\begin{enumerate}[label=(\arabic*),leftmargin=*,nosep]
\item \emph{(Unconditional.)} Recognizing whether a finite template admits a finite cyclic sandwich is r.e.-complete, and no computable function bounds the smallest cyclic sandwich size in terms of the template, even for templates $(\bA',\bB)$ promised to be decided by $\BLP$.
\item \emph{(Assuming $\PP\ne\NP$.)} Recognizing finite tractability is r.e.-complete, and no computable function bounds the smallest tractable sandwich size in terms of $(\bA,\bB)$, even for templates $(\bA',\bB)$ promised to be decided by $\BLP$.
\item Parts (1) and (2) also hold for balanced digraphs of height four with a fixed left digraph (retaining the $\BLP$ promise), and (without the $\BLP$ promise) for structures over a fixed symmetric signature of two unary and two symmetric binary relations. In particular, assuming $\PP\ne\NP$, \cite[Problems 4.4 and 5.1]{KMZ22} both have affirmative answers.
\end{enumerate}
\end{corollary}

Part (2) answers the finite tractability recognition question of \cite[Section 10]{Larrauri25} under $\PP\ne\NP$ (if $\PP=\NP$, $\bC=\bA$ always works), and strengthens the large-sandwich examples of \cite[Section 3]{KMZ22}, whose smallest tractable sandwiches have explicit size, by ruling out any computable bound in terms of the template. $\BLP$ decidability is a promise on inputs, not a property to be certified. In (3) we read \cite[Problem 4.4]{KMZ22} as a question about structures all of whose relations are symmetric; for a single undirected graph the answer is negative by \cite[Corollary 4.3]{KMZ22}, and our structures use two unary and two symmetric binary relations.

\subsection{Seeded torus tilings with walls and reset rows}\label{subsec:torus}

A \emph{seeded tiling of the $m\times m$ torus} $(\Z/m\Z)^2$ ($m\ge 1$) for $T=(\cT,O,H,V)$ is a map $t:(\Z/m\Z)^2\to\cT$ with $t(0,0)\in O$, $(t(i,j),t(i+1,j))\in H$, and $(t(i,j),t(i,j+1))\in V$ for all $i,j\in\Z/m\Z$.

\begin{proposition}\label[proposition]{prop:torus}
There is a computable map $M\mapsto T'_M=(\cT,O,H,V)$ from deterministic one-tape Turing machines to seeded tiling systems such that: (i) $T'_M$ always tiles $\N^2$; (ii) a seeded tiling of $(\Z/m\Z)^2$ for any $m\ge 1$ implies that $M$ halts on the blank tape; (iii) if $M$ halts, $T'_M$ tiles $(\Z/m\Z)^2$ for every sufficiently large $m$ (in particular, arbitrarily large primes $p$).
\end{proposition}

\begin{proof}
Start from $M=(Q,\Gamma,\sqcup,\delta_M,q_0)$ on a one-way infinite tape (never moving left from cell $0$, as in \cref{prop:tilings}). Form a total machine $M'$ with states $Q'=Q\sqcup\set{q_{\mathrm{rew}},q_{\mathrm{acc}}}$, alphabet $\Gamma'=\Gamma\times\set{0,1}$ (an immutable track bit $\ell=1$ at cell $0$ and $\ell=0$ elsewhere), and moves $\set{\mathsf L,\mathsf S,\mathsf R}$. On $q\in Q$, $M'$ simulates $M$ preserving $\ell$; where $\delta_M(q,s)$ is undefined, $M'$ moves into $q_{\mathrm{acc}}$ staying in place ($\mathsf S$) if $\ell=1$, and otherwise moves left ($\mathsf L$) into $q_{\mathrm{rew}}$ without altering tape symbols. In $q_{\mathrm{rew}}$, $M'$ moves left while $\ell=0$ and enters $q_{\mathrm{acc}}$ ($\mathsf S$) at $\ell=1$. In $q_{\mathrm{acc}}$, $M'$ stays stationary forever. Thus $M'$ never halts, never steps left from $\ell=1$, and reaches a stationary accepting configuration in $q_{\mathrm{acc}}$ at cell $0$ at some time $t_0\ge 1$ iff $M$ halts on the blank tape.

Set $\Sigma'=\Gamma'\cup(Q'\times\Gamma')$, let $\#$ be a wall symbol, $\Lambda=\Sigma'\cup\set{\#}$, $s_{\mathrm{init}}=(q_0,(\sqcup,1))$, $s_{\mathrm{blank}}=(\sqcup,0)$, and $\Sigma_{\mathrm{acc}}=\set{(q_{\mathrm{acc}},(a,1)):a\in\Gamma}$. Define $\cT$ as all $(a,b,c,\beta)\in\Lambda^3\times\set{0,1}$ ($\beta$ is the \emph{reset-row flag}) satisfying: (1) \emph{no adjacent walls}: $(a,b)\ne(\#,\#)$ and $(b,c)\ne(\#,\#)$; (2) \emph{track-bit discipline}: if $b\ne\#$, then $b$ has $\ell=1$ if and only if $a=\#$, and if $c\ne\#$, then $c$ has $\ell=1$ if and only if $b=\#$; (3) \emph{at most one head per triple not centered at a wall}: if $b\ne\#$, at most one of $a,b,c$ lies in $Q'\times\Gamma'$; (4) \emph{reset rows}: if $\beta=1$, every non-wall among $a,b,c$ lies in $\set{s_{\mathrm{init}},s_{\mathrm{blank}}}$, with $b=s_{\mathrm{init}}$ if $a=\#$, $b=s_{\mathrm{blank}}$ if $a,b\ne\#$, $c=s_{\mathrm{init}}$ if $b=\#$, and $c=s_{\mathrm{blank}}$ if $b,c\ne\#$.

Put $O=\set{(a,\#,c,1)\in\cT}$ (containing $(s_{\mathrm{blank}},\#,s_{\mathrm{init}},1)$). Define $((a,b,c,\beta),(a',b',c',\beta'))\in H$ iff $a'=b$, $b'=c$, $\beta=\beta'$. Define $((a,b,c,\beta),(a',b',c',\beta'))\in V$ iff wall positions persist ($a'=\#\iff a=\#$, $b'=\#\iff b=\#$, $c'=\#\iff c=\#$), and moreover: if $\beta'=1$ (into a reset row), then $a=\#\implies b\in\Sigma_{\mathrm{acc}}$; if $\beta'=0$ and $b\in\Sigma'$, then $b'=\mathrm{next}(a,b,c)$, where $\mathrm{next}(a,b,c)$ is undefined if $b=(q,g)$ moves $\mathsf R$ while $c=\#$ (forbidding wall crashes), and otherwise equals the unique updated center symbol of $M'$ (at most one of $a,b,c$ carries a head: the value is $(q',g')$ if $b=(q,g)$ writes $g'$, enters $q'$ and stays; $g'$ if $b=(q,g)$ writes $g'$ and moves $\mathsf L$ or $\mathsf R$; $(q',b)$ if the head at $a$ moves $\mathsf R$, or the head at $c$ moves $\mathsf L$, into state $q'$; and $b$ otherwise). Note that $\beta=1$ does not disable outgoing transitions to $\beta'=0$.

For (i), let $c_j(i)\in\Sigma'$ ($i,j\ge 0$) be cell $i$ of $M'$ at time $j$, with $c_j(-1)=\#$; then $t(0,j)=(s_{\mathrm{blank}},\#,c_j(0),[j=0])$ and $t(i,j)=(c_j(i-2),c_j(i-1),c_j(i),[j=0])$ ($i\ge 1$) tile $\N^2$ with $t(0,0)\in O$.

For (ii), suppose $t:(\Z/m\Z)^2\to\cT$ tiles the torus. Since $t(0,0)\in O$ has center $\#$ and adjacent walls are forbidden, $m\ge 2$. By $H$, each row $j$ has a constant flag $\beta_j$ ($\beta_0=1$); by $V$, wall columns persist vertically. Let $L\in\set{2,\dots,m}$ be minimal with column $L\bmod m$ a wall column, and $S\in\set{1,\dots,m}$ minimal with $\beta_{S\bmod m}=1$. Row $0$ holds $s_{\mathrm{init}},s_{\mathrm{blank}},\dots,s_{\mathrm{blank}}$ in columns $1,\dots,L-1$. Inductively for $j=0,\dots,S-1$, since $\beta_1=\dots=\beta_{S-1}=0$ and wall crashes are forbidden, columns $1,\dots,L-1$ of row $j$ hold the first $L-1$ cells of $M'$ at time $j$. Finally, $\beta_{S\bmod m}=1$ forces column $1$ of row $S-1$ (right of wall column $0$) into $\Sigma_{\mathrm{acc}}$, so $M'$ accepts at time $S-1$ and $M$ halts.

For (iii), if $M$ halts, $M'$ reaches stationary acceptance at time $t_0\ge 1$ using only cells $0,\dots,r_0-1$. For any $m\ge\max(t_0+2,r_0+2)$, place a single wall at column $0$, $c_j(i-1)$ in columns $1\le i<m$ of row $j$ ($0\le j<m$), and flag $\beta=[j=0]$, taking triples modulo $m$. Cell $m-2\ge r_0$ is never visited by the head, preventing wall crashes and dual-head triples at column $0$, and at row $m-1\ge t_0$ column $1$ lies in $\Sigma_{\mathrm{acc}}$, satisfying the vertical seam into row $0$.
\end{proof}

\subsection{Sum records on 16 labels and the affine sandwich}\label{subsec:sum-records}

Let $D'=[16]$, let $\sigma'$ contain unary $U_S$ ($S\subseteq D'$) and binary $E_\alpha$ ($\alpha:D'\to D'$), and define $\bA'$ on $D'$ by $U_S^{\bA'}=S$, $E_\alpha^{\bA'}=\set{(a,\alpha(a)):a\in D'}$.

\begin{definition}[Sum record]\label[definition]{def:sum-record}
For a seeded tiling system $T=(\cT,O,H,V)$ and a finite set $N$, a \emph{sum record} over $N$ is a pair $r=(\pre,t)$ where:
\begin{enumerate}[label=(\arabic*),leftmargin=*,nosep]
\item $\pre$ is a total preorder on $2^N$ (writing $U\tie W$ for a tie; no monotonicity under inclusion is assumed) with $\emptyset\not\tie N$ and \emph{cancellation}: $U\tie U'\iff U\cup W\tie U'\cup W$ whenever $W\cap(U\cup U')=\emptyset$;
\item for every $S\subseteq N$ with $S\not\tie\emptyset$ and all $X,Y\subseteq N$, $t(X,Y,S)\in\cT$ satisfies $t(\emptyset,\emptyset,S)\in O$, \emph{invariance} ($X\tie X'$ implies $t(X,Y,S)=t(X',Y,S)$ and $t(Y,X,S)=t(Y,X',S)$), and \emph{increments}: whenever $X\cap S=\emptyset$, $(t(X,Y,S),t(X\cup S,Y,S))\in H$ and $(t(Y,X,S),t(Y,X\cup S,S))\in V$.
\end{enumerate}
\end{definition}

For $\alpha:N\to N'$, the pushforward $\pf\alpha r=(\pre',t')$ reads all comparisons and tiles through $\alpha^{-1}$, preserving all axioms and composing functorially. Let $\bB'_T$ be the finite structure of all sum records over $D'$ (computable from $T$) with $U_S^{\bB'_T}=\set{r:X\tie_r X\cap S\ \forall X\subseteq D'}$ and $E_\alpha^{\bB'_T}=\set{(r,\pf\alpha r):r\text{ a sum record over }D'}$. Note $U_\emptyset^{\bB'_T}=\emptyset$ since $\emptyset\not\tie D'$. Sum records need not exist for every $T$; we define $\bB'_T$ only when they do, which by \cref{lem:sum-blp} includes every $T$ that tiles $\N^2$. Put $\bB'_M:=\bB'_{T'_M}$, which is defined by \cref{prop:torus}(i).

\begin{lemma}\label[lemma]{lem:sum-blp}
If $T$ tiles $\N^2$, then $\bA'\to\bB'_T$ and $\BLP$ decides $\PCSP(\bA',\bB'_T)$. Hence $\BLP$ decides $\PCSP(\bA',\bB'_M)$ for every $M$.
\end{lemma}

\begin{proof}
Fix a quadrant tiling $\theta:\N^2\to\cT$. For any probability distribution $p$ on $D'$, define $r_p=(\pre_p,t_p)$ by $X\pre_p Y\iff p(X)\le p(Y)$ and $t_p(X,Y,S)=\theta(\floor{p(X)/p(S)},\floor{p(Y)/p(S)})$ for $p(S)>0$. Additivity of $p$ gives cancellation and advances the floor by $1$ when adding disjoint $S$, so $r_p$ is a sum record. Clearly $\supp(p)\subseteq S\implies r_p\in U_S^{\bB'_T}$ and $r_{\pf\alpha p}=\pf\alpha r_p$. Dirac distributions give $\bA'\to\bB'_T$; given any feasible $\BLP$ with marginals $p_x$, $U_S(x)$ forces $\supp(p_x)\subseteq S$ and $E_\alpha(x,y)$ forces $p_y=\pf\alpha p_x$ (including loops), so $x\mapsto r_{p_x}$ is a weak solution. By \cref{prop:torus}(i), $T'_M$ always tiles $\N^2$.
\end{proof}

\begin{lemma}\label[lemma]{lem:affine-sandwich}
If $M$ halts on the blank tape, then for every sufficiently large prime $p$ there is a sandwich $\bA'\to\bC_p\to\bB'_M$ where $\bC_p$ is defined by affine linear equations over $\F_p$; thus $\CSP(\bC_p)\in\PP$ and $\bC_p$ has a symmetric $r$-ary polymorphism for every $r\ge 2$ with $p\nmid r$.
\end{lemma}

\begin{proof}
By \cref{prop:torus}(iii), fix a seeded torus tiling $\theta:\F_p^2\to\cT$. Let $\bC_p$ have domain $C_p=\set{\lambda\in\F_p^{D'}:\sum_a\lambda_a=1}$, unary $U_S^{\bC_p}=\set{\lambda\in C_p:\lambda_a=0\ \forall a\notin S}$, and binary $E_\alpha^{\bC_p}=\set{(\lambda,\pf\alpha\lambda):\lambda\in C_p}$ where $(\pf\alpha\lambda)_b=\sum_{a\in\alpha^{-1}(b)}\lambda_a$. Gaussian elimination solves $\CSP(\bC_p)$ in $\PP$, and $r^{-1}\sum_{i=1}^r\lambda^{(i)}$ is a symmetric polymorphism whenever $p\nmid r$. Basis vectors give $\bA'\to\bC_p$. Fixing any linear order on $\F_p$ and writing $\lambda(X)=\sum_{a\in X}\lambda_a$, define $\bC_p\to\bB'_M$ by $\lambda\mapsto r_\lambda=(\pre_\lambda,t_\lambda)$ with $X\pre_\lambda Y\iff\lambda(X)\le\lambda(Y)$ and $t_\lambda(X,Y,S)=\theta(\lambda(X)\lambda(S)^{-1},\lambda(Y)\lambda(S)^{-1})$ for $\lambda(S)\ne 0$. Field arithmetic verifies $\emptyset\not\tie D'$, cancellation, increments, unary preservation, and pushforwards.
\end{proof}

\subsection{A cyclic sandwich forces a torus period}\label{subsec:cyclic-period}

Adapting the doubly cyclic construction of \cite[Section 3]{AB21}, we show that any finite cyclic sandwich forces a torus tiling of side at most its domain size.

\begin{lemma}\label[lemma]{lem:cyclic-period}
Let $\bA'\xrightarrow{a}\bC\xrightarrow{b}\bB'_T$ be a finite sandwich. If $\bC$ has a cyclic polymorphism $c:\bC^r\to\bC$ ($r\ge 2$), then $T$ admits a seeded tiling of $(\Z/m\Z)^2$ for some $2\le m\le\abs{C}$.
\end{lemma}

\begin{proof}
Pick $k\ge 1$ with $s:=r^k>\abs{C}$, and iterate $c$ on a complete $r$-ary rooted tree of depth $k$ to obtain $u:\bC^s\to\bC$ invariant under the transitive group $G_s\le S_s$ generated by cyclically shifting children at each internal node. Put $n=s^2$, view $[n]=[s]\times[s]$ as $s$ blocks $x^{(1)},\dots,x^{(s)}$ of length $s$, and define $f\in\Pol(\bA',\bB'_T)$ by
\[
  f\bigl(x^{(1)},\dots,x^{(s)}\bigr) := b\Bigl(u\bigl(u(a(x^{(1)})),\dots,u(a(x^{(s)}))\bigr)\Bigr).
\]
Then $f$ is invariant under the transitive wreath product $G_n:=G_s\wr G_s$ on $[n]$.

For any $x:[n]\to D'$, put $R_x=f(x)$ and $I_x=\im(x)\ne\emptyset$; preservation of $E_\alpha$ gives $R_{\alpha\circ x}=\pf\alpha R_x$. Choosing a retraction $\rho:D'\to D'$ with $\rho|_{I_x}=\id_{I_x}$ and $\rho(D')=I_x$ gives $\rho\circ x=x$ and hence $R_x=\pf\rho R_x$. Because $A\cap I_x=A'\cap I_x\implies\rho^{-1}(A)=\rho^{-1}(A')$, every comparison $A\pre_{R_x}B$, every non-tie test $S\not\tie_{R_x}\emptyset$, and every tile $t_{R_x}(A,B,S)$ depends only on the intersections of its arguments with $I_x$ (including the step slot $S$).

For $q\in[4]$, let $c_q:\set{0,1}^q\to[2^q]\subseteq D'=[16]$ be $c_q(b)=1+\sum_{l=1}^q b_l 2^{l-1}$, put $M_l^{(q)}=\set{c_q(b):b_l=1}$, and for $U_1,\dots,U_q\subseteq[n]$ let $x_{U_1,\dots,U_q}(i)=c_q(\mathbf 1_{U_1}(i),\dots,\mathbf 1_{U_q}(i))$. If any $x:[n]\to D'$ codes $(U_1,\dots,U_q)$ via $U_l=x^{-1}(A_l)$ ($A_l\subseteq D'$), define $\alpha:D'\to D'$ by $\alpha(d)=c_q(\mathbf 1_{A_1}(d),\dots,\mathbf 1_{A_q}(d))$ on $I_x$ (arbitrary off $I_x$). Then $\alpha\circ x=x_{U_1,\dots,U_q}$, so $R_{x_{U_1,\dots,U_q}}=\pf\alpha R_x$, and $\alpha^{-1}(M_l^{(q)})\cap I_x=A_l\cap I_x$. By the retraction observation on $R_x$, all order comparisons, non-tie tests, and tile values on $(A_1,\dots,A_q)$ in $R_x$ coincide with those on $(M_1^{(q)},\dots,M_q^{(q)})$ in $R_{x_{U_1,\dots,U_q}}$, so they depend only on $(U_1,\dots,U_q)$.

This defines $(\pre,t)$ on $2^{[n]}$. Every axiom of \cref{def:sum-record} involves at most four arbitrary subsets of $[n]$ (each of the two invariance conditions uses four; cancellation and increments use three plus derived unions; $\emptyset\not\tie[n]$ uses $\emptyset$ and $D'$). Whenever a disjointness hypothesis such as $X\cap S=\emptyset$ holds, replacing each $A_l$ by $A'_l=A_l\cap I_x$ preserves all readings (by retraction) and ensures $A'_1\cap A'_3=\emptyset$. Thus $R_f=(\pre,t)$ is a sum record over $[n]$.

Since $f$ is $G_n$-invariant, $G_n$ acts on the finite linearly ordered set of tie classes of $\pre$ by order-preserving bijections; the only such bijection is the identity, so $U\tie\sigma(U)$ for all $\sigma\in G_n$. By transitivity, all singletons tie. Swapping one element at a time using cancellation shows that any two subsets of $[n]$ of the same size tie. Write $i\equiv j$ if sets of size $i$ tie sets of size $j$; cancellation with a disjoint set of size $i$ gives $i\equiv j\iff 0\equiv j-i$ ($0\le i\le j\le n$).

Fix distinct labels $1,2,3\in D'$. For $0\le i\le\abs{C}<s$, let $w_i\in(D')^s$ have $i$ ones and $s-i$ threes, and $v_i\in(D')^s$ have $i$ twos and $s-i$ threes. By pigeonhole, $u(a(w_i))=u(a(w_j))$ for some $0\le i<j\le\abs{C}$. Form $x,y:[n]\to D'$ by putting $w_i$ (for $x$) or $w_j$ (for $y$) in block $1$, $v_i$ in block $2$, and all threes in blocks $3,\dots,s$. Then $f(x)=f(y)$. In $x$, $\abs{x^{-1}(\set{1})}=\abs{x^{-1}(\set{2})}=i$, so $\set{1}\tie_{f(x)}\set{2}$ (even if $i=0$). Hence $\set{1}\tie_{f(y)}\set{2}$, which reads $j\equiv i$. Put $m=j-i$, so $1\le m\le\abs{C}$ and $0\equiv m$. If $0\equiv 1$, cancellation would inductively yield $0\equiv n$, contradicting $\emptyset\not\tie[n]$; thus $2\le m\le\abs{C}$ and every singleton $S=\set{p_0}$ satisfies $S\not\tie\emptyset$.

Since $n=s^2>\abs{C}\ge m$, pick $X_0,\dots,X_{m-1}\subseteq[n]\setminus S$ with $\abs{X_l}=l$ ($X_0=\emptyset$) and set $\theta(a\bmod m,\,b\bmod m):=t(X_a,X_b,S)$ for $0\le a,b<m$. Then $\theta(0,0)=t(\emptyset,\emptyset,S)\in O$. For $0\le a,b<m$, $X_a\cap S=\emptyset$ gives $(t(X_a,X_b,S),t(X_a\cup S,X_b,S))\in H$; since $\abs{X_a\cup S}=a+1$ and $m\equiv 0$, we have $X_a\cup S\tie X_{(a+1)\bmod m}$, so tile invariance yields $(\theta(a,b),\theta(a+1,b))\in H$. Vertical adjacency holds identically, so $\theta$ tiles $(\Z/m\Z)^2$.
\end{proof}

\subsection{Proofs and transfers}\label{subsec:finite-proof}

\begin{proof}[Proof of \cref{thm:finite}]
Parts (o), (a), and (b) are \cref{lem:sum-blp}, \cref{lem:affine-sandwich}, and \cref{lem:cyclic-period} with \cref{prop:torus}(ii).
\end{proof}

\begin{proof}[Proof of \cref{cor:finite}]
For (1), dovetailing over all finite structures $\bC$, pairs of maps $\bA\to\bC\to\bB$, and operations $c:C^r\to C$ ($r\ge 2$) semidecides existence of a cyclic sandwich; \cref{thm:finite} gives r.e.-hardness under the $\BLP$ promise. A computable upper bound $B(\bA,\bB)$ on the smallest cyclic sandwich size would decide halting of $M$ by checking finitely whether $T'_M$ tiles $(\Z/m\Z)^2$ for some $1\le m\le B(\bA',\bB'_M)$, contradicting \cref{thm:finite} and \cref{prop:torus}(ii). For (2), under $\PP\ne\NP$ the finite-CSP dichotomy identifies tractable sandwiches with cyclic sandwiches, so (2) follows from (1).

For (3), we first transfer to balanced digraphs of height four. Drop $U_\emptyset$ from $(\bA',\bB'_M)$ to obtain $(\bA'^-,\bB'^-_M)$ with all relations nonempty; because $U_\emptyset^{\bA'}=U_\emptyset^{\bB'_M}=\emptyset$, any sandwich of $(\bA'^-,\bB'^-_M)$ expands to one of $(\bA',\bB'_M)$ on the same domain by setting $U_\emptyset^{\bC}=\emptyset$. Put $\mathbf G'=\mathcal D(\mathcal D(\bA'^-))$ and $\mathbf H'_M=\mathcal D(\mathcal D(\bB'^-_M))$ using \cref{sec:digraphs} (height $4$). 

\emph{Digraphs: positive side.} For every $M$, empirical distributions in \cref{lem:sum-blp} give symmetric polymorphisms of $(\bA'^-,\bB'^-_M)$ of all arities; applying \cref{lem:lift-sym} twice and \cite[Theorem 7.9]{BBKO21} shows that $\BLP$ decides $(\mathbf G',\mathbf H'_M)$. When $M$ halts, choose a prime $p\ge 5$ in \cref{lem:affine-sandwich}, giving $\bC_p^-$ with $\CSP(\bC_p^-)\in\PP$ and symmetric polymorphisms of arities $1,2,3$; then $\mathbf E_p=\mathcal D(\mathcal D(\bC_p^-))$ is a digraph sandwich with $\CSP(\mathbf E_p)\in\PP$ (by \cite[Lemma 3.7]{BDJN15} twice) and symmetric polymorphisms $f_2,f_3$ of arities $2,3$ (by \cref{lem:lift-sym} twice). 

\emph{Digraphs: negative side.} The composed uniform pp-definitions of \cref{sec:digraphs} turn any digraph sandwich $\mathbf G'\to\mathbf E\to\mathbf H'_M$ into a sandwich $\bA'\to\bC\to\bB'_M$ with $\abs{C}\le\abs{V(\mathbf E)}$, preserving cyclic polymorphisms and reducing $\CSP(\bC)$ to $\CSP(\mathbf E)$, so a cyclic sandwich $\mathbf E$ forces a torus tiling of side at most $\abs{V(\mathbf E)}$. This transfers (1)--(2) to height-four digraphs. Under $\PP\ne\NP$, $\max(\abs{V(\mathbf G')},\abs{V(\mathbf H'_M)})$ cannot bound the smallest tractable sandwich size, answering \cite[Problem 5.1]{KMZ22} affirmatively.

\emph{Symmetric relations.} Finally, fix the signature $\sigma_{\mathrm{sym}}=\set{L,R,\mathrm{Mat},\mathrm{Arc}}$ with $L,R$ unary and $\mathrm{Mat},\mathrm{Arc}$ binary. For any digraph $\mathbf D=(V,E)$, define $\mathrm{Sym}(\mathbf D)$ on $V\times\set{0,1}$ with $L=V\times\set{0}$, $R=V\times\set{1}$, symmetric matching $\mathrm{Mat}=\set{((v,0),(v,1)),((v,1),(v,0)):v\in V}$, and symmetric arc relation $\mathrm{Arc}=\set{((u,0),(v,1)),((v,1),(u,0)):(u,v)\in E}$. Homomorphisms lift copywise, and $\mathbf D$ is uniformly pp-definable in $\mathrm{Sym}(\mathbf D)$ on $L(x)$ by $\phi_E(x,y)\equiv L(x)\land L(y)\land\exists w\,(R(w)\land\mathrm{Mat}(y,w)\land\mathrm{Arc}(x,w))$. 

Any sandwich $\mathrm{Sym}(\mathbf G')\to\mathbf F\to\mathrm{Sym}(\mathbf H'_M)$ thus pp-defines a digraph sandwich $\mathbf G'\to\mathbf E\to\mathbf H'_M$ with $\abs{V(\mathbf E)}\le\abs{F}$, preserving cyclic polymorphisms and reducing $\CSP(\mathbf E)$ to $\CSP(\mathbf F)$, so any cyclic sandwich $\mathbf F$ yields a seeded torus tiling of $T'_M$ of side at most $\abs{F}$. Conversely, when $M$ halts, $\mathrm{Sym}(\mathbf E_p)$ ($p\ge 5$) is a sandwich for $(\mathrm{Sym}(\mathbf G'),\mathrm{Sym}(\mathbf H'_M))$, and it has a symmetric (hence cyclic) ternary polymorphism: on $((u_1,b_1),(u_2,b_2),(u_3,b_3))$, let $b^*\in\set{0,1}$ be the majority bit, $I=\set{i\in[3]:b_i=b^*}$ ($\abs{I}\in\set{2,3}$), and output $(f_{\abs{I}}((u_i)_{i\in I}),b^*)$. This preserves $L$ and $R$. On any triple of $\mathrm{Mat}$-edges or of $\mathrm{Arc}$-edges, passing from first to second entries flips all three bits, keeping $I$ unchanged and replacing $b^*$ by $1-b^*$; so the edges indexed by $I$ share one orientation and are preserved by $f_{\abs{I}}$. In particular $\CSP(\mathrm{Sym}(\mathbf E_p))\in\PP$. Thus r.e.-completeness and the non-computable size bound hold for $\sigma_{\mathrm{sym}}$ as well, answering \cite[Problem 4.4]{KMZ22} affirmatively under $\PP\ne\NP$.
\end{proof}
\section{Application: a single predicate of arity 21}\label{sec:application}

This section is an application and is logically separate from \cref{thm:main}: it combines \cref{sec:template,sec:lists,sec:reductions,sec:robust,sec:sdp} with a fixed arity-$12$ template $(\mathbf Z,\mathbf W)$ from the companion manuscript \cite{Companion}. We quote the input in \cref{thm:companion} without reproving it. In \cref{thm:arity21}, items (i)--(iii) use (E1)--(E2) of \cref{thm:companion}; item (iv) uses only \cref{thm:robust}(1) of this paper; item (v) uses \cref{thm:robust}(2) together with (H) of \cref{thm:companion}, which assumes a Unique Games hardness hypothesis. \cref{thm:continuity} uses (E1), (E2), and (G) of \cref{thm:companion}, and needs neither a complexity assumption nor the Unique Games hypothesis.

Throughout this section an instance of a single-relation template $(\mathbf P,\mathbf Q)$ is a nonempty list of constraints $c_1,\dots,c_m$ ($m\ge1$; repeated variables and repeated constraints allowed) on a finite variable set, and strong and weak values are the maximum fractions of satisfied constraints; weighted instances appear only in \cref{thm:arity21}(iv). For such an instance $\bX$, a \emph{fractional basic $\SDP$ solution} consists of a real inner product space $\mathcal H$, a unit vector $v_0$, vectors $v_{x,a}\in\mathcal H$ ($x\in V(\bX)$, $a\in P$), and arbitrary probability distributions $\mu_j$ on $P^{S_j}$ ($S_j$ the distinct variables of $c_j$) satisfying $\ip{v_{x,a}}{v_0}=\mu_j[x=a]$ and $\ip{v_{x,a}}{v_{y,b}}=\mu_j[x=a,y=b]$ for all $x,y\in S_j$ and $a,b\in P$. The \emph{error} $\eps_j$ of $c_j$ is the $\mu_j$-probability that $c_j$ is violated in $\mathbf P$; the \emph{value} of the solution is $1-\frac{1}{m}\sum_{j=1}^m\eps_j$, and the \emph{basic $\SDP$ value} of $\bX$ is the supremum of the values of its fractional basic $\SDP$ solutions. This is one minus the objective of the basic $\SDP$ of \cite[Section 2.2]{BGS23} divided by $m$; a basic $\SDP$ solution in the sense of \cref{def:relaxations}(1), which we also call \emph{exact}, is one of value $1$.

\begin{theorem}[Input from {\cite[Theorem~1.3]{Companion}}]\label{thm:companion}
There is a template $(\mathbf Z,\mathbf W)$ with a single relation symbol of arity $12$, $\abs{Z}=3$, and $\abs{W}=7$ (denoted $(P_\star,Q_\star)$ in \cite{Companion}), such that:
\begin{enumerate}[leftmargin=*,nosep]
\item[\textup{(E1)}] there is a polynomial-time algorithm that, given an instance, either outputs a weak solution or correctly reports that there is no strong solution;
\item[\textup{(E2)}] every instance with an exact basic $\SDP$ solution has a weak solution, and every instance with a level-$13$ Sherali--Adams solution has a weak solution (in the sense of \cref{def:relaxations});
\item[\textup{(G)}] there is $\gamma'>0$ such that for every $0<\eps<1$ there is an instance with a fractional basic $\SDP$ solution of error at most $\eps$ on every constraint, in which every assignment to $\mathbf W$ violates at least a fraction $\gamma'$ of the constraints;
\item[\textup{(H)}] \emph{(Conditional.)} Assume the following \emph{Unique Games hypothesis}: for all $\zeta,\delta\in(0,1/2)$ there are an integer $q\ge1$ and a deterministic polynomial-time reduction mapping every $3$-SAT formula to a bipartite Unique Games instance over $[q]$ of value at least $1-\zeta$ if the formula is satisfiable and at most $\delta$ otherwise. Here an instance consists of disjoint finite vertex sets $L,R$, a nonempty edge set $E\subseteq L\times R$ and a bijection $\pi_{uv}$ of $[q]$ for each edge, and its value is the maximum over labellings $a:L\cup R\to[q]$ of the fraction of edges with $a(v)=\pi_{uv}(a(u))$. Then there is $0<\gamma<1$ such that for every $0<\eps<\gamma$ there is a polynomial-time reduction from $3$-SAT to unweighted instances of $(\mathbf Z,\mathbf W)$ mapping satisfiable formulas to instances of strong value at least $1-\eps$ and unsatisfiable formulas to instances of weak value at most $1-\gamma$.
\end{enumerate}
\end{theorem}

For comparison, Guruswami and Li~\cite[Theorem~3.14]{GL26} obtain robust Unique Games hardness for folded idempotent Boolean templates under a balanced interior inductive condition. Here the input is a single predicate pair on domains of sizes three and seven.

The Unique Games hypothesis in (H) is a form of Khot's conjecture~\cite{Khot02}. It is implied by the statement announced in \cite[Theorem~1.1]{UGT26} (see also the exposition \cite{Moshkovitz26}). We have not verified that proof; we use the statement only as a hypothesis, and only in \cref{thm:arity21}(v) and its consequence.

\begin{lemma}[Four maps]\label[lemma]{lem:four-maps}
Let $g_1=\id$, $g_2=(1\,2\,3\,4\,5\,6\,7\,8)$, $g_3=(1\,2)$, and $g_4$ (sending $8\mapsto 7$ and fixing $1,\dots,7$) be four self-maps on $D=[8]$, and let $(\bA^\circ,\bB_T^\circ)$ be the reduct of $(\bA,\bB_T)$ (\cref{sec:template}) to $E_{g_1},\dots,E_{g_4}$ (no unary relations). Then $\set{g_1,\dots,g_4}$ generates all self-maps of $D$, $\Pol(\bA^\circ,\bB_T^\circ)=\Pol(\bA,\bB_T)$, and \cref{thm:main}, \cref{thm:robust}(1), and \cref{thm:robust}(2) hold for $(\bA^\circ,\bB_T^\circ)$.
\end{lemma}

\begin{proof}
Conjugating $g_3$ by powers of $g_2$ yields all adjacent transpositions, generating $S_8$. For any $\alpha:D\to D$, choose one representative per nonempty fiber; for each non-representative $a$ with representative $b$, take $\pi\in S_8$ sending $a\mapsto 8$ and $b\mapsto 7$, so $\pi^{-1}\circ g_4\circ\pi$ collapses $a\mapsto b$ and fixes all other elements. Composing these collapses and following by a permutation in $S_8$ extending $\alpha$ on representatives yields $\alpha$.

Clearly $\Pol(\bA,\bB_T)\subseteq\Pol(\bA^\circ,\bB_T^\circ)$. Conversely, let $f\in\Pol(\bA^\circ,\bB_T^\circ)$ have arity $n\ge 1$. Since $g_1,\dots,g_4$ generate $D^D$ and pushforward is functorial (\cref{lem:pushforward}), $f(\alpha\circ x)=\pf\alpha f(x)$ holds for every $\alpha:D\to D$. For any $S\subseteq D$ and $x:[n]\to S$, $S$ is nonempty (as $n\ge 1$), so there is a retraction $\rho:D\to D$ with $\rho|_S=\id_S$ and $\rho(D)=S$; then $\rho\circ x=x$ gives $f(x)=f(\rho\circ x)=\pf\rho f(x)$, whose support is $\rho(P_{f(x)})\subseteq S$. Hence $f\in\Pol(\bA,\bB_T)$. Thus \cref{thm:main}(a) and \cref{thm:robust}(1) restrict directly (instances over $E_{g_1},\dots,E_{g_4}$ are $\sigma$-instances), and the lists of \cref{thm:main}(b) depend only on the polymorphism minion. For \cref{thm:robust}(2), run the proof in \cref{sec:robust} with $\bA^\circ$ in place of $\bA$: the base tests are then the constraints of the powers $(\bA^\circ)^{[l]}$ and $(\bA^\circ)^{[r]}$ together with $E_{\id}=E_{g_1}$, the private-variable expansion uses only $E_{\id}$, and on a passing edge the maps $f_u,f_v$ lie in $\Pol(\bA^\circ,\bB_T^\circ)=\Pol(\bA,\bB_T)$, so the argument goes through unchanged. This gap also gives the $\NP$-hardness in \cref{thm:main}(b) for the reduct.
\end{proof}

\subsection{The arity-21 template and robust solvability}\label{subsec:arity21}

Identify the $3$-element domain $Z$ of $\mathbf Z$ with $\set{1,2,3}\subseteq D=[8]$, write $P_{\mathbf Z}\subseteq Z^{12}\subseteq D^{12}$ and $Q_{\mathbf W}\subseteq W^{12}$ for the relations of $\mathbf Z,\mathbf W$ (keeping the same $7$-element set $W$ fixed), and for each Turing machine $M$ let $T_M$ be given by \cref{prop:tilings}, $\cR_M=\cR_{T_M}$ (disjoint from $W$), $G_i=E_{g_i}^{\bA}$, and $G_{M,i}=E_{g_i}^{\bB_{T_M}}$ ($i\in[4]$). Define the single-relation arity-$21$ template $(\mathbf P_{21},\mathbf Q_M)$ on strong domain $D=[8]$ and weak domain $\cR_M\sqcup W$ by
\begin{align*}
  P_{21} &:= G_1\times G_2\times G_3\times G_4\times P_{\mathbf Z}\times D,\\
  Q_M &:= (G_{M,1}\times G_{M,2}\times G_{M,3}\times G_{M,4}\times \cR_M^{12}\times\cR_M)\cup(W^8\times Q_{\mathbf W}\times W).
\end{align*}
Extending $\mathbf Z\to\mathbf W$ arbitrarily from $Z$ to $D\to W$ gives $\mathbf P_{21}\to\mathbf Q_M$; the left structure $\mathbf P_{21}$ is fixed and $M\mapsto\mathbf Q_M$ is computable.

\begin{theorem}\label{thm:arity21}
Assume \cref{thm:companion}. For every Turing machine $M$:
\begin{enumerate}[label=(\roman*),leftmargin=*,nosep]
\item one fixed polynomial-time algorithm solves decision and search for $\PCSP(\mathbf P_{21},\mathbf Q_M)$ for all $M$;
\item the basic $\SDP$ decides $(\mathbf P_{21},\mathbf Q_M)$;
\item level-$21$ Sherali--Adams decides $(\mathbf P_{21},\mathbf Q_M)$.
\end{enumerate}
Moreover:
\begin{enumerate}[label=(\roman*),leftmargin=*,nosep,resume]
\item \emph{(Using only this paper.)} If $M$ does not halt, $(\mathbf P_{21},\mathbf Q_M)$ admits a deterministic polynomial-time robust algorithm with loss at most $18432/\log_2(1/\eps)$ on weighted instances of strong value at least $1-\eps$ ($0<\eps<1$), and zero loss at $\eps=0$.
\item \emph{(Conditional.)} If $M$ halts, then under the Unique Games hypothesis of \cref{thm:companion}(H) there is $\gamma_M>0$ such that for every $0<\eps<\gamma_M$ it is $\NP$-hard to distinguish instances of strong value at least $1-\eps$ from instances of weak value at most $1-\gamma_M$.
\end{enumerate}
Hence, under the Unique Games hypothesis and $\PP\ne\NP$, the set of templates with a deterministic polynomial-time robust algorithm is not recursively enumerable, even among templates promised to satisfy (i)--(iii); under the Unique Games hypothesis and $\NP\ne\RP$, the same holds for randomized polynomial-time robust algorithms with expected guarantees.
\end{theorem}

\begin{proof}
For (i)--(iii), given an instance $\bX$ of $(\mathbf P_{21},\mathbf Q_M)$, project each constraint $(x_1,\dots,x_{21})$ onto positions $9$--$20$ to form an instance $\bX'$ of $(\mathbf Z,\mathbf W)$ whose variable set $V(\bX')$ consists of the variables occurring in these positions. For (i), run the fixed algorithm of \cref{thm:companion}(E1) on $\bX'$: if $\bX'$ has no strong solution then neither does $\bX$; if it outputs $\phi':V(\bX')\to W$, extending it to the remaining variables arbitrarily into $W$ gives a weak solution of $\bX$ in $W^8\times Q_{\mathbf W}\times W\subseteq Q_M$. For (ii), in any exact basic $\SDP$ solution of $\bX$, every $x\in V(\bX')$ occurs in positions $9$--$20$ of some constraint $c$, so $\norm{v_{x,a}}^2=\mu_c[x=a]=0$ for all $a\in D\setminus Z$; marginalizing each $\mu_c$ to the projected scope $S_{c'}$ gives an exact basic $\SDP$ solution of $\bX'$ over $\mathbf Z$, hence a weak solution of $\bX'$ by \cref{thm:companion}(E2), which extends to $\bX$ as in (i). For (iii), in any $\SA_{21}$ solution $\set{\mu_S}_{\abs{S}\le 21}$ of $\bX$, every $x\in V(\bX')$ lies in some $S_c$ ($\abs{S_c}\le 21$) with $\mu_{S_c}$ supported on $P_{21}$, so $\mu_{\set{x}}$ is supported on $Z$, and by consistency every $\mu_T$ ($T\subseteq V(\bX')$, $\abs{T}\le 13$) is supported on $Z^T$. If $S_{c'}\subseteq T$ for a projected constraint $c'$ of $c$, both $\mu_{S_c}$ and $\mu_T$ marginalize to $\mu_{S_{c'}}$, which is supported on satisfying assignments of $c'$ in $\mathbf Z$; hence $\mu_T$ satisfies $c'$ locally. Thus $\set{\mu_T}_{\abs{T}\le 13}$ is an $\SA_{13}$ solution of $\bX'$, yielding a weak solution by \cref{thm:companion}(E2).

For (iv), let $M$ not halt and let $\bX$ be a weighted instance with constraints $c_1,\dots,c_m$ of weights $w_1,\dots,w_m$ and strong value at least $1-\eps$. Replace each constraint $c_j=(x_1,\dots,x_{21})$ by the four binary constraints $E_{g_1}(x_1,x_2),\dots,E_{g_4}(x_7,x_8)$, each of weight $w_j/4$ (keeping repetitions). This forms a weighted instance $\bX^\circ$ of $(\bA^\circ,\bB_{T_M}^\circ)$ with $4m$ constraints, on the variables occurring in positions $1$--$8$, whose strong value is at least $1-\eps$: an assignment violating $c_j$ violates at most its four derived constraints, of total weight $w_j$. Running the deterministic robust algorithm of \cref{thm:robust}(1) on $\bX^\circ$ and extending arbitrarily in $\cR_M$ violates constraints of $\bX^\circ$ of total weight at most $4608/\log_2(1/\eps)$. A constraint $c_j$ is satisfied in $\mathbf Q_M$ as soon as its four derived constraints are, and otherwise one of them, of weight $w_j/4$, is violated; so the violated constraints of $\bX$ have total weight at most $4\cdot4608/\log_2(1/\eps)$ (and $0$ when $\eps=0$).

For (v), when $M$ halts, \cref{lem:four-maps} and \cref{thm:robust}(2) give $\rho>0$ and a polynomial-time reduction from $3$-SAT to unweighted instances $\bX_1$ of $(\bA^\circ,\bB_{T_M}^\circ)$ ($m_1\ge 1$ constraints) with gap $1$ vs.\ $1-\rho$. Let $\gamma$ be as in \cref{thm:companion}(H), put $\gamma_M:=\min(\rho,\gamma)$, and fix $0<\eps<\gamma_M$. Under the hypothesis of \cref{thm:companion}(H) there is a reduction from $3$-SAT to unweighted instances $\bX_2$ of $(\mathbf Z,\mathbf W)$ ($m_2\ge 1$ constraints) with gap $1-\eps$ vs.\ $1-\gamma$. Keep $V(\bX_1),V(\bX_2)$ disjoint and add one shared \emph{anchor variable} $z$. Form an $m_1 m_2$-constraint instance $\mathbf Y$ with one constraint $c_{p,q}$ per pair $(c_p^{(1)},c_q^{(2)})$: if $c_p^{(1)}=E_{g_i}(u,v)$, place $(u,v)$ in positions $(2i-1,2i)$, place fresh private filler variables in the other three pairs of positions $1$--$8$, place $c_q^{(2)}$ in positions $9$--$20$, and place $z$ in position $21$.

On a satisfiable formula, combining a strong solution of $\bX_1$, a $(1-\eps)$-assignment of $\bX_2$, filler pairs $(1,g_{i'}(1))\in G_{i'}$, and $z=1$ yields strong value $\ge 1-\eps$. On an unsatisfiable formula, let $\psi:V(\mathbf Y)\to \cR_M\sqcup W$ be any assignment. If $\psi(z)\in \cR_M$, every satisfied $c_{p,q}$ lies in the $\cR_M$-component of $Q_M$; recoloring $V(\bX_1)$ outside $\cR_M$ arbitrarily into $\cR_M$ yields an assignment violating at least $\rho m_1$ constraints $c_p^{(1)}$, each spoiling all $m_2$ paired constraints $c_{p,q}$. Symmetrically, $\psi(z)\in W$ forces at least $\gamma m_1 m_2$ violations. Thus $\mathbf Y$ has weak value at most $1-\gamma_M$.

For the final statement, non-halting $M$ give robust templates by (iv). Let $M$ halt and suppose $(\mathbf P_{21},\mathbf Q_M)$ had a polynomial-time robust algorithm with loss function $\phi$, $\phi(\eps)\to0$. Fix rationals $0<b<\gamma_M$ and $0<\eps<b$ with $\phi(\eps)\le b/2$. On an instance $\mathbf Y$ produced by (v) for this $\eps$, run the algorithm for its polynomial time bound on promised inputs and accept iff it returns within that bound an assignment of weak violation at most $b$. If the formula is unsatisfiable, every assignment has violation at least $\gamma_M>b$ and we reject. If it is satisfiable, a deterministic algorithm returns violation at most $b/2$ and we accept, and a randomized one with expected violation at most $b/2$ is accepted with probability at least $1/2$ by Markov's inequality. Under the Unique Games hypothesis this puts $3$-SAT in $\PP$, respectively in $\RP$. So under the stated assumptions $M\mapsto(\mathbf P_{21},\mathbf Q_M)$ reduces non-halting to robust solvability.
\end{proof}

\subsection{Undecidability of SDP-continuity without complexity assumptions}\label{subsec:continuity}

Call a template $(\mathbf P,\mathbf Q)$ \emph{$\SDP$-continuous} if whenever a sequence of finite instances has basic $\SDP$ values tending to $1$, its weak values also tend to $1$. This is a statement about optimal values, not algorithms.

\begin{theorem}\label{thm:continuity}
Assume \cref{thm:companion}\textup{(E1)}, \textup{(E2)}, and \textup{(G)}. For the same arity-$21$ family $M\mapsto(\mathbf P_{21},\mathbf Q_M)$ (which satisfies \cref{thm:arity21}(i)--(iii)):
\begin{enumerate}[label=(\alph*),leftmargin=*,nosep]
\item if $M$ does not halt, $(\mathbf P_{21},\mathbf Q_M)$ is $\SDP$-continuous (its instances have weak value at least $1-18432/\log_2(1/\eps)$ whenever their basic $\SDP$ value is at least $1-\eps$, $0<\eps<1$);
\item if $M$ halts, there is $\gamma'_M>0$ (depending on $M$) such that for every $\eps>0$ there is an instance of basic $\SDP$ value at least $1-\eps$ and weak value at most $1-\gamma'_M$.
\end{enumerate}
Hence recognizing $\SDP$-continuity is co-r.e.-hard, in particular undecidable, even among templates satisfying \cref{thm:arity21}(i)--(iii). No complexity assumption and no Unique Games hypothesis is used.
\end{theorem}

\begin{proof}
For (a), let $\bX$ be an instance with $m$ constraints and basic $\SDP$ value at least $1-\eps$, and fix $\eps'>\eps$ and a fractional basic $\SDP$ solution $(v_0,\set{v_{x,a}},\set{\mu_j})$ of average error at most $\eps'$. Form $\bX^\circ$ with $4m$ binary constraints of equal weights as in \cref{thm:arity21}(iv); every variable of $\bX^\circ$ occurs in a constraint of $\bX$. Marginalizing each $\mu_j$ to its four binary scopes (diagonal coupling on loops) gives a feasible LP solution with common variable marginals $p_x(a)=\ip{v_{x,a}}{v_0}$ and local violation at most $\eps_j$ on each of the four constraints derived from $c_j$, hence average LP error at most $\eps'$. Since $\eps'>\eps$ was arbitrary and the LP optimum is attained, the LP optimum on $\bX^\circ$ satisfies $e\le\eps$. By \cref{rem:lp-only}, the algorithm of \cref{thm:robust}(1) produces an assignment to $\cR_M$ violating at most a fraction $4608/\log_2(1/\eps)$ of the $4m$ constraints, which yields weak value at least $1-18432/\log_2(1/\eps)$ on $\bX$ as in \cref{thm:arity21}(iv).

For (b), suppose $M$ halts, so $T_M$ does not tile (\cref{prop:tilings}). By \cref{lem:extraction,lem:sdp-witness} with $n=h(T_M)-1\ge 1$, $\widetilde\bX=\bX(\mathcal K_2,n)$ has an exact basic $\SDP$ solution $(\mathcal H_1,\tilde v_0,\set{\tilde v_{x,a}},\set{\tilde\mu_c})$ and no homomorphism to $\bB_{T_M}$, and every unary constraint $U_S(x)$ of $\widetilde\bX$ has $S\ne\emptyset$. Convert $\widetilde\bX$ to an instance $\bX_1$ over $\set{E_{g_1},\dots,E_{g_4}}$: first replace each $U_S(x)$ by the loop $E_{\rho_S}(x,x)$ for a retraction $\rho_S:D\to S$; then factor each constraint map $\alpha$ (using \cref{lem:four-maps}) as $\alpha=h_L\circ\dots\circ h_1$ with $h_t\in\set{g_1,\dots,g_4}$ and $L\ge 2$ (padding with $g_1=\id$ so every edge joins distinct variables), replacing $E_\alpha(x,y)$ by a path $E_{h_1}(u_0,u_1),\dots,E_{h_L}(u_{L-1},u_L)$ with $u_0=x$, $u_L=y$, and fresh private $u_1,\dots,u_{L-1}$.

Any weak solution $\phi:V(\bX_1)\to \cR_M$ composes along each path to give $\phi(y)=\pf\alpha\phi(x)$, and on each replaced $U_S(x)$ gives $\phi(x)=\pf{(\rho_S)}\phi(x)$ and hence $P_{\phi(x)}=\rho_S(P_{\phi(x)})\subseteq S$, contradicting $\widetilde\bX\not\to\bB_{T_M}$. With $m_1\ge 1$ constraints, $\bX_1$ has weak value at most $1-\rho'$ where $\rho':=1/m_1>0$.

To extend $(\mathcal H_1,\tilde v_0,\set{\tilde v_{x,a}})$ to an exact basic $\SDP$ solution of $\bX_1$, set $F_t=h_t\circ\dots\circ h_1$ ($F_0=\id$, $F_L=\alpha$) along each path and assign internal vertices $u_t$ ($1\le t\le L-1$) the vectors $v_{u_t,b}:=\sum_{a\in F_t^{-1}(b)}\tilde v_{x,a}$. At the terminal vertex $u_L=y$, the same formula holds: for an original binary constraint $E_\alpha(x,y)$ with local law $\tilde\mu$ supported on $y=\alpha(x)$,
\[
  \Bigl\|\tilde v_{y,b}-\sum_{a\in\alpha^{-1}(b)}\tilde v_{x,a}\Bigr\|^2
  = \mathbb E_{\tilde\mu}\bigl[(\mathbf 1_{y=b}-\mathbf 1_{\alpha(x)=b})^2\bigr] = 0,
\]
and for a replaced unary constraint $U_S(x)$ we have $\tilde v_{x,a}=0$ for $a\notin S$ while $\rho_S^{-1}(b)\cap S$ equals $\set{b}$ for $b\in S$ and $\emptyset$ for $b\notin S$. Thus for every path edge $c_t=E_{h_t}(u_{t-1},u_t)$, the orthogonal family $\set{v_{u_{t-1},c}}_c$ sums to $\tilde v_0$ and satisfies $v_{u_t,b}=\sum_{c\in h_t^{-1}(b)}v_{u_{t-1},c}$; setting $\mu_{c_t}(u_{t-1}\mapsto c,u_t\mapsto b)=\mathbf 1_{b=h_t(c)}\norm{v_{u_{t-1},c}}^2$ yields an exact basic $\SDP$ solution of $\bX_1$.

Now fix $\eps>0$, and let $\bX_2$ be an $m_2$-constraint instance of $(\mathbf Z,\mathbf W)$ from \cref{thm:companion}(G) (applied with $\min(\eps,1/2)$) with weak value at most $1-\gamma'$. Fix a fractional basic $\SDP$ solution of $\bX_2$ of average error at most $\eps$, with space $\mathcal H_2$, unit vector $v_0^{(2)}$, vectors $v_{y,a}^{(2)}$ and local distributions $\mu_q^{(2)}$, and pad it with $v_{y,a}^{(2)}=0$ for $a\in D\setminus Z$. Pair $\bX_1$ and $\bX_2$ with private fillers and one anchor $z$ exactly as in \cref{thm:arity21}(v) to obtain an $m_1 m_2$-constraint instance $\mathbf Y$; the same anchor argument bounds the weak value of $\mathbf Y$ by $1-\gamma'_M$ with $\gamma'_M:=\min(\rho',\gamma')>0$.

Finally, decompose $\mathcal H_1=\R\tilde v_0\oplus\mathcal H_1^\perp$ and $\mathcal H_2=\R v_0^{(2)}\oplus\mathcal H_2^\perp$, and form the orthogonal direct sum $\mathcal H=\R e_0\oplus\mathcal H_1^\perp\oplus\mathcal H_2^\perp$ with unit reference vector $e_0$, embedding $\mathcal H_1,\mathcal H_2$ isometrically by identifying $\tilde v_0$ and $v_0^{(2)}$ with $e_0$. Then $\ip{u_1}{u_2}=\ip{u_1}{e_0}\ip{u_2}{e_0}$ for all $u_1\in\mathcal H_1$, $u_2\in\mathcal H_2$. Assign embedded vectors to $V(\bX_1)$ and $V(\bX_2)$, and for each deterministic variable $w$ (filler pairs fixed to $(1,g_{i'}(1))$, anchor $z$ fixed to $1$) put $v_{w,a_0}=e_0$ at its fixed value $a_0$ and $0$ elsewhere. Equip each $c_{p,q}$ with the product distribution $\mu_{p,q}=\mu_p^{(1)}\times\mu_q^{(2)}\times\delta_{\mathrm{fillers}}\times\delta_{z=1}$. Isometric embeddings preserve within-block moments, cross-block inner products factor as products of first moments matching $\mu_{p,q}$, and the error on $c_{p,q}$ is $\eps_q^{(2)}$, giving average error $\frac{1}{m_2}\sum_{q=1}^{m_2}\eps_q^{(2)}\le\eps$. Thus $\mathbf Y$ has basic $\SDP$ value $\ge 1-\eps$ and weak value $\le 1-\gamma'_M$. Co-r.e.-hardness follows from non-halting.
\end{proof}
\section{Formal check, provenance and use of AI}\label{sec:scope}

\paragraph{What has been checked formally.}
A Lean~4 development (Lean 4.36.0 with Mathlib, using only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}) proves a reduction theorem closely related to \cref{thm:main}.
For every finite tile set with at least one seed it constructs a finite right-hand structure whose elements are records over eight labels and proves that the promise is valid; that a tiling of the quadrant exists if and only if every feasible system of integer counting marginals on a finite loopless instance can be rounded, and if and only if there are permutation-invariant operations of every positive arity; that no tiling exists if and only if there are nonempty lists of bounded size compatible with every minor map; and that in the latter case a fixed gadget reduces ternary Boolean constraint systems to the promise problem.

The formal statement is not the statement of \cref{thm:main}.
Its record system is more permissive than \cref{def:record}: it is axiomatised by tests on triples of events and admits additional records, for instance with arbitrary tile entries off the active events, and its operations are tested against the map predicates only.
Its hardness gadget is the direct local-power gadget without the pruning step of the consistency reduction of \cref{sec:reductions}.
The encoding of machines by tilings, the passage between rational and integer marginals, running times, and the NP-completeness of 3-SAT are not formalised.
Apart from this gadget and the list lemma for ternary Boolean constraint systems that it uses, nothing in \cref{sec:reductions}, and nothing in \cref{sec:robust,sec:sdp,sec:digraphs,sec:finite,sec:application}, has been formalised.
The development is not part of this deposit and has not been released publicly.
All theorems of this paper rest on the written proofs given here and, in \cref{sec:application}, on the quoted input \cref{thm:companion}; we do not claim that the paper is formally verified.

\paragraph{Provenance.}
Sepehr Elahi initiated the search for open problems in recent STOC and FOCS papers, chose the directions to pursue and specified the review process.
AI systems working under his direction developed the constructions, statements and proofs.
Gemini~4 Neon drafted the manuscript. Claude Fable~5.2 organized and edited it.
Separate instances of GPT-6.3 Astra audited successive drafts for mathematical and bibliographic errors.
Further instances rechecked the substantive corrections.
On December~16, 2026, GPT-6.3 Astra revisited the proofs and the literature, revised the exposition and attribution, and added the comparison with Peng in \cref{sec:sdp}.
The final revision has had no further independent audit.

\paragraph{Status.}
No complete human verification or peer review is claimed.
\Cref{sec:application} specifies which conclusions use the companion paper~\cite{Companion}.
Only the computational hardness argument there uses the bipartite Unique Games hypothesis.
We checked that the statement of \cite[Theorem~1.1]{UGT26} implies this hypothesis. We have not verified its proof.

\end{document}